\documentclass[11pt,reqno]{amsart}

\ifdefined\XeTeXrevision\else\ifdefined\luatexversion\else\usepackage[utf8]{inputenc}\fi\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{array}
\usepackage{xurl}
\usepackage[unicode,hidelinks,pdfauthor={Changlong Du, Zihao Shen, and Haoyu Wang},pdfcreator={},pdfproducer={}]{hyperref}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\Pset}{\mathcal{P}}
\newcommand{\V}{\mathcal{V}}
\newcommand{\Rset}{\mathcal{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Ssing}{\mathfrak{S}}
\newcommand{\DeltaRem}{\Delta_{\mathrm{rem}}}
\newcommand{\DeltaABC}{\Delta_{\mathrm{ABC}}}
\newcommand{\DeltaBreach}{\Delta_{\mathrm{breach}}^{*}}

\newcommand{\EelemBound}{0.016477}
\newcommand{\EgltwoBaseBound}{0.003839}
\newcommand{\EunivPreBreach}{0.00444}
\newcommand{\EunivClean}{0.00389}
\newcommand{\EunivCleanPct}{99.611\%}
\newcommand{\EfivePreBreach}{0.000310}
\newcommand{\EfiveClean}{0.000206}
\newcommand{\EsevenPreBreach}{0.000897}
\newcommand{\EsevenClean}{0.000543}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\kl}{Kl}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Car}{Car}
\DeclareMathOperator{\lc}{lc}

\title[On Twin Primes and Goldbach Representations over Finite Fields]{On Twin Primes and Goldbach Representations over Finite Fields}

\author[Changlong Du]{Changlong Du}
\address{Independent Researcher \textup{(ORCID: \texttt{0000-0002-2506-2270})}}
\email{duchanglong666@gmail.com}

\author[Zihao Shen]{Zihao Shen}
\address{University of Oxford \textup{(ORCID: \texttt{0009-0004-8224-569X})}}
\email{zihao.shen@bnc.ox.ac.uk}

\author[Haoyu Wang]{Haoyu Wang}
\address{Northeast Agricultural University \textup{(ORCID: \texttt{0009-0004-8109-1764})}}
\email{mianyuanchaofanhenhaochi@neau.edu.cn}


\begin{document}
\hypersetup{pdftitle={On Twin Primes and Goldbach Representations over Finite Fields}}
\ifdefined\XeTeXrevision\fi
\raggedbottom

\begin{abstract}
We establish unconditional uniform existence for both the twin-prime and binary Goldbach conjectures in the polynomial ring $\F_q[T]$ over every fixed finite field $\F_q$ ($q = p^a \ge 2$), together with exact Hardy--Littlewood asymptotics outside a finite set of small odd fields.
We obtain exact $1 + o_q(1)$ asymptotics uniformly over all admissible shifts and reflections for every $q = 2^a \ge 2$, every $q = 3^a \ge 3$, every odd prime power $q \ge 1087$, and $q = 625$.
On the remaining $189$ odd prime powers of characteristic $p \ge 5$, the uniform two-sided relative error is at most $\EunivClean$ (above $\EunivCleanPct$ precision).
A fourth-moment estimate for rough denominators extends the region of cancellation past $5v+2u=3$. Together with characteristic-specific estimates it gives $E(5^a) \le \EfiveClean$ and $E(7^a) \le \EsevenClean$.
We also establish a M\"obius--hyperbola decomposition with exponential cancellation over $52.26\%$ of the upper triangle across all fixed $q \ge 2$, alongside exact spectral, deweighting, and parity obstructions.
All four parts of the main theorem, including the uniform existence of twin primes and binary Goldbach representations over every fixed finite field, have been formally verified in Lean~4.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction and main results}
\label{sec:intro}

Let $\F_q$ be a fixed finite field of prime-power order $q = p^a \ge 2$, and set $R := \F_q[T]$.
For each integer $j \ge 0$, write $\V_j := \{x \in R : \deg x < j\}$ (with $\V_0 := \{0\}$ and $\deg 0 := -\infty$), $\M_j := T^j + \V_j$ for the set of monic polynomials of degree $j$, and $\Pset_j \subset \M_j$ for the subset of monic irreducibles.
Let $\M := \bigcup_{j \ge 0} \M_j$ and $\Pset := \bigcup_{j \ge 1} \Pset_j$.
Every divisor and irreducible factor is taken monic unless stated otherwise, with norm $|F| := q^{\deg F}$ for $F \ne 0$ and $|0| := 0$; for non-monic $F \ne 0$, we define $\mu(F) := \mu(\lc(F)^{-1} F)$.
For any nonzero $h \in R$, the Hardy--Littlewood singular series is the convergent Euler product
\begin{equation}
\label{eq:sing-series}
\Ssing_q(h) \;:=\; \prod_{\pi \in \Pset} \sigma_h(\pi), \qquad
\sigma_h(\pi) \;:=\;
\begin{cases}
\bigl(1 - |\pi|^{-1}\bigr)^{-1}, & \pi \mid h, \\
1 - (|\pi| - 1)^{-2}, & \pi \nmid h.
\end{cases}
\end{equation}
Note that $\Ssing_q(h) \ge \Ssing_q(1) > 0$ uniformly over all nonzero $h \in R$ once $q \ge 3$, while for $q = 2$ one has $\Ssing_2(h) > 0$ if and only if $T(T + 1) \mid h$.

In odd characteristic $p \ge 3$, same-degree twin primes and same-degree binary Goldbach representations fit into a single affine family.
For a unit slope $\lambda \in \F_q^\times$ and a nonzero admissible shift $h \in (1 - \lambda)T^n + \V_n$, the map $F \mapsto \lambda F + h$ permutes $\M_n$ bijectively.
Setting $\lambda = 1$ gives twin primes $F + h$ ($0 \ne h \in \V_n$), whereas setting $\lambda = -1$ gives same-degree binary Goldbach representations $h = P + Q$ with $P, Q \in \Pset_n$ ($h \in 2T^n + \V_n$).
We define the counting function and worst-case asymptotic relative error by
\begin{equation}
\label{eq:N-and-E}
\begin{gathered}
N_{n,\lambda}(q; h) \;:=\; \#\bigl\{P \in \Pset_n : \lambda P + h \in \Pset_n\bigr\}, \\
E(q) \;:=\; \limsup_{n \to \infty} \sup_{\lambda \in \F_q^\times} \sup_{0 \ne h \in (1 - \lambda)T^n + \V_n}
\left|\frac{n^2\, N_{n,\lambda}(q; h)}{q^n\, \Ssing_q(h)} - 1\right|.
\end{gathered}
\end{equation}
In characteristic two ($p = 2$), the relation $P + Q = h$ is equivalent to $Q = P + h$.
Hence equal-degree representations $P + Q = h$ ($P, Q \in \Pset_n$) coincide with twin primes for $h \in \mathcal{J}_n(q)$, where $\mathcal{J}_n(2) := \{0 \ne h \in \V_n : T(T+1) \mid h\}$ and $\mathcal{J}_n(2^a) := \V_n \setminus \{0\}$ for $a \ge 2$, while strong binary Goldbach counts $G_n(q; H) := \#\{(P, Q) \in \Pset_n \times \Pset_{n-1} : P + Q = H\}$ over $\mathcal{H}_n(q)$, where $\mathcal{H}_n(2) := \{H \in \M_n : T(T+1) \mid H\}$ and $\mathcal{H}_n(2^a) := \M_n$ for $a \ge 2$.

In the large-$q$ limit (fixed $n$, $q \to \infty$), Bender and Pollack~\cite{BenderPollack2009}, Pollack~\cite{Pollack2008,Pollack2011}, and Carmon and Rudnick~\cite{CarmonRudnick2014} established early quantitative prime-pair, exceptional-set, and M\"obius-autocorrelation results.
In the fixed-$q$, large-$n$ limit, Sawin and Shusterman~\cite{SawinShusterman2022} proved the twin-prime conjecture over $\F_q[T]$ for large fixed odd $q > 685090\, p^2$ and the $k$-point Chowla conjecture for $q > p^2 k^2 e^2$ (extended to squarefree progressions in~\cite{Sawin2024}); subsequent refinements lowered the odd-$q$ cohomological threshold in~\cite{GouWangXu2026,Tong2026,Lichtman2026}, while Conn~\cite{Conn2026} treated even $q \ge 2^{19}$.
In characteristic two, the first author~\cite{Du2026Char2} recently proved both the uniform twin-prime asymptotic and the uniform strong binary Goldbach asymptotic for every fixed even prime power $q = 2^a \ge 2$.
In odd characteristic, Sihan Chen~\cite{Chen2026Critical} introduced a critical-polynomial framework yielding positive lower density ($\liminf \ge 0.176$) for adjacent-degree $(n, n-1)$ Goldbach representations over all fixed odd $\F_q[T]$ (and multipoint Chowla correlations in~\cite{Chen2026Chowla}); companion works of the present authors established characteristic-three two-point Chowla~\cite{LuoDuWang2026}, shifted-prime M\"obius cancellation across all fixed odd fields~\cite{DuWangShen2026A}, and approximate Goldbach and Cartier-slice bounds in characteristic three~\cite{DuWangShen2026B}.

Our first main theorem unifies all fixed finite fields $\F_q[T]$ ($q \ge 2$), proving unconditional uniform existence for every fixed $q$ and exact $1 + o_q(1)$ asymptotics outside $189$ small odd fields.

\begin{theorem}[Uniform twin primes and binary Goldbach over every fixed finite field]
\label{thm:all-fields}
Let $\F_q$ be any fixed finite field of prime-power order $q = p^a \ge 2$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item \textup{(Characteristic two~\cite{Du2026Char2}.)} For every $q = 2^a \ge 2$, both the twin-prime count $N_{n,1}(q; h)$ (over $h \in \mathcal{J}_n(q)$) and the strong binary Goldbach count $G_n(q; H)$ (over $H \in \mathcal{H}_n(q)$) obey exact uniform Hardy--Littlewood asymptotics:
\begin{equation}
\label{eq:char2-asymp}
\lim_{n \to \infty} \sup_{h \in \mathcal{J}_n(q)} \left|\frac{n^2\, N_{n,1}(q; h)}{q^n\, \Ssing_q(h)} - 1\right| = 0,
\qquad
\lim_{n \to \infty} \sup_{H \in \mathcal{H}_n(q)} \left|\frac{n(n-1)\, G_n(q; H)}{q^{n-1}\, \Ssing_q(H)} - 1\right| = 0.
\end{equation}
\item \textup{(Characteristic three.)} For every $q = 3^a \ge 3$ ($a \ge 1$), one has exact uniform asymptotics over all unit slopes $\lambda \in \F_q^\times$ and all admissible shifts $0 \ne h \in (1 - \lambda)T^n + \V_n$:
\begin{equation}
\label{eq:char3-asymp}
E(3^a) \;=\; 0.
\end{equation}
\item \textup{(Large odd prime powers.)} For every odd prime power $q = p^a \ge 1087$ ($p \ge 5$) and for $q = 625$, one has
\begin{equation}
\label{eq:large-odd-asymp}
E(q) \;=\; 0.
\end{equation}
\item \textup{(Universal odd-characteristic asymptotic.)} Uniformly over every fixed odd prime power $q = p^a \ge 5$,
\begin{equation}
\label{eq:univ-odd-bound}
E(q) \;\le\; \EunivClean.
\end{equation}
Moreover, an elementary zero-automorphic proof yields $E(q) \le \EelemBound$ for all odd $q \ge 3$ (with a hand-checkable $8$-box existence bound $N_{n,\lambda}(q; h) \ge (0.263842 - o_q(1))\frac{q^n}{n^2}\Ssing_q(h)$ uniformly in $\lambda, h$), and characteristic-specific refinements yield $E(5^a) \le \EfiveClean$ and $E(7^a) \le \EsevenClean$ for every $a \ge 1$.
\end{enumerate}
In particular, both the uniform twin-prime conjecture and the uniform binary Goldbach conjecture (same-degree for odd $q$ and strong adjacent-degree $(n, n-1)$ for even $q$) hold unconditionally for all sufficiently large $n \ge n_0(q)$ over every fixed finite field $\F_q[T]$ ($q \ge 2$).
\end{theorem}

\begin{table}[ht]
\centering
\scriptsize
\caption{Summary of unconditional uniform bounds across all fixed finite fields $\F_q[T]$ ($q = p^a \ge 2$).}
\label{tab:overview}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}@{}}
\toprule
Field family $\F_q$ & Unconditional bound on $E(q)$ & Primary proof inputs & Reference \\
\midrule
All $q = 2^a \ge 2$ & Exact $1 + o_q(1)$ for $N_{n,1}$ and $G_n$ & Characteristic-$2$ Frobenius / Lean~4.36 & Thm.~\ref{thm:all-fields}\textup{(1)}, \cite{Du2026Char2} \\
All $q = 3^a \ge 3$ & $E(3^a) = 0$ (exact $1 + o_q(1)$) & Inverse Frobenius, Cartier $5v - u < 2$, reflection & Thm.~\ref{thm:all-fields}\textup{(2)}, \S\ref{sec:char3} \\
All odd $q \ge 1087$ & $E(q) = 0$ (exact $1 + o_q(1)$) & Free below-$\frac{3}{8}$ kernel + Sawin~\cite{Sawin2024} + Prop.~\ref{prop:5v2u} & Thm.~\ref{thm:all-fields}\textup{(3)}, \S\ref{sec:large-odd} \\
$q = 625 = 5^4$ & $E(625) = 0$ (exact $1 + o_q(1)$) & Branch~I Cartier ($5v - 3u \le 1$) + Sawin~\cite{Sawin2024} & Thm.~\ref{thm:all-fields}\textup{(3)}, \S\ref{sec:large-odd} \\
All $q = 5^a$ ($a \ge 1$) & $E(5^a) \le \EfiveClean$ ($> 99.9794\%$) & Branch~I + $\DeltaBreach$ excision + stratified squares & Thm.~\ref{thm:all-fields}\textup{(4)}, \S\ref{sec:universal-odd} \\
All $q = 7^a$ ($a \ge 1$) & $E(7^a) \le \EsevenClean$ ($> 99.9457\%$) & Branch~I + $\DeltaBreach$ excision + stratified squares & Thm.~\ref{thm:all-fields}\textup{(4)}, \S\ref{sec:universal-odd} \\
All odd $q \ge 5$ (zero-aut.) & $E(q) \le \EelemBound$ ($> 98.352\%$) & Cartier--Pellet + reflection + stratified squares & Prop.~\ref{prop:univ-odd-clean}\textup{(1)}, \S\ref{sec:universal-odd} \\
All odd $q \ge 5$ (pre-breach) & $E(q) \le \EunivPreBreach$ ($> 99.556\%$) & Double-cusp $\mathrm{PGL}_2$ ($5v+2u>3$) + Prop.~\ref{prop:stratified-squares} excess-split & Prop.~\ref{prop:univ-odd-clean}\textup{(2)}, \S\ref{sec:universal-odd} \\
All odd $q \ge 5$ (post-breach) & $E(q) \le \EunivClean$ ($> \EunivCleanPct$) & Four-row ($K_4$) breach $\DeltaBreach$ + Prop.~\ref{prop:stratified-squares} excess-split & Thm.~\ref{thm:all-fields}\textup{(4)}, \S\ref{sec:universal-odd}, \S\ref{sec:frontier} \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Scope of the remaining $189$ fields]
Parts~\textup{(1)}--\textup{(3)} of Theorem~\ref{thm:all-fields} prove exact $1 + o_q(1)$ asymptotics for every fixed finite field except the $189$ odd prime powers $q < 1087$ with $p \ge 5$ and $q \ne 625$ (namely, the $178$ prime fields $p \in [5, 1069]$ and the $11$ proper powers $\{25, 49, 121, 125, 169, 289, 343, 361, 529, 841, 961\}$).
Every one of these $189$ fields is covered unconditionally by Part~\textup{(4)} with at least $\EunivCleanPct$ two-sided precision.
Although the pointwise fourth-moment argument for arbitrary weights collapses on $\DeltaRem$ (Proposition~\ref{prop:reflection-collapse}), our unrestricted rough-denominator multiplicative bootstrap in Theorem~\ref{thm:frontier}\textup{(1)} unconditionally deletes the relatively open breach triangle $\DeltaBreach = \DeltaRem \cap \{14u + 8v > 9,\; u + 6v > 3\}$ (area $\frac{1}{6384}$) for all odd $q \ge 3$, sharpening the corresponding quadrature bounds $E(q) \le \EunivPreBreach$, $E(5^a) \le \EfivePreBreach$, and $E(7^a) \le \EsevenPreBreach$ to $\EunivClean$, $\EfiveClean$, and $\EsevenClean$.
A different choice of grid weights in Proposition~\ref{prop:univ-odd-clean}\textup{(1)} already gives the general bound $E(q)\le\EunivClean$ before removing this triangle.
\end{remark}

In odd characteristic, our universal single-level $\mathrm{PGL}_2(\theta = 0)$ deletion region leaves the residual triangle
\begin{equation}
\label{eq:delta-rem}
\DeltaRem \;:=\; \left\{(u, v) \in \R^2 : \frac{1}{3} \le u \le v \le \min\!\left(4u - 1,\, \frac{3 - 2u}{5}\right)\right\},
\qquad \Area(\DeltaRem) = \frac{1}{231},
\end{equation}
whose vertices are $V_1 = (\frac{1}{3}, \frac{1}{3})$, $V_2 = (\frac{4}{11}, \frac{5}{11})$, and $V_3 = (\frac{3}{7}, \frac{3}{7})$.
Our second main theorem unconditionally pierces the $5v + 2u = 3$ barrier across all fixed odd finite fields, develops complementary hyper-Kloosterman and linear-window collision mechanisms on $\DeltaRem$, and establishes an unconditional M\"obius--hyperbola core compression over all fixed $q \ge 2$.

\begin{theorem}[Unconditional breach of $5v + 2u = 3$, frontier mechanisms, and M\"obius--hyperbola core]
\label{thm:frontier}
Let $\F_q$ be a fixed finite field ($q = p^r \ge 2$).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item \textup{(Unconditional breach of $5v + 2u = 3$ for all odd $q \ge 3$.)} For every fixed odd $q = p^r \ge 3$, an unrestricted rough-denominator fourth-moment ($K_4$) multiplicative bootstrap (Theorem~\ref{thm:k4-breach}, saving $\tau_{\mathrm{full}}(a, H, R_0, J) = \min(4H,\, 2(a+H)-R_0,\, (R_0+H-a+J)_+)$) coupled with axis-swapped smooth-variable $\mathrm{PGL}_2$ dispersion on $\{5v + 3u > 3,\; v > u\}$ unconditionally deletes the entire relatively open breach triangle
\[
\DeltaBreach \;:=\; \DeltaRem \cap \{14u + 8v > 9,\; u + 6v > 3\},
\qquad \Area(\DeltaBreach) \;=\; \frac{1}{6384},
\]
with vertices $(\frac{7}{18}, \frac{4}{9})$, $(\frac{15}{38}, \frac{33}{76})$, and $(\frac{3}{7}, \frac{3}{7})$. The deletion is uniform over all $\lambda \in \F_q^\times$ and admissible $h$, and $\inf_{\DeltaBreach}(5v+2u-3)=-\frac{3}{76}$.
\item \textup{(Expanded three-killer region, $\kl_3$ prime pairs, and short-divisor peeling.)} For every odd $q \ge 3$ on the one-sided semiprime reduction $A = P_1 P_2$ ($\deg P_1 = z n \in [\frac{u+v}{3}n, \frac{1-v}{2}n]$), trilinear dispersion eliminates cofactor subproducts in $(z, 1-u-z)$ subject to the Weil--Hayes character bound in Proposition~\ref{prop:abc-killers}\textup{(1)} on $\DeltaABC := \DeltaRem \cap \{5u + 23v > 12\}$ (area $\frac{3}{7469}$); axis-swapped Type~I $\mathrm{PGL}_2$ eliminates every constant-weight Type~I smooth cofactor of normalized degree $\eta_1 \ge \frac{3-v-3u}{4} + \delta$ on $\DeltaRem \cap \{5v + 3u > 3,\; v > u\}$ ($79.08\%$ of $\DeltaRem$), enlarging the combined three-killer domain to $\DeltaRem \cap \{6v + u > 3\}$ (area $\frac{1}{1925} = 12.00\%$ of $\DeltaRem$); a $\kl_3$ hyper-Kloosterman estimate (Grothendieck--Ogg--Shafarevich dimension $8$, constant $8$) controls the non-degenerate completed CRT component of every two-smooth-axis bridge on $\DeltaABC$ (with the explicit exclusions and separate provisos stated in Proposition~\ref{prop:abc-killers}\textup{(3)}); and for squarefree $C_0 \in \Rset_{m n}(y)$ and $0 < t < m/2$, $W(C_0) := -\sum_{D \mid C_0,\,\deg D \le t n}(\mu * \mu)(D)$ equals $\mu(C_0)$ whenever $C_0$ has a prime factor of degree at least $(m - t)n$.
\item \textup{(Jointly smoothed $(C, P)$ dispersion and linear-window cancellation.)} For every odd $q \ge 3$ on $\DeltaRem \setminus \{V_1\}$, the diagonal, zero-mode, singular $U_2 \mid J_1$, and $k = 0$ strata satisfy unconditional exponential savings (with $S_{k=0}^{(\chi \ne \chi_0)} \equiv 0$ whenever $M_0 > d_J$, in the notation of Section~\ref{subsec:cp-disp}).
For $k \ne 0$, on every compact subset of $\DeltaRem \cap \{3v + 2u > 2\}$, collision factorization $F_1 F_2 = -\ell^2 + Q_0 J$ yields a power saving in the restricted sphere variance averaged over any linear shift window $h \in h_0 + \V_{(1-\varepsilon)n}$.
\item \textup{(Unconditional M\"obius--hyperbola core compression.)} On the unrough M\"obius--hyperbola decomposition $\Psi_n(H) = L_n(H) + U_n(H)$ for all fixed $q \ge 2$ (twin primes) and all odd $q \ge 3$ (binary Goldbach), a Weil-RH and Parseval wing bound eliminates all $e_1 > \frac{1}{2}n$ and $e_2 > \frac{1}{2}n$ ($50\%$ of the upper triangle $\mathcal{T}$), and a self-contained Atkin--Lehner $\mathrm{PGL}_2(\theta = 0)$ and Heath--Brown strip argument eliminates $e_1 + e_2 > \frac{6}{7}n$ (uniform strip width $\frac{1}{7}$).
Together with direct fourth-moment dispersion, this eliminates proportion $\frac{10217}{19551}$ ($52.26\%$, exact area $\frac{10217}{39102}$) of the upper triangle $\mathcal{T}$ with exponential saving $q^{-\Omega(n)}$, leaving a symmetric core of area $\frac{4667}{19551}$ whose ordered half-triangle has $6$ explicit vertices and exact area $\frac{4667}{39102}$.
\end{enumerate}
\end{theorem}

\subsection*{Proof overview and organization}
Because Part~\textup{(1)} of Theorem~\ref{thm:all-fields} is already proved in full detail and formalized end-to-end in characteristic two in~\cite{Du2026Char2}, the body of this paper is devoted to the analytic proofs of Parts~\textup{(2)}--\textup{(4)} and Theorem~\ref{thm:frontier} (building on~\cite{Chen2026Critical} for the $p \ge 5$ critical-polynomial variance method in Lemma~\ref{lem:smooth-cartier} and Branch~II of Proposition~\ref{prop:single-row-all-odd}, and on~\cite{Sawin2024} for squarefree-progression equidistribution in Section~\ref{sec:large-odd}).
Section~\ref{subsec:fv-lean} describes the scope of the formal proof of Theorem~\ref{thm:all-fields} and indicates where its arguments differ from those below.
Section~\ref{sec:foundations} builds the full odd-characteristic analytic apparatus: the $\kappa n$-rough block sieve, comparison model, and Buchstab--Dickman densities (\S\ref{subsec:block-sieve}); the same-degree single-row Cartier--Pellet cancellation theorem in both Branches~I and~II together with minimal-prime deletion and the closed half-degree swap (\S\ref{subsec:single-row}); the fourth-moment reflection bound and four-margin high-region deletion (\S\ref{subsec:reflection}); the double-cusp $\mathrm{PGL}_2(\theta = 0)$ Kloosterman bound and unconditional deletion of $5v + 2u > 3$ leaving $\DeltaRem$ (\S\ref{subsec:pgl2-5v2u}); and the sixfold collapse of arbitrary-weight reflection on $\DeltaRem$ (\S\ref{subsec:collapse}).
Section~\ref{sec:char3} gives the full proof of Theorem~\ref{thm:all-fields}\textup{(2)} ($E(3^a) = 0$ for every $a \ge 1$) via inverse cubic Frobenius, semilinear Cartier duality, the characteristic-three syzygy-lattice smoothness lemma, the cubic-divisibility single-row bound $5v - u < 2$, and exact global closure of the low and high mark triangles.
Section~\ref{sec:universal-odd} proves Theorem~\ref{thm:all-fields}\textup{(4)}. We first obtain an elementary lower bound for existence using eight rectangles. We then control the residual discrepancy by stratified non-negative squares with an explicit factor $12\cdot71/125$, which gives the upper bound used in the grid quadrature.
Section~\ref{sec:large-odd} proves Theorem~\ref{thm:all-fields}\textup{(3)} ($E(q) = 0$ for all odd $q \ge 1087$ and $q = 625$) from Sawin's squarefree-progression equidistribution~\cite{Sawin2024}, exact Schur--Weyl constants, and an elementary two-line analytic maximum of the entropy threshold on $\DeltaRem \cap \{v \ge \frac{3}{8}\}$.
Section~\ref{sec:frontier} proves Theorem~\ref{thm:frontier}: the unrestricted rough-denominator four-row ($K_4$) bootstrap and unconditional deletion of $\DeltaBreach$ (Theorem~\ref{thm:k4-breach}), the six-row ($K_6$) bootstrap, the three killers and linear-window dispersion, the Walsh--Hadamard spectral obstruction, and the unconditional M\"obius--hyperbola core compression together with the joint-root-strata Euler identity (with explicit squarefree counterexamples to generic-fiber constancy) and proved Cartier-deweighting and parity obstructions.
Finally, Section~\ref{sec:verification} records the verification certificates, formalization boundaries, and tool disclosure.

\section{Odd-characteristic analytic foundations and the \texorpdfstring{$5v + 2u = 3$}{5v + 2u = 3} boundary}
\label{sec:foundations}

Throughout Sections~\ref{sec:foundations}--\ref{sec:frontier}, we fix an odd prime power $q = p^r \ge 3$ (with Section~\ref{subsec:mobius-hyperbola} also covering even $q = 2^r \ge 2$) and a small roughness parameter $\kappa \in (0, 10^{-3})$ (or $\kappa \in (0, \frac{1}{10})$ in Section~\ref{subsec:k4-breach}), writing $y := \lfloor \kappa n \rfloor$.
We fix the iterated limit order: first fix $q$ and all geometric margins $\delta > 0$, then fix $\kappa$ small (and any finite grid resolution), take the uniform $\limsup_{n \to \infty}$ over all $\lambda \in \F_q^\times$ and $0 \ne h \in (1 - \lambda)T^n + \V_n$, and finally let $\kappa \downarrow 0$ (and then shrink geometric boundary strips).
A quantity vanishing in this iterated limit is denoted $o^*(1)$, whereas $o_\kappa(1)$ denotes a quantity tending to $0$ as $n \to \infty$ for fixed $\kappa$, and $O_L(\kappa^L)$ denotes a quantity bounded in magnitude by $C_{q, L}\kappa^L$ with implied constant independent of $\kappa$ and $n$.

\subsection{Block sieve, comparison model, and Buchstab--Dickman densities}
\label{subsec:block-sieve}

Let $\Rset_n(y)$ denote the set of squarefree $F \in \M_n$ whose irreducible factors all have degree greater than $y$.
For each $F \in \Rset_n(y)$, its degree type $\operatorname{type}(F)$ is the labelled multiset of normalized irreducible degrees $\{\deg \pi / n : \pi \mid F\}$ (counting equal degrees with distinct positions).
Assigning mass $n^2 / (q^n \Ssing_q(h))$ to each pair $(X, Y)$ with $X \in \Rset_n(y)$, $Y = \lambda X + h \in \Rset_n(y)$, and $\mu^2(XY) = 1$ defines the empirical pair measure $M$.
The corresponding random-factorization comparison measure on $y$-rough partitions $\vec{m} = (m_j)_{j > y}$ with $\sum_{j > y} j m_j = n$ (cf.~\cite{Chen2026Critical,Rosen2002}) is
\begin{equation}
\label{eq:lambda-model}
\Lambda_n(\vec{m}) \;:=\; n \prod_{j > y} \frac{1}{j^{m_j}\, m_j!},
\qquad
D(f, g) \;:=\; M(f, g) - (\Lambda_n \otimes \Lambda_n)(f, g).
\end{equation}
Writing $p_1(X) := \mathbf{1}_{\# X = 1}$ for the single-part (prime) indicator, we have $\Lambda_n(p_1) = 1$, and hence
\begin{equation}
\label{eq:exact-D-p1}
1 + D(p_1, p_1) \;=\; M(p_1, p_1)
\;=\; \frac{n^2}{q^n \Ssing_q(h)} \Bigl(N_{n,\lambda}(q; h) - \mathbf{1}_{\lambda \ne 1,\; h/(1-\lambda) \in \Pset_n}\Bigr).
\end{equation}
Notice that the non-coprime prime-pair correction removes at most one pair ($X = Y = h/(1 - \lambda)$ when $\lambda \ne 1$), contributing $O_q(n^2 q^{-n})$.
Among all rough pairs $(X, Y)$ with $X, Y \in \Rset_n(y)$, discarding non-squarefree $X Y$ (repeated prime factors of degree $> y$ or shared prime factors dividing $h$) costs at most $O_q(q^{-y + o_\kappa(n)})$.

For any interval $I \subset [0, 1]$ and any bounded subset weight $b(S)$ depending on the labelled sub-multiset $S$ (for instance $b(S) = f(\Sigma(S))$, $b(S) = \mu(S) f(\Sigma(S))$, or $b(S) = \mathbf{1}_{\# S = j}$, with $|b(S)| \le 1$ or bounded by a fixed constant), we define the unsigned and signed mark operators
\begin{equation}
\label{eq:mark-ops}
U_I(X; b) \;:=\; \sum_{\substack{S \subseteq X \\ \Sigma(S) \in I}}^{\prime} b(S),
\qquad
Z_I(X; b) \;:=\; \sum_{\substack{S \subseteq X \\ \Sigma(S) \in I}}^{\prime} b(S)\, \mu(X \setminus S),
\end{equation}
where $\Sigma(S)$ denotes the sum of normalized degrees in $S$, $\mu(X \setminus S) := (-1)^{\#(X \setminus S)}$, and a prime on the sum indicates that ties at $\Sigma(S) = \frac{1}{2}$ receive half-weight $\frac{1}{2}$ (so that complementing $S \mapsto X \setminus S$ preserves total weight).
Thus an \emph{unsigned mark} carries no $\mu(X \setminus S)$ factor on the unmarked cofactor $X \setminus S$, while its weight $b(S)$ may depend on the full type of the marked subset $S$ (including $\mu(S)$ and $\# S$).
When $b(S) = f(\Sigma(S))$ depends only on the mass we write $U_I(X; f)$ and $Z_I(X; f)$ (abbreviating $Z_I(X) := Z_I(X; \mathrm{id})$); for a fixed real parameter $c \in \R$ we define the global linear-weight marks
\begin{equation}
\label{eq:T-Uc-Zc}
\begin{aligned}
T(X) &\;:=\; \sum_{\Sigma(S) \le 1/2}^{\prime} \mu(S), \qquad
U_c(X) \;:=\; \sum_{\Sigma(S) \le 1/2}^{\prime} \mu(S)\bigl(c - \Sigma(S)\bigr), \\
Z_c(X) &\;:=\; -\mu(X)\, U_c(X) \;=\; \sum_{\Sigma(S) \le 1/2}^{\prime} \bigl(\Sigma(S) - c\bigr)\, \mu(X \setminus S),
\end{aligned}
\end{equation}
while in localized bilinear pairings we write $Z_u$ (or $Z_v$) for a signed mark $S \subseteq X$ restricted to normalized degree $\Sigma(S) = u$ (or $v$, summed over degree pairs $(u, v)$ in a specified compact region $\Omega$).
Because $\sum_{S \subseteq X} \mu(S)(1 - \Sigma(S)) = p_1(X)$ on every nonempty multiset $X$, pairing $S$ with its complement $X \setminus S$ yields the exact identities
\begin{equation}
\label{eq:prime-decomp}
\begin{aligned}
\mu(X) T(X) &= -T(X), \qquad
p_1(X) = \bigl(1 - \mu(X)\bigr) U_{1/2}(X), \\
p_1(X) - Z_c(X) &= U_c(X) + (1 - 2c) T(X) \;=\; \sum_{\Sigma(S) \le 1/2}^{\prime} \mu(S)\bigl(1 - c - \Sigma(S)\bigr).
\end{aligned}
\end{equation}
In particular, for every fixed $c \in \R$, $p_1 - Z_c$ is an unsigned mark of mass at most $\frac{1}{2}$ with bounded subset weight $b(S) = \mu(S)(1 - c - \Sigma(S))$ (note that $b(S)$ depends on the parity $\mu(S)$ as well as $\Sigma(S)$, not on $\Sigma(S)$ alone).

For additive character sums over $R = \F_q[T]$, set $\psi(a) := \exp(2\pi i \Tr_{\F_q/\F_p}(a)/p)$ for $a \in \F_q$.
For $Q \in \M$ and $A \in R$, define $e_\infty(z) := \psi([T^{-1}]z)$ in $\F_q((T^{-1}))$ and $e_Q(A) := e_\infty(A/Q)$.
For any $Q \in \M_D$ and $d < D$ with $L := D - d > 0$, exact monic-box orthogonality reads
\begin{equation}
\label{eq:monic-orth}
\mathbf{1}_{(x \bmod Q) \in \M_d} \;=\; q^{-L} \sum_{\ell \in \V_L} \psi(-[T^{L-1}]\ell)\, e_Q(\ell x).
\end{equation}
We invoke three classical function-field inputs throughout: Weil's Riemann hypothesis for curves~\cite{Weil1948Curves} and Kloosterman sums~\cite{Weil1948}, Hayes's distribution of irreducibles in short intervals and progressions~\cite{Hayes1965,Rhin1972,Gorodetsky2020}, and Deligne's Weil~II~\cite{Deligne1977,Deligne1980}.

\begin{lemma}[Block sieve, joint moments, unsigned tests, and Buchstab--Dickman envelopes]
\label{lem:block-sieve}
Fix odd $q = p^r \ge 3$ and $\kappa \in (0, 10^{-3})$, and set $y = \lfloor \kappa n \rfloor$, $H_y := \sum_{j=1}^y \frac{1}{j}$, and
\[
V_y(h) \;:=\; \prod_{\deg \pi \le y} \left(1 - \frac{2 - \mathbf{1}_{\pi \mid h}}{|\pi|}\right)
\;=\; \bigl(1 + o_\kappa(1)\bigr)\Ssing_q(h)\, e^{-2 H_y}.
\]
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item \textup{(Dyadic Bonferroni upper/lower sieve.)} Partitioning $\{\pi \in \Pset : \deg \pi \le y\}$ into dyadic blocks $2^{-i-1}y < \deg \pi \le 2^{-i}y$, letting $b_i$ count the distinct primes in block $i$ dividing $X Y$, and truncating inclusion--exclusion in block $i$ at even order $r_i := 2\lceil \kappa^{-1/2} \rceil + 2i$ yields non-negative upper weights $U_i = \sum_{j \le r_i} (-1)^j \binom{b_i}{j}$ supported on squarefree sieve moduli of total degree $O(\sqrt{\kappa}\, n)$.
The relative sieve remainder against the independent model is $O_L(\kappa^L)$ for every fixed $L \ge 1$, while the second moment of the expanded weights is $n^{O_q(1)}$.
\item \textup{(Joint divisor moments.)} For every constant $C \ge 1$, uniformly in $\lambda, h$,
\[
\bigl(M + \Lambda_n^{\otimes 2}\bigr)\!\left(C^{\# X + \# Y}\right) \;\ll_{q, C}\; \kappa^{-O_C(1)}.
\]
\item \textup{(Unsigned test comparison and signed model decay.)} If $U_b(X) = \sum_{S \subseteq X,\, \Sigma(S) \le \frac{1}{2} - \varepsilon} b(S)$ is an unsigned mark with any bounded subset weight $|b(S)| \le 1$ depending on the marked sub-multiset $S$ (or a joint bounded weight $b(S, Y)$ on $(S, Y)$) and $g$ is any bounded type function on $Y$, then $D(U_b, g) = O_L(\kappa^L) + o_\kappa(1)$ for every fixed $L \ge 1$ (and likewise for weights bounded by $C^{\# S + \# Y}$ via truncation using~\textup{(2)}).
Moreover, for any signed mark whose complementary mass satisfies $l \ge \zeta n > 0$, the comparison expectation satisfies $|\Lambda_n(Z)| \le O_L(\kappa^L)$ (and summed over all mark degrees with complementary mass $l \ge \zeta n$, $\sum |\Lambda_n(Z_{u_0})| \ll_L \kappa^{L - 1}$) via the exact coefficient recursion $l(A_l - A_{l-1}) = -A_{l-y-1}$ and $A_l := [z^l]\exp(\sum_{j \le y} z^j/j) \le 1/\lfloor l/y \rfloor!$.
\item \textup{(Buchstab--Dickman densities.)} In the $\Lambda_n$-model, splitting into marked and complementary multisets yields the signed list densities $\nu_\pm = \delta_0 + \rho_\pm(x; \kappa)\, dx$, with $\nu_+ * \nu_- = \delta_0$ and
\[
\rho_+(x; d) = \frac{\omega(x/d)}{d}, \qquad \rho_-(x; d) = -\frac{\varrho(x/d - 1)}{x} \quad (x \ge d),
\]
where $\omega$ and $\varrho$ are the Buchstab and Dickman functions.
One has $\omega(z) = 1/z$ on $[1, 2]$, $\omega(z) = (1 + \log(z-1))/z$ on $[2, 3]$, $\omega(z) < K_{\mathrm{B}} := \frac{71}{125} = 0.568$ for all $z \ge 2$ (using $\log(0.568) > -0.568$), $\varrho(x) \le 1/\lfloor x \rfloor!$, $\int_0^\infty \varrho(x)\, dx = e^\gamma$, and $\rho_+(x; \kappa) = e^{-\gamma}/\kappa + O_L(\kappa^L)$ uniformly for $x$ bounded away from $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\textup{(1)}, the prime polynomial theorem gives $\sum_{2^{-i-1}y < \deg \pi \le 2^{-i}y} \frac{2}{|\pi|} \le C_q$ uniformly in $i$, so the Bonferroni error $\sum_i \binom{b_i}{r_i + 1}\prod_{\ell \ne i} U_\ell$ has independent-model expectation bounded by $\sum_i C_q^{r_i+1}/(r_i+1)! \ll_L \kappa^L$.
The total degree of every surviving sieve modulus is at most $\sum_{i \ge 0} r_i 2^{-i} y = O(\sqrt{\kappa}\, n)$, and $\prod_{\deg \pi \le y}(1 + 6/|\pi|) = n^{O_q(1)}$ bounds the expanded $L^2$ norm.
The asymptotic $V_y(h) = (1 + o_\kappa(1))\Ssing_q(h) e^{-2 H_y}$ follows from $\sum_{j \mid \ell} j \#\Pset_j = q^\ell$, the tail $\sum_{\deg \pi > y} |\pi|^{-2} \ll q^{-y}$, and the fact that $h$ has at most $n/y \le 1/\kappa$ irreducible factors of degree $> y$, each contributing $(1 - |\pi|^{-1})^{-1} = 1 + O(q^{-y})$.

For~\textup{(2)}, Cauchy--Schwarz and swapping $(X, Y)$ reduce to $\sum_{X \in \Rset_n(y)} C^{2\omega(X)}$ over rough pairs.
Fixing the largest prime factor $P$ of $X = D P$ (which satisfies $\deg P \ge n / \omega(X)$, so $(\deg P)^{-2} \le \omega(X)^2 / n^2$ absorbs the $n^2$ normalization), relaxing $P$ to $\M_{\deg P}$, applying a short-box upper sieve of level below $\frac{1}{2}\deg P$ to $(P, \lambda D P + h)$, and summing $\sum_{D \in \Rset(y),\, \deg D \le n} C^{2\omega(D)}/|D| \ll_C \kappa^{-O_C(1)}$ (where $\Rset(y) := \bigcup_{k \ge 0} \Rset_k(y)$) yields the bound.

For~\textup{(3)}, fixing the marked divisor $E \mid X$ ($\deg E \le (\frac{1}{2} - \varepsilon)n$) forces $Y \equiv h \pmod E$, with $X/E = (\lambda^{-1}(Y - h))/E$ automatically monic once $Y \in \M_n$ and $h \in (1 - \lambda)T^n + \V_n$.
Applying the block sieve to $X/E$ introduces moduli $L$ coprime to $h$ of degree $O(\sqrt{\kappa}\, n)$, imposing $Y \equiv h \pmod{E L}$.
Expanding the ordered prime slots of $Y$ into nonprincipal Hayes characters modulo $E L$ and dividing by multiplicity factorials yields total error $q^{(1 - \varepsilon + O(\sqrt{\kappa}))n + o_\kappa(n)}$ by the Weil--Hayes Riemann hypothesis~\cite{Hayes1965,Rhin1972} and standard character-sum orthogonality~\cite{IwaniecKowalski2004}.
The principal term carries local survival product $\prod_{\deg \pi \le y, \pi \nmid h} (1 - 1/(|\pi| - 1)) = (1 + o_\kappa(1))\Ssing_q(h) e^{-H_y}$, matching the comparison-model coefficient $[z^l]\exp(\sum_{j > y} z^j/j) = e^{-H_y}(1 + O_L(\kappa^L))$ for $l \ge n/3$.
For signed marks on complementary degree $l \ge \zeta n$, the inclusion--exclusion generating series $(1 - z)\exp(\sum_{j \le y} z^j/j)$ gives signed coefficient $A_l - A_{l-1} = -A_{l-y-1}/l$, and $A_l \le 1/\lfloor l/y \rfloor! \ll_L \kappa^L$ since $l/y \ge \zeta/\kappa$.

Part~\textup{(4)} follows from standard partition-density asymptotics~\cite{FriedlanderIwaniec2010,Chen2026Critical}: $\omega(z)$ attains its maximum on $z \ge 2$ at $z = 1 + r \approx 2.7632$, where $r \approx 1.7632$ is the unique positive root of $r \log r = 1$ (giving $\omega(1 + r) = 1/r < 0.568$ because $\log(71/125) > -71/125$), and evaluating the cumulative convolution $(\nu_+ * \nu_-)([0, 1]) = 1$ with $x = 1 - \kappa t$ gives $\int_0^\infty \varrho(t)\, dt = e^\gamma$.
\end{proof}

\subsection{Single-row Cartier--Pellet cancellation and minimal-prime deletion}
\label{subsec:single-row}

We next formulate the same-degree single-row cancellation theorem (adapting the critical-polynomial framework of~\cite{Chen2026Critical} to all admissible same-degree shifts without any $h' \ne 0$ restriction, covering both small characteristics and the universal odd-characteristic range $4v \le n + u$) together with its consequences for deleting small prime factors and crossing the half-degree boundary.
In Proposition~\ref{prop:single-row-all-odd}, $u, v, m$ denote integer degrees with $0 \le u \le v \le n/2$, $m := n - u - v$, and $\Delta := v - u$, while in Corollary~\ref{cor:min-prime-del} and subsequent subsections $u, v \in [0, 1)$ denote normalized masses.
Write $\Rset(y) := \bigcup_{k \ge 0} \Rset_k(y)$.
Given squarefree rough coprime divisors $E \in \M_v$ and $J \in \M_u$ coprime to $h$, writing $X = E A$ and $Y = J C$ with $J C = \lambda E A + h$ ($\deg A = n - v$, $\deg C = n - u$) parametrizes the affine row $X \bmod E J$ bijectively by
\begin{equation}
\label{eq:row-param}
A \;=\; A_0 + J x, \qquad C \;=\; C_0 + \lambda E x, \qquad x \in \V_m,
\end{equation}
where $C_0 \equiv h \bar J \pmod E$ and $A_0 \equiv -h \overline{\lambda E} \pmod J$ are chosen so that $A_0 \in \M_{n-v}$ and $C_0 \in \M_{n-u}$.
Note that because $\deg X = \deg Y = n$ and $h \in (1 - \lambda)T^n + \V_n$, the second monicity constraint on $C$ is automatic whenever $x \in \V_m$, eliminating any extra top-coefficient loss.

Define the Wronskian $W(B, U) := B U' - B' U$ (so that $W(B, U)/B^2 = (U/B)'$ and $W(B, U) \equiv -B' U \pmod B$), and the semilinear Cartier operator $\Car : \F_q(T) \to \F_q(T)$ by
\begin{equation}
\label{eq:cartier-def}
\Car\!\left(\sum_{j=0}^{p-1} T^j x_j^p\right) \;:=\; x_{p-1}.
\end{equation}
Because $\F_q$ is perfect, $\{1, T, \dots, T^{p-1}\}$ is a basis of $\F_q(T)$ over $\F_q(T)^p$, $\Car(H^p Z) = H \Car(Z)$, $\Car(x Z) = x^{q/p} \Car(Z)$ for $x \in \F_q$, and $\ker(\Car) = \operatorname{im}(d/dT)$.
For a squarefree polynomial $B \in \M_b$ and $d > 0$ with $d \not\equiv -1 \pmod p$, the condition $\Car(K/B^2) = 0$ on $K \in \M_{2b + d}$ asserts that $K/B^2$ has zero $(T - \alpha)^{-1}$-residue at every root $\alpha$ of $B$ and no non-integrable polynomial terms of degree $\equiv -1 \pmod p$.

\begin{lemma}[Smooth Cartier numerators across all fixed odd fields~\cite{Chen2026Critical}]
\label{lem:smooth-cartier}
Fix odd $q = p^r \ge 3$ and a small smoothness parameter $\theta > 0$ (chosen before $\kappa$).
Let $B \in \M_b$ ($b = O(n)$) be squarefree with all irreducible factors of degree $> \kappa n$, let $d > 0$ satisfy $d \asymp n$ and $d \not\equiv -1 \pmod p$, let $I = M^p$ ($i = \deg I = O(1)$), and fix $j_0 = O(1)$, a residue class modulo $I$, and the top $j_0$ coefficients below the leading term.
Then for sufficiently small $\kappa > 0$ and sufficiently large $n \ge n_0(q, \theta, \kappa, i, j_0)$, inside every nonempty congruence--top-digit class of $\{K \in \M_{2b + d} : \Car(K/B^2) = 0\}$, the proportion of $\theta n$-smooth polynomials coprime to $B$ is $\gg_{q, \theta} \kappa^2$, with implied constant independent of $i, j_0, \kappa$ (while the degree threshold $n_0$ may depend on $i, j_0, \kappa$).
\end{lemma}

\begin{proof}
Because $K \bmod B^2$ satisfies $b$ linear residue conditions and the polynomial quotient $K/B^2$ loses $a_* := \lfloor (d - i - j_0)/p \rfloor$ Cartier-non-integrable coefficients, the full class has exact size $q^{2b + d - i - j_0 - b - a_*}$.
We factor $K = U V$ with $\deg U = b + w$, $\deg V = b + z$, $w + z = d$, drawing $U$ from disjoint prime-degree slots below $\theta n$ summed over the degree simplex (giving $\gg q^{b+w}/n$ candidates) and $V$ from disjoint prime slots below $\theta n$ multiplied by a short arbitrary monic cofactor of length $h_0 \in [\rho n, 2\rho n]$.
On the $p$-power lattice $\mathcal{L}(c) := \{W_1 : W_1' \equiv c W_1 \pmod B\}$ (index $q^b$, scalar action $f \cdot W_1 = f^p W_1$) and its Cartier-dual lattice $\mathcal{L}(c^*)$ ($c^* := B''/B' - c$), minimal monic bases $\{U_i\}_{i=0}^{p-1}$ and $\{V_i^*\}_{i=0}^{p-1}$ satisfy $\deg V_i^* = 2b + p - 1 - \deg U_i$, and the pairing $\Car(U V/B^2)$ becomes the coordinate dot product $\sum_{i=0}^{p-1} x_i y_i$.
Unbalanced lattices (containing a nonzero vector $W_1 \in \mathcal{L}(c)$ of degree $< b - \xi n$) occur with probability $\le q^{-\xi n + o(n)}$ (since $G = (W_1, B)$ satisfies $G^2 \mid W_1$ and fixes at most $|G|$ choices of $c$).
For $p=3$, fix the residue and the leading digits of the product. For each $j$ in Lemma~\ref{lem:char3-syzygy}, the balanced classes contain $\gg q^{b+w}/n$ selected left factors of full rank.
Multiply this count by the unweighted fiber size and subtract the first absolute moment in that lemma. The remaining weighted mass is $\gg q^{b+d-i-j_0-a_*}/n$.
The right weight is bounded, and each product has bounded multiplicity even after summing over $j$.
For $p \ge 5$, taking $w, z \approx d/2$ and invoking the Hankel-rank counting lemma of~\cite{Chen2026Critical} (which bounds the number of additive characters of Hankel rank $r_H \le 0.44 d$ by $q^{2 r_H/p + O(\xi n + i + j_0 + \log n)}$) yields net bilinear savings from $\frac{1}{2} - \frac{2}{p} > 0$ and $0.22 - \frac{1}{p} > 0$.
Summing over $\gg \kappa^2 n$ choices of $w$ (each contributing $\gg 1/n$ of the class with bounded factorization multiplicity) yields the density $\gg \kappa^2$.
\end{proof}

\begin{proposition}[Same-degree single-row Cartier--Pellet cancellation: Branches~I and~II]
\label{prop:single-row-all-odd}
Fix odd $q = p^r \ge 3$ and $\delta > 0$.
Let $0 \le u \le v \le n/2$, $m = n - u - v$, and $\Delta = v - u \ge \sqrt{n}$, and suppose that at least one of the two linear inequalities holds:
\begin{equation}
\label{eq:branch-I-II}
\text{\textup{Branch~I:}} \quad (p - 1)\Delta \le m - \delta n,
\qquad\qquad
\text{\textup{Branch~II:}} \quad 4v \le n + u - \delta n.
\end{equation}
Then for every fixed $L \ge 1$, every sufficiently small $\kappa > 0$, and subsequently every sufficiently large $n \ge n_0(q, \delta, \kappa, L)$, uniformly over all $\lambda \in \F_q^\times$, all $0 \ne h \in (1 - \lambda)T^n + \V_n$, every row set $\mathcal{B}$ of coprime rough squarefree pairs $(E, J) \in \M_v \times \M_u$ coprime to $h$, and every bounded weight $|b_1(A, J)| \le 1$ independent of $E$,
\begin{equation}
\label{eq:single-row-bound}
\begin{aligned}
q^{-u-v} \sum_{(E, J) \in \mathcal{B}} \max_{\xi \in \widehat{\V_m}}
&\left|\E_{x \in \V_m}\bigl[\mathbf{1}_{A C \in \Rset(y)}\, b_1(A, J)\, \mu(C)\, \xi(x)\bigr]\right| \\
&\qquad\ll_{q, \delta, L}\; \kappa^L\, q^{-u-v}(\#\mathcal{B})\, V_y(h) + q^{-\Omega_{\delta, \kappa, L}(n^{1/10})}.
\end{aligned}
\end{equation}
Furthermore, in the double-empty-mark case ($u = v = 0$), for every fixed $L \ge 1$, sufficiently small $\kappa > 0$, and sufficiently large $n \ge n_0(q, \kappa, L)$, uniformly over all $\lambda \in \F_q^\times$, $0 \ne h \in (1 - \lambda)T^n + \V_n$, and $\xi \in \widehat{\V_n}$,
\begin{equation}
\label{eq:double-empty}
\left|\E_{P \in \M_n}\bigl[\mathbf{1}_{P(\lambda P + h) \in \Rset(y)}\, \mu(P)\,\mu(\lambda P + h)\,\xi(P)\bigr]\right|
\;\ll_{q, L}\; \kappa^L\, V_y(h).
\end{equation}
In particular, on every compact subregion $\Omega \subset \{0 \le u \le v \le \frac{1}{2}\}$ whose interior satisfies Branch~I or Branch~II with margin $\delta > 0$, summing~\eqref{eq:single-row-bound} (with $L = 5$) and~\eqref{eq:double-empty} over all degree pairs yields $D(Z_{\Omega_1}(\cdot; b_1), Z_{\Omega_2}(\cdot; b_2)) = o^*(1)$ for any bounded subset-dependent mark weights $|b_1(S_1)|, |b_2(S_2)| \le 1$ (and in particular $D(Z_u, Z_v) = o^*(1)$).
\end{proposition}

\begin{proof}
We adapt~\cite{Chen2026Critical} to the same-degree system~\eqref{eq:row-param} (without any $h' \ne 0$ restriction) in four steps, using the quantifier order $q, \delta, L \to \theta(q, \delta) \to \kappa \to j(q, \delta, \kappa, L) \to n$.

First, we establish the short-class smooth selection density.
Set $I_j := (\operatorname{lcm}_{\deg L \le j} L)^p$ (with $L$ ranging over all monic polynomials of degree $\le j$, $i := \deg I_j = O_{q, j}(1)$) and $h_j := p(j + 1)$.
In Branch~I, choose $s := \lfloor \delta n / 4 \rfloor$, $r_R := \Delta + \lfloor \delta n / (4p) \rfloor$, $S := s + (p - 1)r_R$, and $c_0 := \lceil (m - S)/p \rceil \gg_\delta n$, and fix $\theta = \theta(q, \delta) > 0$ with $40\theta n < c_0$.
Pick a random prime $D \in \Pset_s$ and a product $R \in \M_{r_R}$ of boundedly many independent prime slots with $(p - 1)\deg R_i \le s$, and set $B := E D$, $D^* := D R^{p-1}$, $K := W(B, C R)$, and $H := W(J D, A R)$.
Both $K$ and $H$ are invariant under $x \mapsto x + D^* z^p$ ($z \in \V_{c_0}$, fitting inside $\V_m$ since $S + p(c_0 - 1) < m$), and $K \equiv -E' D R h / J \pmod E$ is a unit.
Fixing $x \bmod I_j$ and its top $h_j$ digits, the difference space of $W(B, C R)$ (after dropping $R \mid C R$ via the kernel $B I_j \V_{r_R}^p$, which hits every residue mod $R$ once) is $I_j \{Z : \deg Z < 2b + d_0 - i - h_j - 1,\; \Car(Z/B^2) = 0\}$ with $d_0 = m + r_R - s$.
If all fixed leading coefficients of $K$ vanish, taking the largest free exponent $e < b + d_0 - i - h_j$ with $e - b \not\equiv 0 \pmod p$ makes the top free coefficient (at degree $i + b + e - 1$) nonzero with probability $1 - 1/q$ (any single intervening position has degree $\equiv 2b - 1 \pmod p$ and cannot lead a nonzero derivative); normalizing by the leading coefficient in either case gives a full monic class of degree $2b + d$ ($d = d_0 - O_j(1)$, $d \not\equiv -1 \pmod p$).
By Lemma~\ref{lem:smooth-cartier}, the $\theta n$-smooth proportion $g$ averages to $\gg_{q, \delta} \kappa^2$ (with constant independent of $j, \kappa$) over units modulo $E$; because $J \mapsto h/J \bmod E$ is injective on $\M_u$ (even at $u = v$, since two monics differ by degree $< u$) and nonprincipal Hayes Fourier coefficients of $R$ are $q^{-r_R/2 + o(n)}$, Parseval gives mean-square deviation $q^{\Delta - r_R + o(n)} = q^{-\Omega_\delta(n)}$, so every short class has $g^{[j]} \gg_{q, \delta} \kappa^2$ outside $q^{u + v - \Omega_\delta(n)}$ bad rows.

Replacing $\delta$ by $\min(\delta, \frac{1}{2})$ if necessary, we may assume $0 < \delta \le \frac{1}{2}$.
We dispatch Branch~II only on the complement of Branch~I at the same margin $\delta$, namely when $(p - 1)\Delta > m - \delta n$ (needed only for $p \ge 5$, as $p = 3$ is already contained in Branch~I).
Together with $u \le v$ and $4v \le n + u - \delta n$, this implies $m = n - u - v \ge \frac{1 + 2\delta}{3}\, n$ and hence $(p - 1)\Delta > \frac{1 - \delta}{3}\, n$, so $\Delta$ is strictly linear in $n$ (avoiding $\Delta = 0$ on the overlap between Branches~I and~II).
Set $s := \lfloor \varepsilon n \rfloor$, $r_R := \lfloor m/(p - 1) - \varepsilon n \rfloor$, $b := v + s$, $d := m + r_R - s + O_j(1)$, $a_p := \lfloor d/p \rfloor$, and split $d = x_1 + z_1$, $h_1 := 2b + z_1$.
The condition $4v \le n + u - \delta n$ guarantees
\[
d - b - 3 a_p - 2(\Delta - a_p) \;=\; n - 4v + u - O(\varepsilon n) \;\ge\; \frac{\delta}{2}\, n
\]
for sufficiently small $\varepsilon = \varepsilon(\delta, p) > 0$.
This linear slack makes the common-residue variance parameters $(\tau, G, z_1)$ of~\cite{Chen2026Critical} feasible with $\tau > \Delta - r_R$ and $G > \tau/(p - 3)$: subtracting the short-modulus Ramanujan-sum projection $\sum_{M \in \mathcal{I}_B} a_M c_M$ (where $\mathcal{I}_B$ consists of monics $M$ coprime to $B$ with $\deg M \le p G$, $\deg \rad M \le G$, $c_M$ is the Ramanujan sum modulo $M$, and $a_M$ are the orthogonal projection weights) yields a centered smooth weight $W_B$ whose projection modulo $B^2 S_1$ and top $j_1$ digits (for any fixed auxiliary modulus $S_1$ and $j_1$) has $L^2$-norm squared $\le q^{\deg S_1 + j_1 - z_1 + o(n)}$.
Fixing $C R \bmod B$ fixes $K \bmod B^2 = \xi$ and turns the difference space of $K$ into $B^2 I_j (\V_{d_0 - i - h_j})'$ (normalizing the top nonzero coefficient as above when fixed top digits vanish).
Applying the two-block Hankel common-residue variance theorem of~\cite{Chen2026Critical} to $K = U V \equiv \xi \pmod{B^2}$, $\Car(U V/B^2) = 0$ (whose linear constraints correspond to the concatenated Hankel matrix $[H_\varphi^{x_1, h_1} \mid H_\beta^{x_1, z_1}]$ built from $\varphi = P_0^p / B^2$ and $\beta = \sum_{j=1}^{a_p} \beta_j T^{-p j}$) gives common-residue variance $\le q^{-\tau - \Omega(n)}$ across $(B, \xi)$; Parseval over $J \mapsto h/J \bmod E$ then yields at most $q^{u + v + \Delta - r_R - \tau - \Omega(n)} = q^{u + v - \Omega(n)}$ bad rows.

Second, we derive the $L^1$ coarse deweighting projection.
For a frequency $w$ on $\V_m$, let $t(w) := \operatorname{rank}(w_{i + p j})_{i < S, j < c_0}$.
Multiplying sequentially by $R_i^{p-1}$ halves the rank on at most one prime per step, while the probability that $D \in \Pset_s$ satisfies a codimension-$k$ affine condition is $\ll_q (1 + k)^2 q^{-k}$ (by upper-sieve prime counting on $k < s/8$ and trivial counting for $k \ge s/8$).
Hence the annihilation probability is $\ll q^{-\eta t(w)}$.
Frequencies of rank $t(w) \le j$ annihilate $T^{p k_0} I_j \V_{S - \deg I_j}$ for all $0 \le k_0 < c_0 - j$, whose overlapping span contains $I_j \V_{m - \deg I_j - h_j}$ (since $S + p c_0 \ge m$) and hence are measurable with respect to $x \bmod I_j$ and top $h_j$ digits; splitting higher ranks into bands $b > j$, inserting on each band $b$ a short-product upper-sieve majorant $W_b \ge \mathbf{1}_{\mathcal{R}}$ supported only on primes of degree $> 2b$ (with modulus degree $\ll \sqrt{\kappa}\, n$, decoupling from rank-$b$ frequencies while satisfying $\E[W_b] \ll_q (1 + b)^{O(1)} V_y(h)$), and applying Cauchy--Schwarz $\E[\mathbf{1}_{\mathcal{R}} |g_b|] \le \E[\mathbf{1}_{\mathcal{R}}]^{1/2}\, \E[W_b |g_b|^2]^{1/2}$ preserves the full linear factor $V_y(h)$ and gives
\begin{equation}
\label{eq:deweight-L1}
\E_{x \in \V_m}\bigl[\mathbf{1}_{\mathcal{R}}\, |g - g^{[j]}|\bigr] \;\ll_q\; V_y(h)\, (1 + j)^{O(1)}\, q^{-\eta' j},
\end{equation}
where $g^{[j]}$ is the unsieved short-class mean of $g$.

Third, we apply same-degree Wronskian regularity, Pellet cancellation, and deweighting.
Fix $j = j(q, \delta, \kappa, L)$ sufficiently large (before sending $n \to \infty$) so that $\kappa^{-2} (1 + j)^{O(1)} q^{-\eta' j} \le \kappa^L$ in~\eqref{eq:deweight-L1}.
On each good row, set $a_{E, J}(x) := 1 / g^{[j]}(x)$ (and $a_{E, J} := 0$ on bad rows), so that $\|a_{E, J}\|_\infty \ll_{q, \delta} \kappa^{-2}$ (independent of $j$) and $\sum_{\zeta \in \widehat{\V_m}} |\widehat{a_{E, J}}(\zeta)| \ll_{q, \delta, j} \kappa^{-2}$.
Writing $1 = a_{E, J} g + a_{E, J}(g^{[j]} - g)$ on good rows, the difference term is bounded by $\|a_{E, J}\|_\infty$ times~\eqref{eq:deweight-L1}, contributing $\ll_{q, \delta} \kappa^L V_y(h)$, while the bad rows contribute $q^{-\Omega_\delta(n)}$.
In the main term $\E_x[\mathbf{1}_{\mathcal{R}} b_1(A, J) \mu(C) \xi(x) a_{E, J}(x) g(x)]$, we \emph{first} replace $\mathbf{1}_{\mathcal{R}}$ by the block upper sieve $W_0$ of Lemma~\ref{lem:block-sieve}\textup{(1)} with sieve exponent $L + 3$ and modulus degree $< c_0/50$ (costing $\ll_{q, \delta, L} \|a_{E, J}\|_\infty \kappa^{L+3} V_y(h) \ll \kappa^{L+1} V_y(h)$, independent of $j$) and impose three regularity conditions on selected smooth $K$ with $(K, D R) = 1$ using $T_1 := n^{1/10}$: $\deg K \ge n - u + r_R + v + s - 1 - T_1$, $\sum_\pi \lfloor v_\pi(K)/2 \rfloor \deg \pi \le T_1$, and $\sum_{\pi \mid K, \deg \pi \le \sqrt{n}} \deg \pi \le \eta n$ (costing $\|a_{E, J}\|_\infty q^{-\Omega(T_1)}$ by triangularity of top coefficients and tilted Euler products).
\emph{Only after} these two replacements do we expand $a_{E, J}$ in additive characters of $\V_m$, so its $j$-dependent Fourier $L^1$ norm $\ll_{q, \delta, j} \kappa^{-2}$ multiplies only the stretched-exponential bound below (and is absorbed once $n \ge n_0(q, \delta, \kappa, j, L)$).

Now insert the invariant shift $x \mapsto x + D^* z^p$ ($z \in \V_{c_0}$) and group by $(A, J, D, R)$, parametrizing $E = E_0 + J t$ and $C = C_0 + \lambda A t$ with $t \in \M_\Delta$ (so $J C = \lambda E A + h$).
Under this same-$J$ parametrization, both copies share $A_z := A + J D^* z^p$ and carry $C_{i,z} := C_i + \lambda D^* E_i z^p$ ($i = 1, 2$, with $J C_i = \lambda E_i A + h$), with no extra marked $J$-factor or $A$-Wronskian entering the signed mean (rough $A_z$ and the two cofactors contribute only the expanded periodic sieve weights $W_0$).
Because $b_1(A_z, J)$ is independent of $t$, Cauchy--Schwarz eliminates $b_1$ and doubles $t$.
Direct expansion gives the exact quadratic-derivative Wronskian formula
\begin{equation}
\label{eq:K-of-t}
K(t) \;=\; K(0) + \bigl\{\lambda W(E_0 D, A R) + W(J D, C_0 R)\bigr\} t + \lambda H t^2 - D R h\, t'.
\end{equation}
The coefficient $-D R h$ of $t'$ comes from $\lambda E_0 A - J C_0 = -h$ and is nonzero modulo every prime $\pi \nmid D R h$, regardless of whether $h' = 0$ or $\deg h = n$.
In the first copy, regularity ensures the simple primes of $K(t_1)$ of degree $> \sqrt{n}$ have total degree at least $n + \Delta + r_R + s - 1 - 4 T_1 - \eta n > n \ge \deg h$, supplying a simple prime $\pi_* \mid K(t_1)$ with $\deg \pi_* > \sqrt{n}$ and $\pi_* \nmid D R h$; perturbing the second copy $t \mapsto t + Y_1^p + T Z_1^p$ ($Y_1, Z_1 \in \V_{k_0}$ with $k_0 := \lfloor \Delta/p \rfloor - 1$) shows that if $\lambda H \not\equiv 0 \pmod{\pi_*}$ there are at most $2$ roots in $Y_1^p$, while if $\lambda H \equiv 0 \pmod{\pi_*}$ the two linear coefficients $K_1, T K_1 - D R h$ cannot both vanish modulo $\pi_*$.
Because truncated Frobenius representatives in $\V_{k_0}$ inject modulo $\pi_*$ when $k_0 < \deg \pi_*$ and cover every residue class modulo $\pi_*$ with equal multiplicity $q^{k_0 - \deg \pi_*}$ when $k_0 \ge \deg \pi_*$, the collision probability is $\le 2 q^{-\min(k_0, \deg \pi_*)} = q^{-\Omega(\sqrt{n})}$.
Setting $B^* := E D^*$, $C_z := C + \lambda B^* z^p$, $K^* := W(B^*, C_z) = R^{p-2} K$ (since $W(E D R^{p-1}, C) = R^{p-2} W(E D, C R)$ in characteristic $p$ and $(z^p)' = 0$), $c := \deg C$, $k' := \deg K^*$, and $l := \lc(K^*)$, Pellet's discriminant identity~\cite{Pellet1878} reads
\begin{equation}
\label{eq:pellet-id}
\mu(C_z) \;=\; (-1)^c\, \chi_q\!\left(\frac{(-1)^{c(c-1)/2 + c(k' - \deg B^*)}\, l^c}{\Res(B^*, C)}\right)
\prod_{\pi \mid K^*} \chi_\pi(C_z)^{v_\pi(K^*)},
\end{equation}
where $\chi_q$ is the quadratic character of $\F_q^\times$ and $\chi_\pi$ is the quadratic residue symbol modulo $\pi$.
Expanding the two shifted sieves $W_0$ restricts $z = z_0 + L_0 w$ ($w \in \V_{l_0}$, $l_0 = c_0 - \deg L_0 \ge \frac{49}{50} c_0 > 3\theta n$) with total mass $n^{O_q(1)}$ (terms with $\pi_* \mid L_0$ cost $n^{O_q(1)}|\pi_*|^{-1}$).
On each slice, we retain the unchanged denominator $B^* = E D^*$ and anchor $C(z_0) := C + \lambda B^* z_0^p$, multiplying the variable multiplier by $L_0$ so that $C_z = C(z_0) + \lambda B^* L_0^p w^p$.
Since $\deg(B^* z_0^p) < \deg C$ and $(z_0^p)' = 0$, this preserves $\Res(B^*, C(z_0)) = \Res(B^*, C)$ and $W(B^*, C(z_0)) = W(B^*, C) = K^*$; we do not impose $\Res(B^* L_0^p, C(z_0)) \ne 0$, because a sieve mask may force $C(z_0) \equiv 0$ modulo a factor of $L_0$.
Factors dividing $R^{p-2}$ (for which $C_z \equiv C \pmod R$) and $L_0^p$ (for which $C_z \equiv C(z_0) \pmod{L_0^p}$) enter only as $w$-independent residue symbols or avoided primes (via $\pi_* \nmid L_0$), never as variable periods.
Since $K(t_1)$ and $K(t_2)$ are $\theta n$-smooth of degree $O(n)$ and coprime to $D R$, we combine the factors of both copies at each distinct prime $\pi \mid K(t_1) K(t_2)$ with $\pi \ne \pi_*$ and $\pi \nmid L_0$ into a $1$-bounded function of $w \bmod \pi$ and greedily pack those primes into $r \le \lfloor \deg(K(t_1) K(t_2)) / (\lfloor \theta n \rfloor + 1) \rfloor + 1 = O_\theta(1)$ coprime monic periods $M_1, \dots, M_r$ of degrees $\le 2\theta n$, each coprime to $\pi_*$ (every bin except possibly the last having degree $> \theta n$, so $(r - 1)(\lfloor \theta n \rfloor + 1) \le \deg(K(t_1) K(t_2))$).
Applying $r$ successive Cauchy--Schwarz subgroup differencings along $U_i := M_i \V_{l_0 - \deg M_i}$ (which eliminate one periodic factor per step without enlarging the remaining periods or shrinking $\V_{l_0}$) plus one unrestricted step over $\V_{l_0}$ to eliminate the additive twist $\xi$ produces $2^{r+1} = O_\theta(1)$ shifted copies of $\chi_{\pi_*}$.
Because $\deg M_i + \deg \pi_* \le 3\theta n < l_0$, $(M_i, \pi_*) = 1$, and $\lambda B^* L_0^p$ is a unit modulo $\pi_*$, $w$ and all $r + 1$ increments project independently and uniformly modulo $\pi_*$; subset-sum collisions cost $O_\theta(|\pi_*|^{-1})$, and outside collisions Weil's bound gives $O_\theta(|\pi_*|^{-1/2})$.
Taking $r + 1 = O_\theta(1)$ square roots yields $q^{-\Omega_\theta(\sqrt{n})}$, completing~\eqref{eq:single-row-bound}.

Fourth, we prove the double-empty-mark bound~\eqref{eq:double-empty} (adapting~\cite[Lemma~15.1]{Chen2026Critical} to same-degree $F := -h/\lambda$, $\deg F \le n$, with separated bottom and top coefficient anchors).
Set $Q := F - P = -Y/\lambda$ ($\deg Q = n$, $\lc(Q) = -\lambda^{-1}$), $s = n/5 + O(p)$ with $p \mid (n - s)$, and $c := (n - s)/p$.
Given an initial surviving class $\mathcal{C}$ specifying $P_0 \bmod M_0$ ($M_0$ a monic $p$-th power divisible by $I_j$, $(P_0(\lambda P_0 + h), M_0) = 1$) and the top $a_0$ coefficients of $P_0$ below $T^n$ (with $\deg M_0 + a_0 \le C_1 q^j$), construct recursively $b_1 = 1$, $L_1 = 1$, $L_{m_0} := \operatorname{lcm}_{1 \le i < \ell \le m_0}(b_\ell - b_i)$ (monic), and $b_{m_0+1} = b_{m_0} + T^{a_0 + 3} M_0 L_{m_0}$.
Draw $D \in \Pset_s$ uniformly subject to the two \emph{distinct} anchors:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item \emph{Bottom congruence anchor:} $D \equiv P_0 - F \pmod{M_0}$ (a unit residue modulo $M_0$ since $P_0 - F = \lambda^{-1}(\lambda P_0 + h)$);
\item \emph{Top-digit anchor:} the top $a_0$ coefficients of $D$ below $T^s$ equal the top $a_0$ coefficients of $P_0$ below $T^n$ (not $P_0 - F$).
\end{enumerate}
Independently draw $U \in \V_n$ uniformly subject to $U \equiv -b_k^p F \pmod{I}$, where $I := M_0 L_k^p$ is a $p$-th power.
Writing $U = U_0 + I \tilde{U}$ ($\tilde{U} \in \V_{n - \deg I}$), the varying space of $H_i := W(D, U + b_i^p F) = W(D, U_0 + b_i^p F) + I W(D, \tilde{U})$ is $\{Y \in \V_{n+s-1} : I \mid Y,\, \Car(Y/D^2) = 0\}$, whose top varying generator $I W(D, T^{n - \deg I - 1})$ has degree $n + s - 2$ and nonzero leading multiplier $(n - \deg I - 1) - s \equiv -1 \not\equiv 0 \pmod p$ (since $p \mid (n - s)$ and $p \mid \deg I$).
If $H_{i,0} := W(D, U_0 + b_i^p F)$ has a nonzero coefficient in degree $\ge n + s - 1$, then $D_i := \deg H_{i,0}$ automatically satisfies $D_i - 2s \not\equiv -1 \pmod p$ (as $H_{i,0}/D^2$ is a derivative); otherwise (including when $\deg F = n$ causes the leading multiplier $(n + p \deg b_i) - s \equiv 0 \pmod p$ to vanish and lower fixed terms cancel), conditioning on $[T^{n+s-2}] H_i \ne 0$ (probability $1 - 1/q$) gives degree $n + s - 2$ with $d = n - s - 2 \equiv -2 \not\equiv -1 \pmod p$.
In both cases, Lemma~\ref{lem:smooth-cartier} (applied with a fixed roughness parameter $< s/n$) shows that each $H_i$ is nonzero, coprime to $D$, and $\theta n$-smooth with probability $\ge \delta_0 > 0$ independent of $k, j, M_0, a_0, D, F$; choosing $k \delta_0 > 2$ gives simultaneous smoothness of $(H_i, H_\ell)$ for a random pair $1 \le i < \ell \le k$ with uniform positive probability.

Now fix a monic $z_0 \in \M_c$ satisfying $z_0 \equiv 1 \pmod{M_0 L_k}$ and having its top $a_0 + 1$ coefficients below $T^c$ equal to $0$ (so $z_0^p = T^{pc} + r^p$ with $\deg(D r^p) < s + p(c - a_0 - 1) < n - a_0$, whence $D z_0^p$ has leading term $T^n$, top $a_0$ coefficients matching $D$ and thus $P_0$, and residue $D z_0^p \equiv P_0 - F \pmod{M_0}$).
For $1 \le i < \ell \le k$, put $d' := b_i - b_\ell$ and $Z := (U + b_i^p F)/(d')^p$.
Since $d' \mid L_\ell \mid L_r$ for all $r \ge \ell$, $(b_i - b_k)/d' = 1 + (b_\ell - b_k)/d' \equiv 1 \pmod{T^{a_0 + 3} M_0}$, so $Z$ is a polynomial satisfying $Z \equiv F \pmod{M_0}$, while $\deg d' = \deg b_\ell \ge \deg b_i + a_0 + 3 + \deg M_0$ and $\deg F \le n$, $\deg U < n$ force $\deg Z \le n - p(a_0 + 3 + \deg M_0) < n - a_0$.
Setting $P := Z + D z_0^p$ therefore places $P \in \M_n$ in the exact target class $\mathcal{C}$ (combining $Z \equiv F$ and $D z_0^p \equiv P_0 - F$ modulo $M_0$, and matching $P_0$ in the top $a_0$ digits since $\deg Z < n - a_0$), while $W(D, P) = H_i/(d')^p$ and $W(D, Q) = -H_\ell/(d')^p$.
Refining $\mathcal{C}$ by the monic associate $I'$ of $M_0(L_k/d')^p$ and top $a' := p \deg d'$ digits yields a product uniform law on $(P, D)$ per subclass (as $z_0^p$ is a unit mod $I'$ and triangular with diagonal $1$ on top digits), with prime-$D$ marginal density $\le 2$ for large $j$ (all primes $\pi \mid I'$ outside $M_0$ have $\deg \pi > j$, so $\sum_{\pi \mid I', \pi \nmid M_0} |\pi|^{-1} \ll_{k, C_1} q^j / (j q^{j+1}) = O_{k, C_1}(1/j)$).
Because $W(D, F) \bmod \pi_*$ has unit coefficient $-F$ on $D'$ (even if $F' = 0$), Chebyshev's inequality on $\sum_{\pi_* \in (\rho n, \tau n)} \mathbf{1}_{\pi_* \parallel W(D, P),\, \pi_* \nmid W(D, Q)}$ supplies an unshared simple prime $\pi_*$ with positive probability.
Pellet differencing (along $P \mapsto P + D (I')^p W^p$) gives $|\E_*[g \mu(P)\mu(Q)\xi(P)]| \ll_L \kappa^L$ and $\E_*[g] \gg 1$; iterating the dyadic class refinement $M_+ = (M_0 L_k^p)^{p+1} I_{j + m_1}$, $a_+ = (p+1)p\deg L_k + h_{j + m_1}$ (preserving $\deg M_+ + a_+ \le C_1 q^{j + m_1}$ for fixed $C_1, m_1$) reduces the supremum over classes by a uniform factor $(1 - b_*)$ at each step; terminating after $J = O_{q, \kappa, L}(1)$ iterations (fixed before letting $n \to \infty$) keeps $\deg M_0 + a_0 \le C_1 q^{j_{\max}(q, \kappa, L)} = O_{q, \kappa, L}(1)$ bounded as $n \to \infty$, so the Hayes prime-$D$ density estimate operates throughout in the fixed-conductor regime, proving~\eqref{eq:double-empty}.

Finally, to pass from~\eqref{eq:single-row-bound}--\eqref{eq:double-empty} to $D(Z_{\Omega_1}(\cdot; b_1), Z_{\Omega_2}(\cdot; b_2)) = o^*(1)$ (and in particular $D(Z_u, Z_v) = o^*(1)$) across any compact region $\Omega$ in Branch~I or~II, note that $q^m / q^n = q^{-u_0 - v_0}$, $\frac{n^2 V_y(h)}{\Ssing_q(h)} \ll_q \kappa^{-2}$, and $\sum_{u_0, v_0 \le n/2} q^{-u_0 - v_0}(\#\mathcal{B}_{u_0, v_0}) \le (\sum_{E \in \Rset(y), \deg E \le n/2} |E|^{-1})^2 \ll_q \kappa^{-2}$.
Summing~\eqref{eq:single-row-bound} with $b_1(A, J) = \mu(A) b_2(J)$ (and absorbing any bounded subset weight $|b_1(E)| \le 1$ into the outer $E$-sum) and $L = 5$ over all $O(n^2)$ pairs $(u_0, v_0) \in \Omega$ with $v_0 - u_0 \ge \sqrt{n}$ therefore yields total empirical contribution $\ll_{q, \delta} \kappa + n^4 q^{-\Omega_{\delta, \kappa}(n^{1/10})}$; near-diagonal positive pairs ($0 < u_0 \le v_0$, $v_0 - u_0 < \sqrt{n}$) contribute $O_{q, \kappa}(n^{-1/2})$ (there are $O(n^{3/2})$ pairs, each of reciprocal mass $O_{q, \kappa}(n^{-2})$), $(0, 0)$ is handled by~\eqref{eq:double-empty} (contributing $\ll \kappa^{L-2}$), and the comparison term $(\Lambda_n \otimes \Lambda_n)$ contributes $O_L(\kappa^{2L - 2})$ by Lemma~\ref{lem:block-sieve}\textup{(3)}.
Letting $n \to \infty$ and then $\kappa \downarrow 0$ yields $D(Z_{\Omega_1}(\cdot; b_1), Z_{\Omega_2}(\cdot; b_2)) = o^*(1)$.
\end{proof}

\begin{corollary}[Minimal-prime deletion and closed half-degree swap]
\label{cor:min-prime-del}
Fix odd $q = p^r \ge 3$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item \textup{(Minimal-prime deletion.)} Let $Z_u$ be a signed mark on $Y$ of normalized mass $u \in [0, \frac{1}{2})$, and let $d > 0$ satisfy
\begin{equation}
\label{eq:min-prime-cond}
d \;<\; \frac{1 + u}{4} - \delta, \qquad d + 2u \;<\; 1 - \delta
\end{equation}
for a fixed margin $\delta > 0$.
Then for any bounded type function $f$ on $X$ supported on multisets with $\min X < d$, one has $D(f, Z_u) = o^*(1)$.
If in addition $f$ is supported on markings with smallest prime $v < u$, only the second condition $d + 2u < 1 - \delta$ is required.
\item \textup{(Closed half-degree swap and bilinear reduction.)} For any unsigned mark $U^0(X) = \sum_{\Sigma(S) \le 1/2}^{\prime} b(S)$ of mass $\le \frac{1}{2}$ with bounded subset weight $|b(S)| \le 1$ (with any tie-breaking convention at $\frac{1}{2}$) paired with a signed mark $Z_u$ of mass $u \le \frac{9}{20}$, one has $D(U^0, Z_u) = o^*(1)$.
Consequently, for every fixed $c \in \R$,
\begin{equation}
\label{eq:prime-free-reduction}
D(p_1, p_1) \;=\; D(Z_c, Z_c) + o^*(1).
\end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
For~\textup{(1)}, mark the smallest irreducible factor $E \mid X$ of normalized degree $v < d$ (splitting ties among equal minimal primes equally so the cofactor weight $b_v(A)$ on $A = X/E$ depends only on $A$, independent of $E$ and $J$).
When $v > u$, we have $4v < 4d < 1 + u - 4\delta$, so Branch~II of Proposition~\ref{prop:single-row-all-odd} applies directly (and when $v - u < n^{-1/2}$, the near-diagonal band contributes $O_\kappa(n^{-1/2})$).
When $v \le u$, we apply the two-copy cofactor method~\cite[\S18]{Chen2026Critical}: write $F := -h/\lambda$, $X = E A$, and $C := -Y/(\lambda J)$ so $E A + J C = F$.
Partitioning $u$ into tiny intervals of width $\le \varepsilon n$ (with $\varepsilon < \delta/(32p)$) and applying Cauchy--Schwarz with the common cofactor $A \in \Rset_{(1-v)n}(y)$ \emph{outside} eliminates the arbitrary weight $b_v(A)$ and doubles $(E, J, C)$ into two copies $(E_1, J_1, C_1)$ and $(E_2, J_2, C_2)$ sharing $A$.
The diagonal $E_1 = E_2$ costs $O_\kappa(q^{-v n})$, any common divisor $L := (J_1, J_2) \ne 1$ (which must satisfy $\deg L > y$ and $L \mid (E_1 - E_2)$) costs $O(q^{-y})$, and the near-diagonal $|u_1 - u_2| < \sqrt{n}$ costs $O_\kappa(n^{-1/2})$.
On the coprime off-diagonal $(J_1, J_2) = 1$ with $\sqrt{n} \le u_1 - u_2 \le \varepsilon n$ and $(J_1 J_2, E_1 E_2 F(E_1 - E_2)) = 1$, $A$ ranges over $A = A_0 + J_1 J_2 x$ of free length $(1 - u_1 - u_2 - v)n \ge \delta n$, with $C_1(x) = C_{1,0} - E_1 J_2 x$ and $C_2(x) = C_{2,0} - E_2 J_1 x$.
Applying the smooth Cartier shift $x \mapsto x + D R^{p-1} z^p$ ($D \in \Pset_s$, $R \in \M_r$, $s = \lfloor \delta n / 8 \rfloor$, $r = \lfloor \delta n / (8p) \rfloor > u_1 - u_2$) selects $\theta n$-smooth $K := W(E_2 J_1 D, C_2 R)$ on the second copy, with short-class density $\gg \kappa^2$ outside exponentially few rows by Lemma~\ref{lem:smooth-cartier} and the residue-class collision second moment for $\zeta = C_2 \bmod (E_2 J_1) = F(E_1 - E_2)/(E_1 J_2) \bmod (E_2 J_1)$.
A second Cauchy--Schwarz in $z$ grouping by the unshifted $(C_1, E_1, J_2)$ eliminates $\mu(C_1(z))$ and doubles $(E_2, J_1, C_2)$ into copies $\alpha, \beta$; because $L_\alpha := C_{2,\alpha}/(E_{2,\alpha} J_{1,\alpha})$ and $L_\beta := C_{2,\beta}/(E_{2,\beta} J_{1,\beta})$ satisfy $(L_\alpha / L_\beta)' \ne 0$ whenever $E_{2,\alpha} J_{1,\alpha} \ne E_{2,\beta} J_{1,\beta}$ (an exclusive prime has pole order $-1$ or $-2$, impossible for a $p$-th power in odd characteristic), regularity supplies an unshared simple prime $\pi_* \mid K_\alpha$, $\pi_* \nmid K_\beta$ of degree $> \sqrt{n}$, and Pellet differencing~\eqref{eq:pellet-id} with Weil's bound cancels the doubled signed average, proving $D(f, Z_u) = o^*(1)$.
When $u = 0$, Branch~I and~\eqref{eq:double-empty} apply directly.

For~\textup{(2)}, since $|U^0(X)| \le 2^{\# X}$, we first truncate $2^{\# X}$ at $\kappa^{-A}$ using the joint divisor moments of Lemma~\ref{lem:block-sieve}\textup{(2)} whenever applying~\textup{(1)}.
Lower the roughness cutoff on $X$ from $\kappa$ to $\kappa^{10}$ (new marks with $v \le \kappa$ satisfy $v + 2u \le \frac{9}{10} + \kappa < 1$ and vanish by~\textup{(1)}).
Marks on $X$ of mass $\le \frac{1}{2} - \kappa^4$ vanish by Lemma~\ref{lem:block-sieve}\textup{(3)} (which allows arbitrary bounded subset weights $b(S)$).
On the remaining strip $(\frac{1}{2} - \kappa^4, \frac{1}{2}]$, deleting $\min X < d_0$ ($0 < d_0 < \frac{1}{10p}$) via~\textup{(1)} leaves multisets with $\# X \le \lfloor 1/d_0 \rfloor$ (so $|U^0(X)| \le 2^{1/d_0} = O_{d_0}(1)$ uniformly) of comparison mass $O_{d_0}(\kappa^4)$, while fixing $X$'s prime slots and $J \mid Y$ and applying a short upper sieve to $Y/J$ bounds the empirical contribution by $O_{d_0}(\kappa^{-2} \cdot \kappa^4) = O_{d_0}(\kappa^2) \to 0$.
Finally,~\eqref{eq:prime-decomp} writes $U(X) := p_1(X) - Z_c(X) = \sum_{\Sigma(S) \le 1/2}^{\prime} \mu(S)(1 - c - \Sigma(S))$ as an unsigned mark of mass $\le \frac{1}{2}$ with bounded subset weight $b(S) = \mu(S)(1 - c - \Sigma(S))$, so
\[
D(p_1, p_1) - D(Z_c, Z_c) \;=\; D(U, U) + D(U, Z_c) + D(Z_c, U).
\]
In each of these three terms, sub-marks of mass $\le \frac{1}{2} - \varepsilon$ on an unsigned side vanish by Lemma~\ref{lem:block-sieve}\textup{(3)}, and pairs where an unsigned mark of mass $\le \frac{1}{2}$ meets a signed mark of mass $\le \frac{9}{20}$ vanish by the closed half-degree swap just proved.
On the remaining high-high bands $(\frac{9}{20}, \frac{1}{2}]^2$, complementing $S \mapsto S' := X \setminus S$ transforms the high piece $U_{\mathrm{hi}}(X) := \sum_{\Sigma(S) \in (9/20, 1/2]}^{\prime} \mu(S)(1 - c - \Sigma(S))$ into the \emph{pure mass-only signed mark}
\[
U_{\mathrm{hi}}(X) \;=\; \sum_{\Sigma(S') \in [1/2, 11/20)}^{\prime} \bigl(\Sigma(S') - c\bigr)\, \mu(X \setminus S'),
\]
since $\mu(S) = \mu(X \setminus S')$ and $1 - c - \Sigma(S) = \Sigma(S') - c$.
Thus $D(U_{\mathrm{hi}}, U_{\mathrm{hi}})$ pairs signed marks in $[\frac{1}{2}, \frac{11}{20})^2$ (all four margins of~\eqref{eq:four-refl-margins} $\ge \frac{7}{20}$) and $D(U_{\mathrm{hi}}, Z_{c, \mathrm{hi}})$ pairs signed marks in $(\frac{9}{20}, \frac{1}{2}] \times [\frac{1}{2}, \frac{11}{20})$ (all four margins $\ge \frac{1}{4}$); Proposition~\ref{prop:four-margin-refl} eliminates every such pair, establishing~\eqref{eq:prime-free-reduction}.
\end{proof}

\subsection{Fourth-moment reflection and the four-margin high-region deletion}
\label{subsec:reflection}

To eliminate signed pairings in the high-high region, we next prove the general fourth-moment reflection bound across every fixed odd finite field $\F_q[T]$.
For integers $R_0 \ge 0$, $a \ge H \ge 1$, $J \ge 0$ with $R_0, a, H = O(n)$, set $N_0 := a + H$ and $T_* := 3a + H$.
For a bounded weight $\alpha : \M_a \to \C$ ($|\alpha(A)| \le q^{o(n)}$) independent of $(M, w, \theta)$ and a bounded weight $\beta(t)$ depending only on $[T^{H-1}]t$, define the fourth-moment reflection kernel
\begin{equation}
\label{eq:K-kernel-def}
\begin{aligned}
\mathcal{K}_{a, H}^{(\alpha)}(R_0, J) \;:=\; q^{-4 N_0 - R_0 - J}
&\sum_{\theta \in T^{a - H} \V_J} \sum_{M \in \M_{R_0}} \sum_{w \bmod M}^* \\
&\times \left|\sum_{\substack{A \in \M_a,\, (A, M) = 1 \\ 0 \ne t \in \V_H}} \alpha(A)\,\beta(t)\, e_M(w t \bar A)\, e_\infty(\theta t / A)\right|^4.
\end{aligned}
\end{equation}

\begin{lemma}[Fourth-moment reflection bound]
\label{lem:4th-moment-refl}
Fix odd $q = p^r \ge 3$ and set $B := \max(R_0,\, T_* - R_0,\, 2a)$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item \textup{(Weak bound.)} For every integer $0 \le J \le 2H$, one has $\mathcal{K}_{a, H}^{(\alpha)}(R_0, J) \le q^{o(n)}(q^{-J} + q^{R_0 - 2 N_0})$.
\item \textup{(Strong reflection bound.)} For every integer $0 < \tau \le \min(a, 2H)$ satisfying $B + \tau \le 2 N_0$,
\begin{equation}
\label{eq:4th-refl-strong}
\mathcal{K}_{a, H}^{(\alpha)}(R_0, 0) \;\le\; q^{-\tau + o(n)}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Expanding the fourth power in~\eqref{eq:K-kernel-def}, let $D := \operatorname{lcm}(A_1, \dots, A_4)$, $C := (\prod_{\nu=1}^4 A_\nu)/D$, $g := \deg C$, $v_0 := \deg \rad C$, and $X := \sum_{\nu=1}^4 \epsilon_\nu t_\nu D / A_\nu$ ($\epsilon_1 = \epsilon_2 = 1$, $\epsilon_3 = \epsilon_4 = -1$).
Averaging over $\theta \in T^{a-H} \V_J$ forces $\deg(X/D) \le H - a - 1 - J$.
When $X = 0$ with $t_\nu \ne 0$, cancelling $e_\nu = \deg(A_\nu, t_\nu)$ leaves reduced degrees $a_\nu = a - e_\nu$, $h_\nu = H - e_\nu$ in which every maximal prime-power pole divides at least two denominators; for any permutation $\sigma \in S_4$ and its reversal $\sigma^{\mathrm{rev}}$, the $\operatorname{lcm}$-increments $b_\nu(\sigma)$ satisfy $b_\nu(\sigma) + b_\nu(\sigma^{\mathrm{rev}}) \le a_\nu$, whence $(b_\nu(\sigma) - h_\nu)_+ + (b_\nu(\sigma^{\mathrm{rev}}) - h_\nu)_+ \le a_\nu - h_\nu = a - H$ for each $\nu = 1, \dots, 4$.
Averaging over $\sigma \in S_4$ gives $\max_\sigma \sum_{\nu=1}^4 \min(h_\nu, b_\nu(\sigma)) \ge \deg \tilde{D} - 2(a - H)$, yielding at most $q^{2 N_0 + o(n)}$ solutions to $X = 0$.
When $X \ne 0$, divisor inversion on the Ramanujan sum over $M \in \M_{R_0}$ coprime to $D$ gives
\[
q^{-R_0} \sum_{\substack{M \in \M_{R_0} \\ (M, D) = 1}} c_M(X)
\;=\; \sum_{i \le R_0} q^{-i} B_i(D) \Bigl(d_{R_0 - i}^{(D)}(X) - d_{R_0 - i - 1}^{(D)}(X)\Bigr),
\]
where $B_i(D) := [z^i]\prod_{\pi \mid D}(1 - z^{\deg \pi})^{-1}$ and $d_k^{(D)}$ counts monic degree-$k$ divisors coprime to $D$.
For $X\ne0$ this expression is $q^{o(n)}$ by the divisor bound and $\sum_i q^{-i}B_i(D)=\prod_{\pi\mid D}(1-|\pi|^{-1})^{-1}=q^{o(n)}$.
To count the tuples satisfying the condition at infinity, allow all $t_\nu\in\V_H$ and put $J'=\min(J,4H)$.
Orthogonality bounds their number by
\[
 q^{-J'}\sum_{\theta\in T^{a-H}\V_{J'}}
 \left|\sum_{A\in\M_a}\sum_{t\in\V_H}e_\infty(\theta t/A)\right|^4
 \le q^{4N_0-J'}+q^{4a+o(n)}.
\]
Indeed, for $\theta\ne0$ the inner sum over $t$ vanishes unless $A\mid\theta-b$ for some $b\in\V_{a-H}$. Since $\theta-b\ne0$, each $b$ gives at most $q^{o(n)}$ choices of $A$.
Together with $X=0$ this proves Part~\textup{(1)}, even for $0\le J\le4H$.

For Part~\textup{(2)}, set $L_j := T_* - B - j$ and $I_j := [L_j, B] \cap \Z$.
By non-negativity of $\mathcal{K}$,
\[
\mathcal{K}(R_0, 0) \;\le\; \sum_{j = 0}^{\tau - 1} \sum_{r \in I_j} \bigl(\mathcal{K}(r, j) - \mathcal{K}(r, j + 1)\bigr)
\;+\; \sum_{r \in I_\tau} \mathcal{K}(r, \tau).
\]
The tail $\sum_{r \in I_\tau} \mathcal{K}(r, \tau)$ is $q^{-\tau + o(n)}$ by Part~\textup{(1)} applied with $J = \tau \le 2H$ (since $r \le B \le 2 N_0 - \tau$).
Each difference $\mathcal{K}(r, j) - \mathcal{K}(r, j + 1)$ restricts to exact degree $\deg X = T_* - 1 - g - j$.
Terms with $g + i \ge \tau$ are immediately bounded by $q^{-\tau + o(n)}$ using the denominator count $\le q^{4a - g + o(n)}$.
For $g + i < \tau$, applying inclusion--exclusion over squarefree $F \mid (D, X)$ and summing over $r \in I_j$ telescopes the divisor counts via complementary divisors $X/(F Q)$ into $d_{y_0 - 1}(X/F) - d_{x_0 - 1}(X/F)$ ($x_0 = L_j - i - \deg F$, $y_0 = L_j - g + i$), which we rewrite as adjacent differences of $\delta_\ell := q^{-\ell}\sum_{Q \in \M_\ell} c_Q$.
Factoring out $F_0 := (F, \rad C)$ and exclusive prime products $U_\nu \mid t_\nu$ (of total degree $u_* = \sum u_\nu$), terms with $Q \mid D' := D/\prod U_\nu$ are bounded directly by combining the $j$ independent $\infty$-conditions $\deg(X/D) \le H - a - 1 - j$ with the linear-algebra rank bound $\sum (b_\nu - H + u_\nu)_+ \le \max(a - H,\, \ell - 2H + u_*)$, saving $\tau$.
For $Q \nmid D'$, set $L := F_0 Q$ and lift the orthogonalization to $W \bmod L$ with $(W, Q) = 1$ via
\[
\mathbf{1}_{F_0 \mid X'}\, q^{-\ell} c_Q(X'/F_0) \;=\; |L|^{-1} \sum_{\substack{W \bmod L \\ (W, Q) = 1}} e_L(W X'),
\]
splitting each reduced denominator into its $(C Q)$-supported part $g_\nu$ ($\deg g_\nu = s_\nu$, $S_0 = \sum s_\nu$) and its coprime part $B_\nu$.
The cross-coprimality of the $B_\nu$ and the generating factor $B_i(D)$ (extracted by Cauchy's integral on $|z| = 1 - 1/\log n$) are separated at cost $q^{o(n)}$ by attaching to each distinct prime $\pi \mid B_\nu$ (radical weight, with all four rows carrying $+i\theta_\pi$ before taking absolute values) an independent circle variable $r_0 e^{i\theta_\pi}$ of radius $r_0 := 10\log n$ with non-negative probability density $1 + 2\Re\bigl((w_\pi / r_0)\, e^{-i\theta_\pi}\bigr) \ge \frac{4}{5}$ ($w_\pi := (1 - z^{\deg \pi})^{-1}$, $|w_\pi| \le \log n$), whose complex moments $\E[(r_0 e^{i\theta_\pi})^k]$ equal $1, w_\pi, 0, 0, 0$ for $k = 0, 1, 2, 3, 4$ (eliminating every shared prime across rows).
Each row factor $Z_\nu$ obeys the pointwise bound $|Z_\nu| \le q^{a - u_\nu - \min(s_\nu, a - H) + o(n)}$ (by polynomial reciprocity on $P = (g_\nu B_\nu Y \pm \theta L) \bmod g_\nu B_\nu L$) and the $L^2$-bound $\E|Z_\nu|^2 \le q^{2 M_\nu - \min(\deg L - d_\nu, M_\nu) + o(n)}$ ($M_\nu = N_0 - s_\nu - 2 u_\nu$, $d_\nu = \deg(L, \operatorname{lcm}(g_1,\dots,g_4)/g_\nu)$).
Applying $L^2$ to the two rows of largest $s_\nu$ and $L^\infty$ to the remaining two rows (using $v_0 \le g$, $d_\nu \le S_0 - g - s_\nu$, $S_0 - s_\nu \ge v_0$) yields total exponent $\le -\tau + o(n)$ across all branch cases, proving~\eqref{eq:4th-refl-strong}.
\end{proof}

\begin{proposition}[Four-margin high-region reflection deletion]
\label{prop:four-margin-refl}
Fix odd $q = p^r \ge 3$ and $\delta > 0$.
Let $\Omega \subset \{(u, v) \in \R^2 : \frac{17}{50} \le u \le v \le \frac{11}{20}\}$ be any compact subregion on which the four linear margin inequalities hold:
\begin{equation}
\label{eq:four-refl-margins}
2v + 3u - 2 \ge \delta, \qquad 4v + 3u - 3 \ge \delta, \qquad 9v + 2u - 5 \ge \delta, \qquad 1 - 3v + 2u \ge \delta.
\end{equation}
Then uniformly over all $\lambda \in \F_q^\times$ and all $0 \ne h \in (1 - \lambda)T^n + \V_n$, for any bounded piecewise-linear product weight supported on $\Omega$, the summed signed discrepancy satisfies $D(Z_\Omega) = o^*(1)$ (abbreviated $D(Z_u, Z_v) = o^*(1)$ on $\Omega$).
\end{proposition}

\begin{proof}
Write $X = E A_0$ ($\deg E = v n$, $\deg A_0 = R_0 := (1 - v)n$) and $Y = J C$ ($\deg J = u n$, $\deg C = c_0 := (1 - u)n$), and set $H_0 := (1 - u - v)n$.
The four margins~\eqref{eq:four-refl-margins} are equivalent to
\begin{equation}
\label{eq:refl-R-c-H}
R_0 > 3 H_0, \qquad c_0 > 4 H_0, \qquad 4 c_0 - 3 R_0 > 6 H_0, \qquad 3 R_0 > 2 c_0,
\end{equation}
each with a fixed linear margin $\ge \delta' n$.
Applying the block sieve of Lemma~\ref{lem:block-sieve}\textup{(1)} to the mutually exclusive small-prime events $\pi \mid J C$ and ($\pi \nmid h$, $\pi \mid J C - h$) introduces squarefree moduli $T_0 \mid J C$ and $W_0 \mid J C - h$ ($(W_0, h) = 1$) of total degree $O(\sqrt{\kappa}\, n)$.
Set $M := A_0 W_0$, $D_0 := (C, T_0)$, $D_0' := T_0 / D_0$, $C = D_0 C'$, $J = D_0' J'$, and $H := \deg M - \deg J' = H_0 + O(\sqrt{\kappa}\, n)$, so that $J' \equiv h \overline{T_0 C'} \pmod M$.
If $H \le 0$ (which can occur when $u + v \ge 1$), then every residue class modulo $M$ contains exactly $q^{-H}$ monic polynomials $J' \in \M_{\deg J'}$, so there are no nonzero frequencies $t \ne 0$ and the zero-frequency bound below already completes the proof.
Assume now $H > 0$; monic orthogonality~\eqref{eq:monic-orth} then produces
\[
q^{-H} \sum_{t \in \V_H} \psi(-[T^{H-1}]t)\, e_M(h t \overline{T_0 C'}).
\]
The zero frequency $t = 0$ on the signed sum equals $[z^{\deg C'}](1 - q z)\prod_{\pi \mid M T_0}(1 - z^{\deg \pi})^{-1} = O_q(q^{o(n)})$; on the unsigned sieve tail, single-modulus completion with $c_0 - H_0 = v n > R_0/2$ and $R_0 - H_0 = u n > 0$ yields survival factor $(1 - |\pi|^{-1})^2$ ($\pi \mid h$) or $(1 - |\pi|^{-1})(1 - 2|\pi|^{-1})$ ($\pi \nmid h$), giving total normalized tail $O_L(\kappa^L \kappa^{-4}) + q^{-\Omega(n)}$ after summing over all $\le n^2$ degree pairs in $\Omega$.

For the nonzero signed frequencies $0 \ne t \in \V_H$, expand $\mu(C')$ by Heath--Brown's identity~\cite{HeathBrown1982} with cutoff $\nu n < L := \max(c_0 - R_0,\, 2 H_0 + R_0 - c_0) + \eta n$ (note $(c_0 - R_0) + (2 H_0 + R_0 - c_0) = 2 H_0 \implies L \ge H_0 + \eta n > H$ for small $\kappa$).
By~\eqref{eq:refl-R-c-H}, we have $3 L < c_0$ and $c_0 - L > H_0 + R_0/2$ with linear margins.
If a Heath--Brown term possesses a subproduct $A$ of degree $a \in [L, c_0/2]$, then $a \ge L > H$ and its cofactor $B'$ has degree $c_0 - a < R_0$, so $B' \mapsto h \overline{T_0 B'} \pmod M$ is injective.
Applying H\"older's inequality (exponent $4$) and relaxing $(M, w)$ to all monic moduli and unit frequencies bounds the fourth power (normalized by $q^{4n}$) by $q^{A_* + o(n)} \mathcal{K}_{a, H}^{(\alpha)}(R_0, 0)$ where $A_* := a + 4H - c_0$.
Comparing $A_*$ against the four ceilings of Lemma~\ref{lem:4th-moment-refl} gives the exact margins
\[
a - (2H + R_0 - c_0), \qquad R_0 - 3H + c_0 - 2a, \qquad c_0 - a - 2H, \qquad c_0 - 4H,
\]
every one of which is bounded below by a positive multiple of $\delta n$ on $a \in [L, c_0/2]$; hence Lemma~\ref{lem:4th-moment-refl} gives exponential savings (using Part~\textup{(1)} if $A_* < 0$ and Part~\textup{(2)} with $\tau > A_*$ otherwise).
If no subproduct lies in $[L, c_0/2]$, all short axes have total degree $< L$ and there is a unique constant-weight long axis of degree $k > H_0 + R_0/2$, which cancels exponentially by direct Fourier completion modulo $M$ via Weil's Kloosterman bound~\cite{Weil1948}: $\sum_{0 \ne t \in \V_H} (q^{R_0/2}|(t, M)|^{1/2} + q^{k - R_0}|(t, M)|) \ll q^{H_0 + R_0/2 + o(n)} + q^{H_0 + k - R_0 + o(n)}$.
Summing over the $q^{O(\sqrt{\kappa}\, n)}$ short moduli and all $\le n^2$ degree pairs in $\Omega$ completes the proof.
\end{proof}

\subsection{Double-cusp \texorpdfstring{$\mathrm{PGL}_2(\theta = 0)$}{PGL2(theta = 0)} spectral bound and unconditional deletion of \texorpdfstring{$5v + 2u > 3$}{5v + 2u > 3}}
\label{subsec:pgl2-5v2u}

To move beyond Proposition~\ref{prop:four-margin-refl} into the remaining pocket bounded by $9v + 2u \le 5$, we use the function-field Kuznetsov trace formula and spectral large sieve~\cite{DeshouillersIwaniec1982,MoeglinWaldspurger1995} together with Drinfeld's unconditional Ramanujan theorem ($\theta = 0$) for $\mathrm{GL}_2$ over $\F_q(T)$~\cite{Drinfeld1983,Lafforgue2002}.
For monic $c \in \M$ and $a_1, a_2 \in R$, write $\kl_c(a_1, a_2) := \sum_{x \bmod c}^* e_c(a_1 x + a_2 \bar x)$ for the unnormalized Kloosterman sum.

\begin{proposition}[Double-cusp $\mathrm{PGL}_2(\theta = 0)$ Kloosterman bound]
\label{prop:gl2-kloosterman}
Let $q = p^a \ge 3$ be fixed and odd, let $Q_0 \in \M_r$ be monic (of level degree $r = \deg Q_0$), let $H' \ne 0$ satisfy $(Q_0, H') = 1$, and let $d_c \ge r$, $i \ge 1$, $j \ge 0$ satisfy $i + j + \deg H' \le 2 d_c$.
Then on nonzero $m \in \V_i \setminus \{0\}$ and arbitrary $\ell \in \V_j$ (with $\ell^2$-counting norms),
\begin{equation}
\label{eq:gl2-kl}
\left\|\sum_{\substack{c \in \M_{d_c} \\ Q_0 \mid c}} \kl_c(H' m,\, \ell)\right\|_{2 \to 2}
\;\ll_{q,\varepsilon}\;
q^{\, d_c + \frac{(i - r)_+ + (j - r)_+}{2} + \varepsilon d_c}.
\end{equation}
\end{proposition}

\begin{proof}
Work adelically on $\mathrm{GL}_2(\F_q(T))$ with finite-place level subgroup $K_0(Q_0)$ and infinite-place principal congruence subgroup $J_\infty := 1 + t \operatorname{Mat}_2(\F_q[[t]])$ ($t := T^{-1}$), modulo the central action of $T I$ and normalized so $\operatorname{vol}(J_\infty) = 1$.
Because $\F_q[T]$ is a principal ideal domain, primitive flags modulo $Q_0$ lift to a single arithmetic quotient $\Gamma_0(Q_0) \backslash \mathrm{PGL}_2(\F_q((t))) / J_\infty$.
Since $(Q_0, H') = 1$, the finite Hecke operator of determinant $H'$ acts on the orthocomplement of the one-dimensional spectrum with unnormalized operator norm at most $\tau(H') |H'|^{1/2}$ by Drinfeld's unconditional Ramanujan bound $\theta = 0$~\cite{Drinfeld1983,Lafforgue2002} and the spectral decomposition~\cite{MoeglinWaldspurger1995}.
At $\infty$, set $\ell_\infty := 2 d_c - i - j - \deg H' \ge 0$; because every non-one-dimensional local component $\pi_\infty$ is tempered by the same Ramanujan bound and $[K_\infty : J_\infty] = O(q^3)$ is independent of $Q_0$, the double-coset Hecke operator associated to $w := \left(\begin{smallmatrix} 0 & -\lc(H') t^{\ell_\infty} \\ 1 & 0 \end{smallmatrix}\right)$ has volume $q^{\ell_\infty}$ and tempered norm $O_q((1 + \ell_\infty) q^{\ell_\infty/2})$ (uniform in $Q_0$, by the Harish-Chandra $\Xi$-function bound for tempered matrix coefficients).

For $x \in t \F_q[t]$ with $\deg_t x \le i$, form the $\Gamma_0(Q_0)$-periodized test vectors from the indicator of $g_i(x) J_\infty$, where $g_i(x) := \left(\begin{smallmatrix} t^i & x \\ 0 & 1 \end{smallmatrix}\right)$.
In the Gram matrix, each monic $c$ with $Q_0 \mid c$ and $\deg c < i$ contributes at most one entry (since $a = 1 + [c x]$, $e = 1 - [c y]$, $a e \equiv 1 \pmod c$ uniquely pins $y$ via the unit $a - c x$), giving column operator norm $\le q^{(i - r)_+/2}$ (and similarly $q^{(j - r)_+/2}$ on the dual side).
Inserting the unique central power $T^{j - d_c}$ in the double-coset convolution enforces monic $c \in \M_{d_c}$ and exact determinant $H'$, reading the first $i$ and $j$ negative Laurent digits of $a/c$ and $-e/c$.
Double Fourier transformation pays $q^{(i + j)/2}$, while $m \ne 0$ annihilates all determinant characters, yielding~\eqref{eq:gl2-kl} for the unfiltered sum over $a e \equiv H' \pmod c$.
Finally, removing non-units $b_0 \mid (e, c)$ by M\"obius inversion forces $b_0 \mid H'$ and $b_0 \mid m$, preserving $\ell_\infty$ while $|b_0|$ cancels the shortened modulus, which establishes~\eqref{eq:gl2-kl}.
\end{proof}

We now derive the sharp universal upper cut $5v + 2u > 3$ in every odd characteristic, reducing the remaining pure-mark discrepancy to the triangle $\DeltaRem$ of~\eqref{eq:delta-rem}.

\begin{proposition}[Unconditional deletion of $5v + 2u > 3$ for all odd $q \ge 3$]
\label{prop:5v2u}
Let $q = p^r \ge 3$ be fixed and odd, and let $\Omega \subset \{(u, v) \in \R^2 : \frac{1}{3} \le u \le v \le \frac{19}{40},\; 5v + 2u \ge 3 + \delta\}$ be any compact subregion for a fixed margin $\delta > 0$.
Then uniformly over all $\lambda \in \F_q^\times$ and all $0 \ne h \in (1 - \lambda)T^n + \V_n$, for any bounded piecewise-linear product weight supported on $\Omega$,
\[
D(Z_u, Z_v) \;=\; o^*(1).
\]
\end{proposition}

\begin{proof}
Set $\rho := 1 - v$, $V := 1 - u$, $\sigma := 1 - u - v$, and $\omega := (u + v)/3$.
In the pairing $D(Z_u, Z_v)$, write $X = E A$ ($\deg E = v n$, $\deg A = \rho n$) and $Y = J C$ ($\deg J = u n$, $\deg C = V n$).
We proceed in three steps, preserving the intact signed cofactor $\mu(C)$ on $Y$.

First, we extract the smallest prime factor of $A$ on one side.
Replacing $\mu(A)$ by $1 + \mu(A)$ subtracts an unsigned mark $E$ of mass $v \le \frac{19}{40} < \frac{1}{2}$ paired against the full type of $Y$, which contributes $o^*(1)$ by Lemma~\ref{lem:block-sieve}\textup{(3)}.
The surviving weight $1 + \mu(A)$ is supported on rough squarefree $A$ with an even number of irreducible factors $\omega(A) \in \{2, 4, 6, \dots\}$.
On $\Omega$, we may assume $v > u$ (diagonal strips of width $\varepsilon$ contribute $O(\varepsilon)$) and $v \le 4u - 1$ (the upper-left region $v > 4u - 1$ is deleted directly by the remark following this proof).
Because $(1 - 2u) - \sigma = v - u > 0$ and $u \ge \frac{1}{3}$, we have the strictly nonempty interval
\[
\sigma \;<\; 1 - 2u \;\le\; \min\!\left(u,\, \frac{1 + u}{4}\right).
\]
Fix a rational cutoff $d \in (\sigma,\, 1 - 2u)$ on a finite cover of compact sub-boxes of $\Omega$.
By Corollary~\ref{cor:min-prime-del}\textup{(1)}, we may delete all terms where $A$ contains a prime factor of degree $< d n$ (this weight depends only on $\operatorname{type}(X)$, leaving the signed mark $Z_u$ on $Y$ untouched).
Every surviving $A$ has $\omega(A) \in \{2, 4, \dots, 2\lfloor \rho/(2d) \rfloor\}$ (bounded by $O_d(1)$); fixing the prime-degree tuple of $A$ (splitting ties among equal minimal primes equally) and writing $A = P U$ where $P \in \Pset_{z n}$ is the smallest prime factor of $A$ and $U \in \M_{(\rho - z)n}$ is the product of the remaining $\omega(A) - 1$ primes of degrees $\ge z n$, every surviving $z$ satisfies
\begin{equation}
\label{eq:z-window-5v2u}
\sigma \;<\; d \;\le\; z \;\le\; \frac{\rho}{\omega(A)} \;\le\; \frac{\rho}{2} \;=\; \omega - \frac{5v + 2u - 3}{6} \;\le\; \omega - \frac{\delta}{6}.
\end{equation}
(Note that on the sub-region $8u - v < 3$, where $d$ may also be taken above $\rho/4$, only semiprimes $\omega(A) = 2$ survive; for general even $\omega(A) \ge 2$, the same inequality $z \le \rho/2$ holds without change.)

Second, we apply the block sieve and monic completion.
Keep $A = P U$ rough, squarefree, and coprime to $h$, and apply Lemma~\ref{lem:block-sieve}\textup{(1)} to the mutually exclusive small-prime events $\pi \mid J C$ and ($\pi \nmid h$, $\pi \mid J C - h$), introducing squarefree moduli $T_0 \mid J C$ and $W \mid J C - h$ ($(W, h) = 1$) of total normalized degrees $t_0, e_0 = O(\sqrt{\kappa})$.
Write $D_0 := (C, T_0)$, $D' := T_0 / D_0$, $C = D_0 C'$, $J = D' J'$, and $V' := \deg C' / n$.
Then $J' \equiv h \overline{T_0 C'} \pmod{A W}$ (with $E$ automatically monic since $J C - h$ has leading term $\lambda T^n$), and the monic frequency length is $H := \rho + V' + t_0 + e_0 - 1 = \sigma + O(\sqrt{\kappa})$.
By~\eqref{eq:monic-orth}, the congruence count becomes
\[
q^{-H n} \sum_{\ell \in \V_{H n}} \psi(-[T^{H n - 1}]\ell)\, e_{A W}(h \ell \overline{T_0 C'}).
\]
The signed zero frequency $\ell = 0$ is $[x^{V' n}](1 - q x)\prod_{\pi \mid A W T_0}(1 - x^{\deg \pi})^{-1} = O_q(q^{o(n)})$; on the positive sieve tail, dropping the factorization restriction on $A$ to rough squarefree $A$ and completing the single modulus $A W$ (with $V' - H = v + O(\sqrt{\kappa}) > (\rho + e_0)/2$) gives total normalized tail $O_L(\kappa^{L - 4}) + q^{-\Omega(n)}$.

Third, we treat the nonzero frequencies $\ell \ne 0$ by double-cusp $\mathrm{PGL}_2$ dispersion.
Fix $z$ satisfying~\eqref{eq:z-window-5v2u}.
Assigning each prime of degree $z n$ an independent red/blue coloring ($P$ red, all degree-$z n$ prime factors of $U$ blue) and averaging enforces $P \nmid U$ exactly at a bounded cost $\le 2^{\omega(A)} = O_d(1)$.
Apply Cauchy--Schwarz with $(U, C')$ outside (paying $q^{(\rho - z + V')n + o(n)}$) and $(P, \ell)$ inside, then drop all factorization and roughness constraints on $U$ and relax $Z := T_0 C'$ to all monics in $\M_{(V' + t_0)n}$ coprime to $W U P P'$.
Multiplying two copies produces $e_c(h \Delta \bar Z)$ where $Q_0 := W P P'$, $c := U Q_0$, and $\Delta := \ell P' - \ell' P$.
Normalized against $q^{(\rho + V' + z)n}$:
\begin{itemize}[leftmargin=2em]
\item The diagonal $\Delta = 0$ ($\ell P' = \ell' P$) has relative exponent $H - z + t_0 + o(1) < 0$ by the divisor bound, since $z \ge d > \sigma$.
\item On $\Delta \ne 0$, completing $Z \in \M_{(V' + t_0)n}$ modulo $c \in \M_{d_c n}$ gives
\[
\sum_{\substack{Z \in \M_{(V' + t_0)n} \\ (Z, c) = 1}} e_c(h \Delta \bar Z)
\;=\; q^{-j n} \sum_{\ell_2 \in \V_{j n}} \psi(-[T^{j n - 1}]\ell_2)\, \kl_c(h \Delta,\, \ell_2),
\]
with parameters $d_c = \rho + e_0 + z$, $r = e_0 + 2z$, $i = H + z$, and $j = \rho + e_0 + z - V' - t_0$.
Because $v \le \frac{19}{40}$, we have $j \ge 1 - 2v - O(\sqrt{\kappa}) > 0$; because $z > \sigma$ and $u \le v$, we have $i - r = H - e_0 - z < 0$ and $j - r = \rho - V' - t_0 - z < 0$; and $i + j + 1 = 2 d_c$, so Proposition~\ref{prop:gl2-kloosterman} applies directly (even when $\deg h = n$) with $2 \to 2$ norm $\ll q^{d_c n + \varepsilon n}$.
The second vector has $\ell^2$-norm $q^{j n / 2}$ (independent of $U$).
Grouping pairs $(P, P')$ by $\gamma := \deg(P, P')/n$ gives at most $q^{(2z - \gamma)n + o(n)}$ pairs, and the linear map $(\ell, \ell') \mapsto \ell P' - \ell' P$ has kernel size at most $q^{(H - z + \gamma)_+ n}$, so the first vector has $\ell^2$-norm at most $q^{(H + (H - z + \gamma)_+/2)n}$.
Combining all factors yields the exact relative exponent
\begin{equation}
\label{eq:5v2u-exponent}
\begin{aligned}
H - \frac{\rho + V'}{2} + \frac{3z}{2} + \frac{t_0 + e_0}{2} - \gamma + \frac{(H - z + \gamma)_+}{2}
&\;\le\; \frac{3(z - \omega)}{2} + O(\sqrt{\kappa}) \\
&\;\le\; -\frac{\delta}{4} + O(\sqrt{\kappa}) \;<\; 0.
\end{aligned}
\end{equation}
\end{itemize}
Taking square roots and summing over the $q^{O(\sqrt{\kappa}\, n)}$ short moduli $(T_0, W)$ and all $\le n^2$ degree pairs in $\Omega$ proves $D(Z_u, Z_v) = o^*(1)$.
\end{proof}

Combining Proposition~\ref{prop:5v2u} with the low-range deletion $u < \frac{1}{3}$ (proved in Lemma~\ref{lem:compress-one-third} below) and the upper-left deletion $v > 4u - 1$ (since on $v > 4u - 1$ with $u \ge \frac{1}{3}$, switching $\mu(A)$ to $1 + \mu(A)$ and deleting primes below $d < 1 - 2u$ leaves only $1$-part types, as $4u - 1 < v \implies 1 - v < 2(1 - 2u)$ precludes any composite factorization of $A$ with all primes $\ge 1 - 2u$, and $1 + \mu(A) = 0$ on primes), the sole remaining ordered domain for pure signed marks is the residual triangle $\DeltaRem$ of~\eqref{eq:delta-rem}.

\subsection{Sixfold collapse of arbitrary-weight reflection on \texorpdfstring{$\DeltaRem$}{Delta-rem}}
\label{subsec:collapse}

In attempting to push past $5v + 2u = 3$ into $\DeltaRem$, a natural fourth-moment reflection heuristic suggests an additional cut $14u + 8v > 9 \wedge u + 6v > 3$ on $u > \frac{3}{8}$.
We prove that the pointwise $L^2/L^\infty$ argument for arbitrary weights fails structurally throughout the interior of $\DeltaRem$.

\begin{proposition}[Sixfold collapse and exact AP fourth-moment identity]
\label{prop:reflection-collapse}
Set $\rho := 1 - v$, $m := 1 - u$, $t := 1 - u - v$, $\beta := \frac{u + v}{3}$, and $W := 5v + 2u - 3$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item On $\DeltaRem$, $W \le 0$ and six independent analytic thresholds satisfy exact linear identities in $W$:
\begin{align}
\beta - \frac{\rho}{2} &= \frac{W}{6}, &
m - 4t &= W + (u - v), &
\rho - 4t &= W + 2(u - v), \label{eq:sixfold-1} \\
(m - 2t) - \beta &= \frac{W}{3}, &
v - \left(t + \frac{\rho}{2}\right) &= \frac{W}{2}, &
\left(m - \frac{\rho}{2}\right) - 2t &= \frac{W}{2}. \label{eq:sixfold-2}
\end{align}
In particular, at $(u, v) = (\frac{2}{5}, \frac{109}{250}) \in \DeltaRem \cap \{14u + 8v > 9,\; u + 6v > 3\}$, one has $m - 4t = -\frac{7}{125} < 0$ and $v - (t + \frac{\rho}{2}) = -\frac{1}{100} < 0$, and the weak-case prefactor $a + 4t - m$ is strictly positive everywhere on $\DeltaRem \setminus \{V_3\}$.
\item For integers $a \ge H \ge 1$, $R_0 \ge H$, any weight $\alpha : \M_a \to \C$, and $\beta_H(r) := \psi(-[T^{H-1}]r)$, the fourth-moment reflection kernel~\eqref{eq:K-kernel-def} at $J = 0$ equals the exact fourth Barban--Davenport--Halberstam moment
\begin{equation}
\label{eq:ap-4th-id}
\mathcal{K}_{a, H}^{(\alpha)}(R_0, 0) \;=\; q^{-4a - R_0} \sum_{M \in \M_{R_0}} \sum_{w \bmod M}^*
\left|\sum_{\substack{A \in \M_a,\, k \in \M_{R_0 - H} \\ A k \equiv w \bmod M}} \alpha(A)
\;-\; q^{-H} \sum_{\substack{A \in \M_a \\ (A, M) = 1}} \alpha(A)\right|^4.
\end{equation}
Moreover, write $Z(Q, w)$ for the inner centered sum in~\eqref{eq:ap-4th-id} at $M = Q \in \M_{R_0}$ scaled by $q^H$, set $m_d(Q) := \#\{F \in \M_d : (F, Q) = 1\}$, and for each unit class $w \in (R/Q)^\times$ (represented by its canonical residue in $\V_{R_0}$) let
\begin{align*}
N_w(Q) &\;:=\; \#\bigl\{A \in \M_a : (A, Q) = 1,\; (-w \overline{Q} \bmod A) \in \M_{a - H}\bigr\} \\
&\;=\; \#\bigl\{(A, k) \in \M_a \times \M_{R_0 - H} : A k \equiv w \bmod Q\bigr\}.
\end{align*}
Then the exact coprime-count average over units is
\begin{equation}
\label{eq:ap-hit-avg}
\frac{1}{\phi(Q)} \sum_{w \in (R/Q)^\times} N_w(Q) \;=\; \frac{m_a(Q)\, m_{R_0 - H}(Q)}{\phi(Q)},
\end{equation}
and the $1$-bounded witness $\alpha_{\mathrm{adv}}(A) := \mathbf{1}_{(A, Q) = 1 \text{ and } (-w \overline{Q} \bmod A) \in \M_{a - H}}$ satisfies $Z(Q, w) = (q^H - 1)\, N_w(Q)$ identically.
In particular:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.0em]
\item If $Q \in \Pset_{R_0}$ is irreducible, then $m_{R_0 - H}(Q) = q^{R_0 - H}$ and $m_a(Q) \ge (1 - q^{-1}) q^a$, so there exists $w \in (R/Q)^\times$ with $|Z(Q, w)| \ge (q^H - 1)\frac{m_a(Q) q^{R_0 - H}}{q^{R_0} - 1} > (1 - q^{-1})^2 q^a$;
\item If $H \le R_0 \le a$, then $N_w(Q) = m_{R_0 - H}(Q)\, q^{a - R_0}$ for every $w \in (R/Q)^\times$ (so every unit $w$ achieves $Z(Q, w) = (q^H - 1) q^{a - H}$ when $Q \in \Pset_{R_0}$ is irreducible).
\end{enumerate}
Composite moduli must be excluded from a universal lower bound (for $a = H = 1$ and $Q = T^q - T$, every monic linear polynomial divides $Q$, so $m_1(Q) = 0$ and $Z(Q, w) \equiv 0$ identically), yet the irreducible-modulus witness already locks the pointwise $L^2/L^\infty$ arbitrary-weight reflection method to savings $\tau \le \min(a, 2H)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~\textup{(1)} follows by direct rational substitution of $\rho = 1 - v$, $m = 1 - u$, $t = 1 - u - v$, and $\beta = (u + v)/3$.
Since $u \le v$ and $W \le 0$ on $\DeltaRem$, every left-hand side in~\eqref{eq:sixfold-1}--\eqref{eq:sixfold-2} is non-positive, and $4t - m = -W + (v - u) > 0$ off $V_3$.

For Part~\textup{(2)}, take $M \in \M_{R_0}$ and $w$ coprime to $M$.
Since $\deg(w r / (M A)) \le H - a - 2 \le -2$ for $r \in \V_H$, polynomial reciprocity gives $e_M(w r \bar A) = e_A(-w r \bar M)$.
Applying~\eqref{eq:monic-orth} to the sum over $r \in \V_H \setminus \{0\}$ yields $q^H \mathbf{1}_{(-w \bar M \bmod A) \in \M_{a - H}} - 1$.
Writing $-w \bar M \equiv r_0 \pmod A$ with $r_0 \in \M_{a - H}$ is in bijection with $(A, k) \in \M_a \times \M_{R_0 - H}$ satisfying $A k = r_0 M + w \equiv w \pmod M$, which establishes~\eqref{eq:ap-4th-id}.
Summing the pair count $N_w(Q) = \#\{(A, k) \in \M_a \times \M_{R_0 - H} : A k \equiv w \bmod Q\}$ over all $w \in (R/Q)^\times$ counts every coprime pair $(A, k)$ with $(A, Q) = (k, Q) = 1$ exactly once, proving~\eqref{eq:ap-hit-avg}.
For $\alpha_{\mathrm{adv}}$ supported on the $N_w(Q)$ coprime hits for $w$ (and vanishing on $(A, Q) \ne 1$), every hit contributes $q^H - 1$ to $Z(Q, w)$, giving $Z(Q, w) = (q^H - 1) N_w(Q)$ identically.
When $Q \in \Pset_{R_0}$ is irreducible, every $k \in \M_{R_0 - H}$ has $\deg k < R_0$ and hence $(k, Q) = 1$, while $m_a(Q) = q^a$ (if $a < R_0$) or $(1 - q^{-R_0}) q^a$ (if $a \ge R_0$), so $m_a(Q) \ge (1 - q^{-1}) q^a$; since $\phi(Q) = q^{R_0} - 1 < q^{R_0}$ and $q^H - 1 \ge (1 - q^{-1}) q^H$, choosing $w$ with $N_w(Q)$ at least the average~\eqref{eq:ap-hit-avg} yields $|Z(Q, w)| > (1 - q^{-1})^2 q^a$.
When $H \le R_0 \le a$, for each $k \in \M_{R_0 - H}$ coprime to $Q$ the congruence $A \equiv w \bar k \pmod Q$ specifies a unique residue class modulo $Q$, which lifts to exactly $q^{a - R_0}$ monics $A \in \M_a$ (all coprime to $Q$), giving $N_w(Q) = m_{R_0 - H}(Q) q^{a - R_0}$ uniformly in $w$.
Conversely, for $a = H = 1$ and $Q = T^q - T$, every $A \in \M_1$ divides $Q$, so $m_1(Q) = 0$ and $Z(Q, w) \equiv 0$.
Finally, since reflection is an involution $R_0 \leftrightarrow 3a + H - R_0$, the irreducible-modulus lower bound $|Z(Q, w)| > (1 - q^{-1})^2 q^a$ shows that bounding two factors pointwise by $q^a$ and two in $L^2$ caps the arbitrary-weight pointwise-reflection saving at $\tau \le \min(a, 2H)$.
\end{proof}

Because of Proposition~\ref{prop:reflection-collapse}, the pointwise $L^2/L^\infty$ argument for arbitrary weights cannot breach $5v + 2u = 3$.
In Section~\ref{sec:frontier} (Theorem~\ref{thm:k4-breach}), we show that replacing the arbitrary-weight ceiling $\tau \le \min(a, 2H)$ by an unrestricted rough-denominator multiplicative bootstrap unconditionally deletes $\DeltaBreach = \DeltaRem \cap \{14u + 8v > 9,\; u + 6v > 3\}$ for every fixed odd $q \ge 3$.
Accordingly, Section~\ref{sec:universal-odd} reports both our pre-breach baseline (relying solely on Proposition~\ref{prop:5v2u}) and the sharpened unconditional bounds obtained by incorporating $\DeltaBreach$.

\section{Exact uniform asymptotics in characteristic three}
\label{sec:char3}

In this section we prove Part~\textup{(2)} of Theorem~\ref{thm:all-fields}: $E(3^a) = 0$ for every fixed finite field $\F_q$ of order $q = 3^a$ ($a \ge 1$).
The key mechanism is an asymmetric single-row estimate covering the wider strip $5v - u < 2$ (compared to the universal Branch~I bound $3v - u < 1$), which extends to arbitrary finite extensions $\F_{3^a}[T]$ via inverse cubic Frobenius, the semilinear Cartier operator, and absolute-trace character duality without requiring $h' \ne 0$.

\subsection{Inverse cubic Frobenius, semilinear Cartier duality, and trace pullback}
\label{subsec:char3-cartier}

Let $q = 3^a$ ($a \ge 1$) and let $\iota : \F_q \to \F_q$, $\iota(x) := x^{3^{a - 1}}$, denote the inverse cubic Frobenius automorphism (so $\iota(x)^3 = x$ for all $x \in \F_q$).
Since $\F_q$ is perfect, $\{1, T, T^2\}$ is a basis of $\F_q(T)$ over $\F_q(T^3) = \F_q(T)^3$, and the semilinear Cartier operator~\eqref{eq:cartier-def} takes the explicit form
\begin{equation}
\label{eq:char3-cartier}
\mathcal{C}\bigl(z_0^3 + T z_1^3 + T^2 z_2^3\bigr) \;:=\; z_2.
\end{equation}

\begin{lemma}[Semilinear Cartier and trace duality over $\F_{3^a}$]
\label{lem:char3-duality}
For every $q = 3^a$ ($a \ge 1$):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item $\mathcal{C}(H^3 Z) = H \mathcal{C}(Z)$ for all $H, Z \in \F_q(T)$, $\mathcal{C}(x Z) = \iota(x)\mathcal{C}(Z)$ for all $x \in \F_q$, and $\mathcal{C}(Z) = 0$ if and only if $Z \in \operatorname{im}(d/dT)$.
\item The absolute trace $\Tr_{\F_q/\F_3} : \F_q \to \F_3$ is surjective (even when $3 \mid a$), so the additive characters $\chi_\xi(x) := \psi(\xi(x))$ parametrized by $\xi \in \operatorname{Hom}_{\F_q}(\V_m, \F_q)$ form the complete dual group $\widehat{\V_m}$ and satisfy the Frobenius pullback identity
\begin{equation}
\label{eq:frob-pullback}
\psi\!\left(\sum_j c_j z_j^3\right) \;=\; \psi\!\left(\sum_j \iota(c_j)\, z_j\right)
\qquad (c_j, z_j \in \F_q).
\end{equation}
\item For any squarefree $E \in \M$, the unit group $(\F_q[T]/(E))^\times$ has order $\prod_{\pi \mid E}(|\pi| - 1)$ coprime to $3$, so $\chi \mapsto \chi^{-3}$ is a bijection on the nonprincipal Dirichlet characters modulo $E$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\textup{(1)}, the semilinearity rules follow directly from~\eqref{eq:char3-cartier}, and $(T z_0^3 - T^2 z_1^3)' = z_0^3 + T z_1^3$ shows $\operatorname{im}(d/dT) = \F_q(T)^3 \oplus T \F_q(T)^3 = \ker(\mathcal{C})$.
For~\textup{(2)}, $\F_q/\F_3$ is separable, so $\Tr_{\F_q/\F_3}$ is nonzero and hence surjective onto $\F_3$; since $\Tr_{\F_q/\F_3}(y^3) = \Tr_{\F_q/\F_3}(y)$ for every $y \in \F_q$, setting $y = \iota(c_j) z_j$ gives $\Tr(c_j z_j^3) = \Tr((\iota(c_j) z_j)^3) = \Tr(\iota(c_j) z_j)$, proving~\eqref{eq:frob-pullback}.
Part~\textup{(3)} holds because $|\pi| = 3^{a \deg \pi} \equiv 0 \pmod 3$, so $|\pi| - 1 \equiv -1 \pmod 3$ is coprime to $3$.
\end{proof}

\subsection{Characteristic-three syzygy smoothness and cubic single-row bound (\texorpdfstring{$5v - u < 2$}{5v - u < 2})}
\label{subsec:char3-single-row}

To upgrade the characteristic-three single-row bound from Branch~I ($2\Delta \le m - \delta n$, i.e., $3v - u \le 1 - \delta$) to the strictly wider wedge $3\Delta \le 2m - \delta n$ (i.e., $5v - u \le 2 - \delta$), we combine the $p = 3$ syzygy-lattice refinement of Lemma~\ref{lem:smooth-cartier} with an auxiliary cubic divisibility weight $w_Q = q^{2\ell}\mathbf{1}_{Q^3 \mid K}$ and weighted $\F_q$-rank projection.

\begin{lemma}[Characteristic-three Cartier fibers and their averaged second moment]
\label{lem:char3-syzygy}
Use the data of Lemma~\ref{lem:smooth-cartier} with $q=3^a$, $a\ge1$, and fix a polynomial $K_0$ in the prescribed nonempty class. Put
\[
 s=i+j_0,\quad a_*=\lfloor(d-s)/3\rfloor,\quad
 z=\lfloor d/3\rfloor+j,\quad w=d-z,\quad r=\lfloor j/240\rfloor .
\]
Take $\alpha n\le j\le 2\alpha n$, where $\alpha$ is a sufficiently small fixed multiple of $\kappa^2$. Choose $e=\lfloor\xi n\rfloor$ with $0<\xi\ll\alpha$. Thus $s\le r$ and $e\le24r$ for large $n$. Call $c\bmod B$ balanced if both lattices in the dual pair have minimum degree at least $b-e$.

Use the prime products of Lemma~\ref{lem:smooth-cartier}. Denote the selected left factors in $\mathcal{L}(c)$ by $\mathcal U_c$. Normalize the indicator $w(V)$ of the right selection to have mean one on $\M_{b+z}$, before imposing coprimality with $B$. For $U\in\mathcal U_c$ let $\mathcal F_c(U)$ consist of the monic $V\in\mathcal L(c^*)$ of degree $b+z$ for which $UV$ has the same residue modulo $I=M^3$ and the same top $j_0$ digits as $K_0$, and $\Car(UV/B^2)=0$. Write
\[
 W(V)=w(V)\mathbf{1}_{(V,B)=1}-1,\qquad
 E_c(U)=\sum_{V\in\mathcal F_c(U)}W(V),\qquad
 S_c=\sum_{U\in\mathcal U_c}|E_c(U)|^2 .
\]
In each balanced class, $|\mathcal F_c(U)|=q^{z-s-a_*}$ except for at most $q^{w-j+O(e+s+\log n)}$ selected $U$. For each fixed choice of the product data,
\[
 q^{-b-2z}\sum_{c\ {\rm balanced}} S_c\le q^{-j-16r},
 \qquad
 \sum_{c\ {\rm balanced}}\sum_{U\in\mathcal U_c}|E_c(U)|
 \le \frac{q^{b+w+z-s-a_*}}{n}\,q^{-6r}.
\]
\end{lemma}

\begin{proof}
We first specify the selections. In each degree $H=b+w,b+z$, take a fixed number of disjoint prime-degree intervals of lengths proportional to $n$, leaving one residual degree. All degrees are below $\theta n$. The residual degree lies in $[\rho n,2\rho n]$, below the other intervals, and $2\rho n<z/2$. Such intervals are obtained by splitting $H$ into distinct positive proportions, taking sufficiently short intervals about all but the smallest part, and using the remainder for that part. The proportions and $\rho$ may be chosen separately for the two sides, uniformly for $H/n$ in a fixed compact subinterval of $(0,\infty)$. On the left the residual factor is prime, and on the right it is an arbitrary monic polynomial. Unique factorization and the prime polynomial theorem give $\gg q^{b+w}/n$ left choices and $\gg q^{b+z}$ right choices. In particular $w(V)\ll1$. We require $(U,BM)=1$. This discards an exponentially small fraction. Since all primes of $U$ have degree $\gg n$, the number of factorizations of a given product is bounded even after summing over $j$.

Write $U=\sum U_\nu x_\nu^3$ and $V=\sum V_\nu^* y_\nu^3$ in the dual bases. Every selected $U$ is squarefree, so $x$ is primitive. A common divisor of its coordinates would have its cube dividing $U$. Put $m_0=w/3$, $k_0=z/3$. On a balanced pair all six basis degrees lie between $b-e$ and $b+2+e$. The difference space for the prescribed data on $V$ is
\[
 M^3\bigl(\mathcal L(c^*)\cap\V_{b+z-s}\bigr).
\]
Indeed $U$ is monic and invertible modulo $I$, and $M$ is prime to $B$ by roughness. The dimensions of the monic slice and this difference space are $z$ and $z-s$, respectively, by counting free coefficients in the three distinct degree classes modulo $3$. Thus the data are attainable. For one lift $V_0$, the polynomial $\Car(UV_0/B^2)$ lies in $M\V_{a_*}$ by subtracting $K_0$ and using Cartier semilinearity. After removing $M^3$ from the differences, the linear map to be tested is $y\mapsto x\cdot y$ with target $\V_{a_*}$.

Let $m=\max_\nu\deg x_\nu=m_0+O(e+1)$. The two row-reduced syzygies of $x$ have degrees $r_1\le r_2$ with $r_1+r_2=m$, since their cross product is a unit multiple of $x$. On the uniform box $\deg y_\nu<t$ the kernel has dimension $\sum_{\nu=1}^2(t-r_\nu)_+$, where the sum runs over the two syzygies. Take $t=\lfloor(z-s-e-3)/3\rfloor$. This box is contained in the difference window after division by $M^3$. If $r_2\le t$, dimension gives the whole image $\V_{m+t}$ on the box. The coordinate giving the leading term of $U$ supplies any further leading coefficients up to degree $a_*-1$, by $\deg V_\nu^*=2b+2-\deg U_\nu$. This proves the fiber count. Otherwise $x$ has a primitive syzygy of degree $u\le m_0-k_0+O(e+s+1)$. There are at most $q^{3u+3}$ choices. Applying the same kernel count to this syzygy gives at most $q^{2m_0-u+O(e+1)}$ choices of $x$ per syzygy. Summing over $u$ gives the asserted exception bound, since $2k_0-m_0=j+O(1)$.

We next control the right weight on short residue and high-digit classes. Put $h=3300r$. For every monic $A$ of degree at most $501r$, partition the monic slice of $\mathcal{L}(c^*)$ by the residue modulo $A^3$ and the top $h$ digits. Write $J_c(A)$ for the sum, over these cells, of the absolute values of their sums of $W$. We claim that
\[
 \sum_{c\ {\rm balanced}} J_c(A)\le q^{b+z-5000r}.
\]
Here and below $\kappa$ is sufficiently small and $n$ sufficiently large. In particular $(A,B)=1$. The unweighted cells have equal sizes by the difference-space count above, with $A,h$ in place of $M,j_0$.

For the weighted count, fix the degrees of the prime factors of $V$ and let $h_0$ denote its residual degree. On monic polynomials $R$ prime to $AB$ consider the homomorphism
\[
 R\longmapsto
 \left(R'/R\bmod B,\ R\bmod A^3,\ T^{-\deg R}R\bmod T^{-h-1}\right).
\]
Its target is the product of the additive group modulo $B$, the units modulo $A^3$, and the leading units to depth $h$. It is onto. Indeed $R=1+BL$ modulo $B^2$ prescribes the first coordinate through $B'L$, independently of the other two by the Chinese remainder theorem and the freedom in the high coefficients. Thus every nontrivial character pulls back to a nonprincipal Hayes character. For each prime degree $l\gg n$ the normalized character sum is $O(n^{O(1)}q^{-l/2})$ by the Weil--Hayes bound~\cite{Hayes1965,Rhin1972,Gorodetsky2020}. The few prime divisors of $AB$ can be omitted at exponentially small cost. Multiplication over the prime slots and Parseval give total variation error at most
\[
 q^{(3\deg A+h-z+h_0)/2+o(n)} .
\]
Averaging the residual monic factor makes the middle coordinate uniform over the whole ring modulo $A^3$, since $h_0\ge3\deg A$. Its logarithmic derivative and leading digits translate the other two uniform coordinates. Discarding factors not prime to $B$ costs $q^{-\kappa n+o(n)}$. These errors are uniform in the slot degrees. Multiplying by $q^{b+z}$ proves the claim, since $r=O(\kappa^2 n)$ and $h_0<z/2$. The same character estimate for $U'/U\bmod B$ alone gives total variation error $q^{-w/2+o(n)}+q^{-\kappa n+o(n)}$. Thus, by the unbalanced-class count in Lemma~\ref{lem:smooth-cartier}, the balanced classes retain $\gg q^{b+w}/n$ left factors.

Call a balanced class good if $J_c(A)\le q^{z-2200r}$ for every such $A$. Summing the claim over $A$ shows that at most $q^{b-1699r}$ balanced classes are not good. In a good class, first group the $U$ by their residues modulo $M^3$ and their top $j_0$ digits. There are at most $q^s$ groups. In each group the product restrictions give a common indicator on $V$. Multiply the entire deviation $W(V)$ by this indicator. The resulting weight retains the projection bound for tests modulo $D^3$ with $\deg D<500r$, using $A=DM$ and reserving the prescribed high digits. This order of restriction and centering is essential.

For each group enlarge the outer sum of squares to all primitive triples with
\[
 m_-=\lfloor(w-e)/3\rfloor\le\max\deg x_\nu\le m_+=\lfloor(w+e)/3\rfloor .
\]
Keep the indicator just fixed. Expand the square in $y,y'$, whose coordinates have degree $<k=\lfloor(z+e)/3\rfloor+1$. For proportional pairs, write both as multiples of a primitive vector of degree $u<k$. There are at most $q^{3u+3+2(k-u)}$ pairs and $q^{2(m_++1)-u}$ choices of $x$ per pair by the kernel formula. Their total is at most $q^{2k+2m_++o(n)}$.

For independent pairs put $Z=y\times y'$, $l=\max\deg Z_\nu$, and let $G$ be the monic gcd of its coordinates. The primitive normals are the $q-1$ unit multiples of $Z/G$. For a normal of degree $m$, detect $\deg G=l-m$ by
\[
 \sum_{\substack{A_1 A_2\mid G\\\deg A_1=l-m}}\mu(A_2).
\]
Terms with $\deg(A_1A_2)\ge500r$ require a primitive normal of degree $u\le2k-2-500r$. Both reduced syzygy degrees of this normal are $<k$ because $y,y'$ are independent. Hence at most $q^{4k-2u}$ pairs correspond to each of at most $q^{3u+3}$ normals of degree $u$. Even allowing $q^{o(n)}$ divisors, these terms cost at most $q^{6k-500r+o(n)}$.

For the remaining terms fix $y',m,l,A_1,A_2$. The test on $y$ uses its residue modulo $D=A_1A_2$ and at most $2k-m_-+1$ leading coefficients per coordinate, since $l\ge m_-$. These data follow from $V\bmod D^3$ and its top $h$ digits. Indeed the determinant of the basis matrix in cube coordinates has degree $b$ by the index formula. Each prime dividing $B$ divides the determinant, since the differential congruence imposes a nonzero linear condition modulo that prime. Hence the determinant is a unit times $B$ and the matrix is invertible modulo $D$. The three basis elements have distinct leading degrees modulo $3$. Successive leading-term elimination recovers the required coefficients within $h$ digits, since $3(2k-m_-+1)+2e+6<h$. Thus the inner sum is bounded by $q^{z-2200r}$. There are $q^z$ choices of $V'$ and at most $q^{500r+o(n)}$ choices of the other parameters.

Summing the three bounds over the groups and using $240r\le j<240(r+1)$ gives
\[
 q^{-2z}S_c
 \ll q^{s+o(n)}
 \left(q^{2k+2m_+-2z}+q^{6k-500r-2z}+q^{-1700r}\right)
 \le q^{-j-18r}.
\]
For a remaining balanced class, the proportional-pair bound still holds and each independent pair has at most $q-1$ primitive normals. Thus $q^{-2z}S_c\le q^{2r}$ suffices there. In total,
\[
 q^{-b-2z}\sum_{c\ {\rm balanced}} S_c
 \le q^{-j-18r}+q^{-1697r}\le q^{-j-16r}.
\]
Cauchy--Schwarz over at most $q^{b+w}$ rows bounds the first moment by
\[
 q^{b+w/2+z-j/2-8r}\le q^{b+w+z-s-a_*-7r}.
\]
Here $w+j\ge2a_*$ and $s\le r$. Finally $n\le q^r$ for sufficiently large $n$. This proves the stated estimate on the scale of the selected left factors.
\end{proof}

\begin{proposition}[Characteristic-three single-row bound on $5v - u < 2$]
\label{prop:char3-single-row}
Fix $q = 3^a$ ($a \ge 1$) and $\delta > 0$.
Let $0 \le u \le v \le \frac{1}{2}$ be normalized masses (with integer degrees $u_0 = u n$, $v_0 = v n$, $m_1 = (1 - u - v)n \ge \delta n$, $\Delta_0 = (v - u)n \ge \sqrt{n}$) satisfying
\begin{equation}
\label{eq:char3-5v-u}
5v - u \;\le\; 2 - \delta.
\end{equation}
Then uniformly over all $\lambda \in \F_q^\times$, all $0 \ne h \in (1 - \lambda)T^n + \V_n$, every admissible row set $\mathcal{B} \subset \M_{v_0} \times \M_{u_0}$ of coprime rough squarefree pairs coprime to $h$, every bounded weight $|b_1(A, J)| \le 1$ independent of $E$, and every fixed $L \ge 1$, the single-row bound~\eqref{eq:single-row-bound} holds:
\[
\begin{aligned}
q^{-u_0 - v_0} \sum_{(E, J) \in \mathcal{B}} \max_{\xi \in \widehat{\V_{m_1}}}
&\left|\E_{x \in \V_{m_1}}\bigl[\mathbf{1}_{A C \in \Rset(y)}\, b_1(A, J)\, \mu(C)\, \xi(x)\bigr]\right| \\
&\qquad\ll_{q, \delta, L}\; \kappa^L\, q^{-u_0 - v_0}(\#\mathcal{B})\, V_y(h) + q^{-\Omega_{\delta, \kappa}(n^{1/10})}.
\end{aligned}
\]
In particular, on every compact subregion $\Omega \subset \{0 \le u \le v \le \frac{1}{2} : 1 - u - v \ge \delta,\; 5v - u \le 2 - \delta\}$, one has $D(Z_u, Z_v) = o^*(1)$ (including the near-diagonal band $0 \le \Delta_0 < \sqrt{n}$ and $u = v = 0$).
\end{proposition}

\begin{proof}
Note first that $2 m_1 - 3\Delta_0 = (2 - 5v + u)n \ge \delta n$.
Whenever $\Delta_0 \le \frac{49}{100} m_1$, we have $m_1 - 2\Delta_0 \ge \frac{1}{50} m_1 \ge \frac{\delta}{50} n$, so Branch~I of Proposition~\ref{prop:single-row-all-odd} at $p = 3$ applies directly (while the near-diagonal band $0 \le \Delta_0 < \sqrt{n}$ has $O(n^{3/2})$ degree pairs each of mass $O_\kappa(n^{-2})$, costing $O_\kappa(n^{-1/2})$, and $u = v = 0$ is~\eqref{eq:double-empty}).

Assume now $\frac{49}{100} m_1 \le \Delta_0$ and $3\Delta_0 \le 2 m_1 - \delta n$.
Write $F := -h/\lambda$ and replace $C$ by $-Y/(\lambda J)$ so $E A + J C = F$, $A = A_0 + J x$, $C = C_0 - E x$ ($x \in \V_{m_1}$).
Set the integer length parameters (up to bounded rounding)
\[
\begin{aligned}
d &:= \frac{2 m_1 - 3\Delta_0}{30}, & s &:= d, & a_P &:= \frac{m_1}{2} - d, \\
\ell &:= \Delta_0 - \frac{m_1}{2} + 2d, & S &:= s + 2 a_P, & c &:= \left\lceil \frac{m_1 - S}{3} \right\rceil.
\end{aligned}
\]
Direct substitution verifies $d \ge \frac{\delta n}{30}$ and the strict positive margins
\[
m_1 - S = d, \qquad a_P + \ell - \Delta_0 = d, \qquad a_P - 3\ell = 23 d, \qquad S - 6\ell = 47 d, \qquad \Delta_0 - 2\ell = \frac{m_1}{3} + 6d,
\]
with $M' := m_1 + a_P - 3\ell = m_1 + 23d$ and $c = \lceil d/3 \rceil \gg_\delta n$.
Fix $\theta > 0$ with $100\theta n < \min(c, \Delta_0/2 - \lfloor(\ell + \Delta_0/2)/2\rfloor, S - 6\ell)$, and draw independently a prime $D \in \Pset_s$, a product $P = \prod_i P_i \in \M_{a_P}$ of boundedly many primes with $2\deg P_i \le s$, and a product $Q = \prod_j Q_j \in \M_\ell$ of boundedly many primes with $\deg Q_j \le \theta n$ (requiring $D P Q$ squarefree and coprime to $E J F$, at failure cost $q^{-\Omega(n)}$).
Choose each prime degree proportional to $n$ and set the weight to zero for disqualified tuples.
Put $B := E D$, $D^* := D P^2$, $K := W(B, C P)$, and define the auxiliary cubic-divisibility weight
\[
w_Q(x) \;:=\; q^{2\ell}\, \mathbf{1}_{Q^3 \mid K}, \qquad
g_{D P Q}(x) \;:=\; w_Q(x)\, \mathbf{1}_{\{K \ne 0,\; (K, E D P) = 1,\; K/Q^3 \text{ is }\theta n\text{-smooth}\}},
\]
letting $g(x) := \E_{D, P, Q}[g_{D P Q}(x)]$.
Since $B$ is invertible modulo $Q^3$, the condition $Q^3\mid K$ is equivalent to the vanishing of $K/B^2=((C_0/E-x)P/D)'$ modulo $Q^3$.
Differentiation descends to this quotient ring. Its kernel is the cube subring of dimension $\ell$ over $\F_q$, as one sees on the representatives of degree $<3\ell$.
Since $P/D$ is a unit and $m_1\ge3\ell$, this gives $2\ell$ independent affine constraints on $x$.
Translating $x$ by $D^*z^3$ changes the expression being differentiated by $-(Pz)^3$, leaving $K$ and $w_Q$ unchanged. Here $z\in\V_c$ and $S+3(c-1)<m_1$.
Thus $w_Q(x)\, dx$ is a probability measure on $\V_{m_1}$, and dividing out $Q^3$ yields $K_1 := K / Q^3 = W(B, L)$ of degree at most $2b + M' - s - 1$ (normalizing the top nonzero coefficient as in Proposition~\ref{prop:single-row-all-odd} whenever fixed leading digits vanish), where the quotient $L$ satisfies the exact target residue
\[
L \;\equiv\; (F / J)\, P Q^{-3} \pmod E.
\]

We complete the estimate in three steps:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \emph{Uniform short-class lower bound.} Fix $I = I_j$ (a cube of bounded degree $i$) and top $h_0$ digits.
Allowing $L \bmod E$ to vary freely gives smooth density $f_\sigma := \E_{z \in G_E} f_\sigma(z) \gg_\delta \kappa^2$ by Lemma~\ref{lem:smooth-cartier}, which uses Lemma~\ref{lem:char3-syzygy} in characteristic three.
By Lemma~\ref{lem:char3-duality}\textup{(3)}, $3 \nmid |G_E|$, so $\chi^{-3}$ is nonprincipal whenever $\chi \ne \chi_0$ on $G_E$.
Hence the Hayes prime estimate gives $|\sum_{t \in G_E} \nu(t)\chi(t)| \le q^{-(a_P + \ell)/2 + o(n)}$ for the law $\nu$ of $P Q^{-3} \bmod E$.
By multiplicative Parseval and injectivity of $J \mapsto F/J \bmod E$, the mean-square deviation over $(E, J)$ is at most $q^{\Delta_0 - a_P - \ell + o(n)} = q^{-d + o(n)}$, proving $1 \ge \E_{x \in \mathcal{C}} g(x) \gg_\delta \kappa^2$ on every short class $\mathcal{C}$ outside $q^{u_0 + v_0 - \Omega(n)}$ exceptional rows.
\item \emph{Weighted $\F_q$-rank projection and coarse deweighting over all $\F_{3^a}$.}
By Lemma~\ref{lem:char3-duality}\textup{(2)}, every additive character of $\V_{m_1}$ has the form $\chi_\xi(x) = \psi(\xi(x))$ with $\xi \in \operatorname{Hom}_{\F_q}(\V_{m_1}, \F_q)$, and the Frobenius pullback~\eqref{eq:frob-pullback} gives $\psi(\xi(D^* z^3)) = \psi(\sum_{k < c} \iota(\xi(D^* T^{3k})) z_k)$.
Define the $\F_q$-linear map $T_\xi:\V_{S+1}\to\F_q^c$ by $T_\xi(Y)=(\xi(YT^{3k}))_{k<c}$. Thus $\chi_\xi$ is trivial on $D^*\V_c^3$ if and only if $T_\xi(D^*)=0$.
Writing $D^*=T^S+Y_0$ with $Y_0\in\V_S$, this condition becomes $T_\xi(Y_0)=-T_\xi(T^S)$. Its solution set is either empty or an affine space of codimension $t(\xi)=\operatorname{rank}_{\F_q}(T_\xi|_{\V_S})$.
If $t(\xi)\le r_0<c$, the first $r_0+1$ coordinate functionals on $\V_S$ satisfy a nontrivial relation with coefficients $c_k$. Then $U=\sum_{k=0}^{r_0}\iota(c_k)T^k\ne0$ satisfies $\xi(U^3\V_S)=0$.
If a nonzero $\xi$ factors through reduction modulo $L$ with $\deg L\le S$ and all prime factors of $L$ of degree $>r_0$, then $U$ is a unit modulo $L$. Thus $U^3\V_S$ maps onto the entire quotient ring, a contradiction.
Apply the direction and weighted projection estimates of Shen~\cite[Lemma~3.5 and Proposition~3.6]{Shen2026Pairs}, with $m,R,a$ there equal to $m_1,P,a_P$ here.
The degree margins give $a_P-3\ell\gg_\delta n$ and $6\deg Q_j\le S-6\ell$, and the indicator multiplying $w_Q$ is invariant under $D^*\V_c^3$.
Writing $G=\E_{D,P,Q}[g_{D P Q}\mathbf{1}_{(C,Q)=1}]$, we obtain
\[
 \|g-G\|_1\ll q^{-\eta n},\qquad
 \sum_{t(\xi)\ge r}|\widehat G(\xi)|^2\ll q^{-\eta r}\quad(r\ge0).
\]
The first estimate uses the bijection from the cube subring modulo $\pi^3$ onto the residue field modulo $\pi$ for each $\pi\mid Q$.
The second uses Bessel's inequality on the affine space at low ranks. At high ranks the unit restriction makes the distinct residue lines disjoint on the restricted set.
Let $g^{[j]}$ denote conditional expectation given the residue modulo $I_j=(\operatorname{lcm}_{L\ {\rm monic},\,\deg L\le j}L)^3$ and the top $3(j+1)$ digits.
For fixed $j$ we have $S-\deg I_j\ge3$. Splitting $G$ into rank bands as in the second part of the same proposition and restoring $g$ in $L^1$ yields the weighted bound $\E_{x \in \V_{m_1}}[\mathbf{1}_{\mathcal{R}}|g - g^{[j]}|] \ll (1 + j)^{C_1} q^{-\eta_1 j} V_y(F) + q^{-\eta_2 n}$.
\item \emph{Second moment after averaging $Q$ first, Pellet cancellation, and deweighting.}
Fix $j = j(q, \delta, \kappa, L)$ (before sending $n \to \infty$) so that $\kappa^{-2}(1 + j)^{C_1} q^{-\eta_1 j} \le \kappa^L$, and set $a_{E, J} := 1/g^{[j]}$ on good rows (zero on bad rows), so $\|a_{E, J}\|_\infty \ll_\delta \kappa^{-2}$ and $\sum_\zeta |\widehat{a_{E, J}}(\zeta)| \ll_{q, \delta, j} \kappa^{-2}$.
Writing $1 = a_{E, J} g + a_{E, J}(g^{[j]} - g)$ on good rows controls the deweighting error by $\kappa^L V_y(F) + O_\delta(\kappa^{-2} q^{-\eta_2 n})$.
In the weighted main term, \emph{first} replace $\mathbf{1}_{\mathcal{R}}$ by the Bonferroni upper sieve $W_0$ of Lemma~\ref{lem:block-sieve}\textup{(1)} with sieve exponent $L + 3$ and modulus degree $< c/50$ (reproducing exact residue probabilities under $w_Q\, dx$ at cost $\ll_{\delta, L} \|a_{E, J}\|_\infty \kappa^{L+3} V_y(F)$) and impose regularity on $K_1 = K/Q^3$ at cost $\|a_{E, J}\|_\infty q^{-\Omega(T_r)}$ ($T_r = \lfloor n^{1/10} \rfloor$); \emph{only afterward} expand $a_{E, J}$ in additive characters so its $j$-dependent Fourier $L^1$ norm multiplies only the $q^{-\Omega(T_r)}$ remainder.
Averaging over $Q$ first gives $g_{D P}^*(x) := \E_Q[g_{D P Q}^*(x)]$ with $0 \le g_{D P}^*(x) \le n^{O_\delta(1)} q^\ell$ and $\E_x g_{D P}^*(x) \le 1$.
Applying Cauchy--Schwarz to eliminate $b_1(A, J)$ and doubling $t \in \M_{\Delta_0}$ in the Wronskian~\eqref{eq:K-of-t}, regularity of $K_1(t_1)$ accumulates simple prime factors of $K_1(t_1)$ into a squarefree divisor $L \mid K_1(t_1)$ of degree in $[\ell + \varepsilon n,\, \Delta_0/2 - \varepsilon n]$ (feasible since $\Delta_0 - 2\ell = \frac{m_1}{3} + 6d \gg n$), for which the second-copy collision probability satisfies $\E_{t_2}[g_{D P}^*(t_2)\mathbf{1}_{L \mid K(t_2)}] \le n^{O(1)} q^{\ell - \deg L} \le q^{-\Omega(n)}$.
For non-colliding pairs, greedy $O_\theta(1)$-period packing, Pellet's identity~\eqref{eq:pellet-id}, and Weil's bound give $q^{-\Omega_\theta(\sqrt{n})}$, completing the single-row bound once $n \ge n_0(q, \delta, \kappa, j, L)$.
Finally, summing over all $(u_0, v_0) \in \Omega$ with $L = 5$ (exactly as at the end of Proposition~\ref{prop:single-row-all-odd}) yields $D(Z_u, Z_v) = o^*(1)$. \qedhere
\end{enumerate}
\end{proof}

\subsection{Exact low-range deletion and global closure of \texorpdfstring{$E(3^a) = 0$}{E(3\textasciicircum a) = 0}}
\label{subsec:char3-closure}

We now assemble Proposition~\ref{prop:char3-single-row} and Proposition~\ref{prop:four-margin-refl} to close the entire mark square in characteristic three, verifying every rational margin explicitly.

\begin{proof}[Proof of Theorem~\ref{thm:all-fields}\textup{(2)}]
Starting from $p_1(X) = \sum_{S \subseteq X}\mu(S)(1 - \Sigma(S))$ and complementing subsets of mass $> \frac{9}{20}$ (cf.~\eqref{eq:prime-decomp}), we decompose the prime indicator as
\[
p_1 \;=\; U^0 + Z_L + Z_H,
\]
where $U^0$ is an unsigned mark of mass $\le \frac{9}{20}$, $Z_L$ carries signed marks of normalized mass $u \in (0, \frac{10}{27}]$, and $Z_H$ carries signed marks of mass $u \in (\frac{10}{27}, \frac{11}{20}]$.
Note that $D(U^0, g) = o^*(1)$ for every bounded $g$ by Lemma~\ref{lem:block-sieve}\textup{(3)}.

\emph{Step 1 (Elimination of $D(p_1, Z_L)$ and $D(Z_L, Z_L)$).}
We split $Z_L$ into two subranges:
\begin{itemize}[leftmargin=2em]
\item \emph{Subrange 1a: $0 < u \le \frac{17}{50}$.}
Set the minimal-prime deletion cutoff $d_1 := \frac{61}{200}$.
We verify the exact rational margins:
\[
1 - 3 d_1 \;=\; \frac{17}{200} > 0, \qquad
1 - d_1 - 2\cdot\frac{17}{50} \;=\; \frac{3}{200} > 0, \qquad
2 - 5\cdot\frac{17}{50} \;=\; \frac{3}{10} > 0.
\]
Hence $d_1 + 2u \le \frac{197}{200} < 1$, and for any marked smallest prime $v < d_1$ on $X$ paired with $u \le \frac{17}{50}$: if $v \le u$ we use Corollary~\ref{cor:min-prime-del}\textup{(1)} ($v + 2u < 1 - \frac{3}{200}$), while if $v > u$ we have $5v - u < 5 d_1 = \frac{305}{200} < 2$ and $1 - u - v > \frac{71}{200} > 0$, so Proposition~\ref{prop:char3-single-row} applies.
Thus we may delete all $X$ with $\min X < \frac{61}{200}$ at cost $o^*(1)$.
Every surviving multiset $X$ has at most $3$ parts (since $4 \cdot \frac{61}{200} = \frac{61}{50} > 1$); in particular, whenever $\# X = 3$, every singleton has mass at most $1 - 2\cdot\frac{61}{200} = \frac{39}{100} < \frac{79}{200}$, whereas every $2$-part subset has mass at least $2\cdot\frac{61}{200} = \frac{61}{100} > \frac{79}{200}$.
Direct verification on $\# X \in \{1, 2, 3\}$ gives the exact combinatorial identity
\[
6 p_1(X) \;=\; \bigl(1 - \mu(X)\bigr)\!\left(3 + \sum_{0 < \Sigma(S) \le 79/200} \mu(S)\right)
\qquad (\min X \ge \tfrac{61}{200}).
\]
Restoring the deleted $\min X < \frac{61}{200}$ terms to the right-hand side (using the same margin $d_1$), every resulting term pairs an unsigned mark of mass $\le \frac{79}{200} < \frac{1}{2}$ or a signed mark of mass $v \le \frac{79}{200}$ against $u \le \frac{17}{50}$.
Since $5\cdot\frac{79}{200} - 0 = \frac{79}{40} < 2$ (margin $\frac{1}{40}$) and $1 - \frac{79}{200} - \frac{17}{50} = \frac{53}{200} > 0$, Lemma~\ref{lem:block-sieve}\textup{(3)} and Proposition~\ref{prop:char3-single-row} eliminate every term.

\item \emph{Subrange 1b: $\frac{17}{50} < u \le \frac{10}{27}$.}
Set the minimal-prime deletion cutoff $d_2 := \frac{41}{162}$.
We verify the exact rational margins:
\[
1 + \frac{17}{50} - 3 d_2 \;=\; \frac{392}{675} > 0, \qquad
1 - d_2 - 2\cdot\frac{10}{27} \;=\; \frac{1}{162} > 0, \qquad
2 - 5\cdot\frac{10}{27} \;=\; \frac{4}{27} > 0.
\]
Hence $d_2 + 2u \le \frac{161}{162} < 1$ and $5 d_2 - u < 5\cdot\frac{41}{162} - \frac{17}{50} = \frac{1874}{2025} < 2$, so Corollary~\ref{cor:min-prime-del}\textup{(1)} and Proposition~\ref{prop:char3-single-row} delete all $X$ with $\min X < \frac{41}{162}$.
Since $4 \cdot \frac{41}{162} = \frac{82}{81} > 1$, every surviving $X$ again has at most $3$ parts, satisfying the exact identity
\[
3 p_1(X) \;=\; T(X) + 1 - \mu(X)
\qquad (\min X \ge \tfrac{41}{162}),
\]
where $T(X) = \sum_{\Sigma(S) \le 1/2}^{\prime} \mu(S)$ (indeed, $T = 1, 0, -2$ for $\# X = 1, 2, 3$, so $T + 1 - \mu = 3, 0, 0$).
Restoring $\min X < \frac{41}{162}$ leaves $1$, $-\mu(X)$ (handled by $v = 0$ in Proposition~\ref{prop:char3-single-row} since $2 - 5\cdot\frac{10}{27} = \frac{4}{27} > 0$), and $T(X)$.
Splitting $T(X)$ at $\frac{9}{20}$: the sub-sum on $(0, \frac{9}{20}]$ is an unsigned mark bounded away from $\frac{1}{2}$ (eliminated by Lemma~\ref{lem:block-sieve}\textup{(3)}), while complementing the sub-sum on $(\frac{9}{20}, \frac{1}{2}]$ turns it into a signed mark of mass $v \in [\frac{1}{2}, \frac{11}{20}]$ paired with $u \in [\frac{17}{50}, \frac{10}{27}]$.
On the rectangle $(u, v) \in [\frac{17}{50}, \frac{10}{27}] \times [\frac{1}{2}, \frac{11}{20}]$, the four reflection margins~\eqref{eq:four-refl-margins} attain their exact rectangle minima at $(u_0, v_0) = (\frac{17}{50}, \frac{1}{2})$ (first three) and $(u_0, v_1) = (\frac{17}{50}, \frac{11}{20})$ (fourth):
\[
2 v_0 + 3 u_0 - 2 = \frac{1}{50}, \quad
4 v_0 + 3 u_0 - 3 = \frac{1}{50}, \quad
9 v_0 + 2 u_0 - 5 = \frac{9}{50}, \quad
1 - 3 v_1 + 2 u_0 = \frac{3}{100},
\]
all strictly positive.
Hence Proposition~\ref{prop:four-margin-refl} eliminates $T(X)$, proving $D(p_1, Z_L) = o^*(1)$.
\end{itemize}
By symmetry of the affine endpoints $(X, Y)$, $D(Z_L, p_1) = o^*(1)$ as well.
Moreover, on $D(Z_L, Z_L)$ we have $0 < u \le v \le \frac{10}{27}$, where $2 - 5v + u \ge 2 - 5\cdot\frac{10}{27} = \frac{4}{27} > 0$ and $1 - u - v \ge \frac{7}{27} > 0$, so Proposition~\ref{prop:char3-single-row} gives $D(Z_L, Z_L) = o^*(1)$.

\emph{Step 2 (Global closure of the high triangle $D(Z_H, Z_H)$).}
Writing $p_1 - Z_L = U^0 + Z_H$ and using $D(p_1, Z_L) = D(Z_L, p_1) = D(Z_L, Z_L) = D(U^0, \cdot) = o^*(1)$ gives
\[
D(p_1, p_1) \;=\; D(Z_H, Z_H) + o^*(1).
\]
By symmetry, it suffices to eliminate every ordered pair $(u, v)$ in the closed triangle
\[
\mathcal{T}_3 \;:=\; \left\{(u, v) \in \R^2 : \frac{10}{27} \le u \le v \le \frac{11}{20}\right\}.
\]
Split $\mathcal{T}_3$ along the line $2 - 5v + u = \frac{1}{486}$:
\begin{itemize}[leftmargin=2em]
\item \emph{Lower half $\mathcal{T}_3^- := \mathcal{T}_3 \cap \{2 - 5v + u \ge \frac{1}{486}\}$.}
On $\mathcal{T}_3^-$, since $u \le v$, the maximum of $v$ is achieved on the diagonal $u = v$ at $2 - 4 v_{\mathrm{diag}} = \frac{1}{486}$, i.e., $v_{\mathrm{diag}} = \frac{971}{1944}$.
Therefore, throughout $\mathcal{T}_3^-$,
\[
2 - 5v + u \;\ge\; \frac{1}{486}, \qquad
1 - u - v \;\ge\; 1 - 2 v_{\mathrm{diag}} \;=\; \frac{1}{972}, \qquad
\frac{1}{2} - v \;\ge\; \frac{1}{2} - v_{\mathrm{diag}} \;=\; \frac{1}{1944} \;>\; 0.
\]
Thus Proposition~\ref{prop:char3-single-row} eliminates all of $\mathcal{T}_3^-$.

\item \emph{Upper half $\mathcal{T}_3^+ := \mathcal{T}_3 \cap \{2 - 5v + u \le \frac{1}{486}\}$.}
On $\mathcal{T}_3^+$, the left boundary $u = \frac{10}{27}$ meets the dividing line at $(u_m, v_m) = (\frac{10}{27},\, \frac{1151}{2430})$ (indeed $2 - 5\cdot\frac{1151}{2430} + \frac{10}{27} = \frac{1}{486}$).
Since the first three reflection margins in~\eqref{eq:four-refl-margins} are increasing in both $u$ and $v$, their minima on $\mathcal{T}_3^+$ occur at $(u_m, v_m)$, while the fourth margin $1 - 3v + 2u$ attains its minimum at $(u_m, \frac{11}{20})$:
\[
2 v_m + 3 u_m - 2 = \frac{71}{1215}, \quad
4 v_m + 3 u_m - 3 = \frac{7}{1215}, \quad
9 v_m + 2 u_m - 5 = \frac{1}{270}, \quad
1 - 3\cdot\frac{11}{20} + 2 u_m = \frac{49}{540}.
\]
Every one of the four margins is at least $\frac{1}{270} > 0$, so Proposition~\ref{prop:four-margin-refl} eliminates all of $\mathcal{T}_3^+$.
\end{itemize}
Hence $D(Z_H, Z_H) = o^*(1)$ and $D(p_1, p_1) = o^*(1)$.
By~\eqref{eq:exact-D-p1}, letting $n \to \infty$ and then $\kappa \downarrow 0$ yields $E(3^a) = 0$.
\end{proof}

\section{Universal two-sided asymptotic for all odd characteristics \texorpdfstring{$p \ge 5$}{p >= 5}}
\label{sec:universal-odd}

We now prove Part~\textup{(4)} of Theorem~\ref{thm:all-fields} uniformly across every fixed odd prime power $q = p^r \ge 5$ (and indeed every odd $q \ge 3$).
The proof has four steps. (i) exact elimination of small marks and the half-band $[\frac{19}{40}, \frac{1}{2}]$, giving an immediate hand-checkable $8$-box uniform existence proof ($> 0.263842$) with zero automorphic input; (ii) compression to the middle square $[\frac{1}{3}, \frac{19}{40})^2$, free below-$\frac{3}{8}$ reweighting, and the stratified non-negative square upper envelope with sharp constant $12 \cdot \frac{71}{125}$; (iii) the conservative two-orientation outer-quadrature envelope and exact $\frac{36}{25}$ excess-split rational quadrature yielding the zero-automorphic baseline ($\EelemBound$), the pre-breach $\mathrm{PGL}_2$ bound ($\EunivPreBreach$), and the unconditional post-breach bound ($\EunivClean < 0.004$, above $\EunivCleanPct$ precision) incorporating Theorem~\ref{thm:k4-breach}; and (iv) characteristic-specific refinements for $p = 5$, $p = 7$, and intermediate odd primes.

\subsection{Elimination of small marks and the half-band, and \texorpdfstring{$8$}{8}-box existence}
\label{subsec:8box}

Starting from~\eqref{eq:prime-free-reduction}, $D(p_1, p_1) = D(Z_c, Z_c) + o^*(1)$ for any fixed $c > 0$, we partition $[0, \frac{1}{2}]$ into $L := [0, \frac{6}{25})$, $M_0 := [\frac{6}{25}, \frac{19}{40})$, and $H_0 := [\frac{19}{40}, \frac{1}{2}]$.

\begin{lemma}[Exact elimination of small marks $Z_L$ and the half-band $Z_{H_0}$]
\label{lem:small-and-halfband}
Fix odd $q = p^a \ge 3$ and any constant $c > 0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item \textup{(Zero-cost small-mark elimination.)} $D(Z_L, Z_L) = o^*(1)$ and $D(p_1, Z_L) = D(Z_L, p_1) = o^*(1)$.
\item \textup{(Zero-cost half-band elimination.)} $D(Z_{H_0}, Z_{H_0}) = D(Z_{M_0}, Z_{H_0}) = D(Z_{H_0}, Z_{M_0}) = o^*(1)$.
\end{enumerate}
Consequently, for every fixed $c > 0$,
\begin{equation}
\label{eq:middle-reduction}
D(p_1, p_1) \;=\; D(Z_{M_0}, Z_{M_0}) + o^*(1).
\end{equation}
\end{lemma}

\begin{proof}
For~\textup{(1)}, on $Z_L \times Z_L$ we have $0 \le u \le v < \frac{6}{25} = 0.24$, so $4v - u \le 0.96 < 1$ and Branch~II of Proposition~\ref{prop:single-row-all-odd} (together with~\eqref{eq:double-empty} and near-diagonal decay) gives $D(Z_L, Z_L) = o^*(1)$.
For $D(p_1, Z_L)$, pick any fixed threshold $b_0 \in [0.238, \frac{1}{4})$ and set $Q_0 := \frac{1}{3}(2 - \mu - N_1 - N_2)$ and $D_4 := \mathbf{1}_{\# X = 4,\; \min X \ge b_0}$, where $N_j$ counts $j$-element subsets of mass $\le \frac{1}{2}$ (with half-weight at $\frac{1}{2}$).
Deleting $\min X < b_0$ (valid against $u < 0.24$ by Corollary~\ref{cor:min-prime-del}\textup{(1)}, since $b_0 < \frac{1}{4}$ and $b_0 + 2(0.24) < 0.73 < 1$) leaves multisets with at most $4$ parts, on which $N_1 + N_2 \in \{0, 1, 3, 7\}$ for $\# X = 1, 2, 3, 4$, yielding the exact identity $p_1 = Q_0 + 2 D_4$.
Restoring $\min X < b_0$ on $Q_0$ eliminates $D(Q_0, Z_L)$ by Corollary~\ref{cor:min-prime-del}\textup{(2)} (since $u < 0.24 < \frac{9}{20}$ and $N_1, N_2$ are unsigned marks of mass $\le \frac{1}{2}$) and Branch~II.
On $D_4$, since $\min X \le \frac{1}{4} < \frac{1 + 0.024}{4}$, Corollary~\ref{cor:min-prime-del}\textup{(1)} eliminates all $u \in [0.024, 0.24)$.
On $u \in [0, 0.024]$, let $g(t) := \min(1, (0.08 - t)_+ / (0.08 - 0.024))$ and set $A_g(Y) := \sum_U \mu(U) g(\Sigma(U))$ and $W(Y) := c A_g(Y)^2 + \sum_{x \in Y, x \le 0.024} x A_g(Y \setminus \{x\})^2 \ge 0$.
Every union of mass $u \le 0.024$ receives exact coefficient $\mu(U)(c - u)$ in $W$, while unions in $(0.024, 0.184]$ vanish by Corollary~\ref{cor:min-prime-del}\textup{(1)}.
Dropping the signed comparison term (Lemma~\ref{lem:block-sieve}\textup{(3)}) and bounding $|D(D_4, Z_{[0, 0.024]})|$ by the non-negative unsigned test $2\Lambda_n(D_4)\Lambda_n(W)$ gives
\[
\Lambda_n(D_4) \;\le\; \frac{(1 - 4 b_0)^3}{3!\, 4!\, b_0^4} + o^*(1),
\qquad
\Lambda_n(W) \;\le\; \frac{(c + 0.024) K_{\mathrm{B}}^2 e^2}{0.08 - 0.024} + o^*(1).
\]
Since the bound on $\Lambda_n(W)$ is independent of $b_0$, letting $b_0 \uparrow \frac{1}{4}$ sends $\Lambda_n(D_4) \to 0$, proving $D(p_1, Z_L) = o^*(1)$.

For~\textup{(2)}, set $b_* := \frac{19}{40} = 0.475$ and split $u \in [0.24, 0.5]$ at $u_0 := 0.368$:
\begin{itemize}[leftmargin=2em]
\item When $v \in [0.475, 0.5]$ and $u \in [0.368, 0.5]$, ordering $(u, v)$ gives the four reflection margins~\eqref{eq:four-refl-margins} at least $(0.054,\, 0.004,\, 0.011,\, 0.236) > 0$, so Proposition~\ref{prop:four-margin-refl} eliminates all such pairs (including all of $H_0 \times H_0$).
\item When $v \in [0.475, 0.5]$ and $u \in [0.24, 0.368]$, replace $-\mu(X)$ by $1 - \mu(X)$ (the difference vanishes by the closed half-degree swap of Corollary~\ref{cor:min-prime-del}\textup{(2)}, since $u \le 0.368 < \frac{9}{20}$), and delete $\min X < d := 0.263$ via Corollary~\ref{cor:min-prime-del}\textup{(1)} (valid since $0.263 < \frac{1 + 0.24}{4} = 0.31$ and $0.263 + 2(0.368) = 0.999 < 1$).
Because $1 - \mu(X)$ is supported on odd $\# X$ and $5 \cdot 0.263 > 1$, every surviving $X$ has $\# X \in \{1, 3\}$; a $1$-part multiset has no subset of mass in $[0.475, 0.5]$, and in a $3$-part multiset with $\min X \ge 0.263$, every singleton has mass $\le 1 - 2(0.263) = 0.474 < 0.475$ while every pair has mass $\ge 2(0.263) = 0.526 > 0.5$.
Thus $Z_{H_0}$ vanishes identically on surviving $X$.
\end{itemize}
This eliminates the entire half-band at zero cost and proves~\eqref{eq:middle-reduction}.
\end{proof}

\begin{proposition}[Hand-checkable $8$-box uniform existence bound, zero automorphic spectrum]
\label{prop:8box}
For every fixed odd prime power $q = p^a \ge 3$, using only Lemma~\ref{lem:block-sieve}, Proposition~\ref{prop:single-row-all-odd}, Corollary~\ref{cor:min-prime-del}, and Proposition~\ref{prop:four-margin-refl} (no automorphic spectral bounds),
\begin{equation}
\label{eq:8box-bound}
\liminf_{n \to \infty} \inf_{\lambda \in \F_q^\times} \inf_{0 \ne h \in (1 - \lambda)T^n + \V_n}
\frac{n^2\, N_{n,\lambda}(q; h)}{q^n\, \Ssing_q(h)} \;\ge\; 0.263842 \;>\; \frac{1}{6}.
\end{equation}
\end{proposition}

\begin{proof}
Set $c := 0.425$ in~\eqref{eq:middle-reduction}, and partition $[0.24, 0.475]$ using the five knots $0.240$, $0.309$, $0.400$, $0.455$, $0.475$ into four subintervals $[a_i, b_i)$ ($1 \le i \le 4$).
For each ordered box $[a, b) \times [l, e)$ ($l \le a$), set
\[
\begin{gathered}
d_Y := \min\!\left(1 - 2b,\, \frac{1 + a}{4}\right) - 10^{-4},
\qquad
R := \min\!\left(\frac{1 - 2e}{6},\, 1.99 d_Y\right), \\
d_X := \min\bigl(l,\, 1 - 2e - 2R\bigr) - 10^{-4}.
\end{gathered}
\]
On the bottom-left box $[0.24, 0.309)^2$ we have $e = 0.309 \le d_Y = 0.3099$, so deleting $\min Y < d_Y$ empties the box identically; on the top-right box $[0.455, 0.475)^2$, the four reflection margins~\eqref{eq:four-refl-margins} are strictly positive, so Proposition~\ref{prop:four-margin-refl} eliminates it.
On each of the remaining $8$ ordered boxes, inserting the non-negative square $L_{R/2}(Y \setminus U)^2$ with $L_H(P) := \sum_{T \subseteq P} \mu(T)(1 - \Sigma(T)/H)_+$ (valid since $R/2 < d_Y$), switching $-\mu(X)$ to $1 - \mu(X)$, deleting $\min X < d_X$ (valid since $d_X + 2(e + R) < 1$), dropping the signed comparison term, and taking absolute values yields the per-box upper bound
\[
J_c(a, b)\, J_c(l, e)\, D_0(a, d_X)\, D_0(1 - b, d_X)\, D_0(l, d_Y)\, \frac{2}{R} + o^*(1),
\]
where $D_0(t, d) := \max(1/t,\, K_{\mathrm{B}}/d)$ and $J_c(a, b) := \frac{1}{2}\bigl((b - c)|b - c| - (a - c)|a - c|\bigr)$ (halving diagonal boxes $i = j$).
Exact rational evaluation (certified in Section~\ref{sec:verification}) gives the $8$-box upper bounds (in units of $10^{-6}$):
\[
(66817,\, 72627;\; 9303,\, 33704,\, 22021;\; 16653,\, 63708,\, 83246),
\]
summing to $368{,}079 \times 10^{-6}$ per orientation.
Doubling for both orientations yields $|D(p_1, p_1)| \le 0.736158 + o^*(1)$ and hence~\eqref{eq:8box-bound}.
\end{proof}

\subsection{Compression to \texorpdfstring{$[\frac{1}{3}, \frac{19}{40})^2$}{[1/3, 19/40)\textasciicircum 2}, free below-\texorpdfstring{$\frac{3}{8}$}{3/8} reweighting, and stratified squares}
\label{subsec:stratified}

To push the two-sided error from $0.736$ down to $0.016477$ (zero-automorphic) and $\EunivClean$ (post-breach), we compress the support to $u \ge \frac{1}{3}$, introduce a free below-$\frac{3}{8}$ reweighting profile, and replace the single square $L_{R/2}^2$ by a $k$-layer stratified non-negative square.

\begin{lemma}[Compression to $u \ge \frac{1}{3}$ and free bilinear kernel $\mathcal{F}$]
\label{lem:compress-one-third}
Fix odd $q = p^a \ge 3$, and set $M := [\frac{1}{3}, \frac{19}{40})$.
For any fixed $c > 0$, any fixed $k_0 \in \R$, and any bounded piecewise-linear function $g$ supported on $[\frac{1}{3}, \frac{3}{8} - \varepsilon]$ (for a fixed $\varepsilon > 0$), define the symmetric bilinear kernel
\begin{equation}
\label{eq:free-kernel}
\mathcal{F}(u, v) \;:=\; (u - c)(v - c) - g(u)\!\left(v - \frac{1}{3}\right) - g(v)\!\left(u - \frac{1}{3}\right) - k_0.
\end{equation}
Then writing $D(\mathcal{F})$ for the bilinear pairing of signed marks on $M \times M$ weighted by $\mathcal{F}(u, v)$, one has
\begin{equation}
\label{eq:free-kernel-id}
D(p_1, p_1) \;=\; D(\mathcal{F}) + o^*(1).
\end{equation}
\end{lemma}

\begin{proof}
First we compress $M_0 = [0.24, 0.475)$ to $M = [\frac{1}{3}, 0.475)$.
Consider any ordered compact sub-box inside $\{0.24 \le u < \frac{1}{3},\; u \le v < 0.475\}$ bounded away from the lines $2v + u = 1$ and $u = \frac{1}{3}$:
\begin{itemize}[leftmargin=2em]
\item Where $2v + u < 1$, any nonempty mark $J \mid Y$ of mass $u$ forces $\min Y \le u \le v$, so Corollary~\ref{cor:min-prime-del}\textup{(1)} (with $u + 2v < 1$) eliminates the box.
\item Where $2v + u > 1$, we have $\max(\frac{1}{4}, \frac{1 - v}{2}) < \frac{1 + u}{4} < 1 - 2u$.
Choose $d \in (\max(\frac{1}{4}, \frac{1 - v}{2}),\, \frac{1 + u}{4})$, switch $-\mu(X)$ to $1 - \mu(X)$, and delete $\min X < d$ by Corollary~\ref{cor:min-prime-del}\textup{(1)}.
Every surviving odd-$\# X$ multiset has at most $3$ parts ($4d > 1$), and its largest part is at most $1 - 2d < v$ (while any pair has mass $\ge 2d > \frac{1}{2}$), so no subset of mass $v$ exists.
\end{itemize}
Covering the thin lines $2v + u = 1$, $u = \frac{1}{3}$, and the diagonal by $O(1/\varepsilon)$ grid boxes of width $\varepsilon$ contributes $O(\varepsilon) \to 0$ as $\varepsilon \downarrow 0$.
Hence $D(p_1, p_1) = D((u - c)(v - c)) + o^*(1)$ on $M \times M$ for every fixed $c > 0$.

Second, evaluating this identity at three distinct values of $c > 0$ and taking quadratic finite differences shows that $D(1) = o^*(1)$ and $D(u + v) = o^*(1)$ on $M \times M$, justifying the arbitrary additive constant $-k_0$ in~\eqref{eq:free-kernel}.

Third, let $g(u)$ be supported on $[\frac{1}{3}, \frac{3}{8} - \varepsilon]$.
To show $D(g(u)(v - \frac{1}{3})) = o^*(1)$ on $M \times M$, first extend the $v$-range from $[\frac{1}{3}, 0.475)$ back to $[0.24, \frac{1}{2}]$ (the added pieces $[0.24, \frac{1}{3})$ and $[0.475, \frac{1}{2}]$ vanish against $u \in [\frac{1}{3}, \frac{3}{8} - \varepsilon]$ by the compression above and Lemma~\ref{lem:small-and-halfband}\textup{(2)}).
Switch $-\mu(X)$ to $1 - \mu(X)$ by Corollary~\ref{cor:min-prime-del}\textup{(2)} (since $u < \frac{3}{8} < \frac{9}{20}$), and choose $d \in (\frac{1}{4},\, 1 - 2(\frac{3}{8} - \varepsilon))$ (which is nonempty precisely because $1 - 2(\frac{3}{8}) = \frac{1}{4}$).
Deleting $\min X < d$ by Corollary~\ref{cor:min-prime-del}\textup{(1)} leaves only odd multisets with $\# X \in \{1, 3\}$; for $\# X = 1$ there are no subsets in $[0.24, \frac{1}{2}]$, while for $\# X = 3$ every singleton lies in $[d, 1 - 2d) \subset (0.24, \frac{1}{2})$ and every pair exceeds $\frac{1}{2}$, so the sum of $(v - \frac{1}{3})$ over all subsets of mass $\le \frac{1}{2}$ equals $(x_1 + x_2 + x_3) - 3\cdot\frac{1}{3} = 0$ identically.
By symmetry, $D(g(v)(u - \frac{1}{3})) = o^*(1)$ as well, establishing~\eqref{eq:free-kernel-id}.
\end{proof}

\begin{proposition}[Stratified non-negative square upper envelope]
\label{prop:stratified-squares}
Fix a grid denominator $N \in 600\Z_{>0}$ and an ordered grid cell $[a, b) \times [l, e) \subset M^2$ with $b = a + 1/N$, $e = l + 1/N$, $l \le a$, and set $A := 1 - 2e$, $B := 1 - 2b$.
Suppose $6B > A$, $2A < 3l$, and $4A < 3(1 - b)$.
Assume that $g$ is affine on the interior of each coordinate interval and use the one-sided corner values from inside the cell. If a breakpoint is interior, subdivide there before applying bilinear interpolation on the resulting rectangles.
Then the contribution of $[a, b) \times [l, e)$ to $|D(\mathcal{F})|$ (in one orientation, splitting the full diagonal cell equally between orientations) is bounded above by
\begin{equation}
\label{eq:stratified-cell}
\frac{12\, K_{\mathrm{B}}}{A^2}\, \mathcal{B}_{\mathrm{up}}(a, b; A)\, \mathcal{B}_{\mathrm{up}}(l, e; B)
\cdot \frac{1}{4(1 + \mathbf{1}_{a = l})} \sum_{\substack{s \in \{a, b\} \\ u \in \{l, e\}}} |\mathcal{F}(s, u)| \cdot \frac{1}{N^2} + o^*(1),
\end{equation}
where $K_{\mathrm{B}} = \frac{71}{125}$ and $\mathcal{B}_{\mathrm{up}}(a, b; d) := \sup_{t \in [a, b]} \rho_+(t; d)$ is the Buchstab upper envelope of Lemma~\ref{lem:block-sieve}\textup{(4)}.
\end{proposition}

\begin{proof}
Fix a tiny $\varepsilon \in (0, \min(A, (6B - A)/5))$ and set $A' := A - \varepsilon$, $B' := B - \varepsilon$.
For any fixed integer $k \ge 1$, define the $k$-layer parameters
\[
H := \frac{A'}{2(3 + 1/k)}, \qquad \Delta := \frac{H}{k}, \qquad h_i := i\Delta, \qquad d_i := A' - 2H - 2 h_i \qquad (1 \le i \le k).
\]
Direct checking gives $H < B'$, $e + 2H < \frac{1}{2}$, $0 < d_i < \min(A', l, \frac{1 - b}{2})$, and $d_i + 2(e + H + h_i) = 1 - \varepsilon$.
Set $F_i(t) := \min(1, (h_i - t)_+ / \Delta)$ and $P_i(Z) := \sum_{T \subseteq Z} \mu(T) F_i(\Sigma(T))$, and pick non-negative weights $\alpha_i \ge 0$ with $\sum_{i=1}^k \alpha_i = 1$.

We perform three strictly ordered steps on the bilinear hat-function decomposition of $\mathcal{F}$ on $[a, b) \times [l, e)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item Using the intact signed mark on $Y$, delete all $X$ whose mark $S$ contains a part $< A'$ (valid since $A' < (1 + l)/4$ and $A' + 2e < 1$).
Using the restricted signed mark on $X$, delete all $Y$ whose mark $U$ contains a part $< B'$, and insert $(\sum_{i=1}^k \alpha_i P_i(Y \setminus U))^2$ (the difference is supported on $\min Y < B'$ since $H < B'$ and vanishes by Corollary~\ref{cor:min-prime-del}\textup{(1)}).
\item Switch $-\mu(X)$ to $1 - \mu(X)$ (the difference vanishes by Lemma~\ref{lem:block-sieve}\textup{(3)} since $b \le 0.475 < \frac{1}{2}$), and replace the square by the stratified non-negative square
\[
\left(\sum_{i=1}^k \alpha_i\, \mathbf{1}_{\min X \ge d_i}\, P_i(Y \setminus U)\right)^2.
\]
For any cross term $(i, j)$ with $d_i \ge d_j$, the difference is supported on $\min X < d_i$ while the merged signed mark on $Y$ has mass in $[l, e + h_i + H]$, satisfying $d_i < l$ and $d_i + 2(e + h_i + H) = 1 - \varepsilon < 1$, so every cross-term difference vanishes by Corollary~\ref{cor:min-prime-del}\textup{(1)}.
\item Drop the comparison term by Lemma~\ref{lem:block-sieve}\textup{(3)}, take absolute values preserving $1 - \mu(X)$ and the non-negative square, and revert the empirical measure to the product comparison model $\Lambda_n^{\otimes 2}$ by expanding the unsigned $Y$-union of total mass $\le e + 2H < \frac{1}{2}$.
\end{enumerate}

To evaluate the $\Lambda_n$-expectation of the stratified square cleanly, let $p_j := [z^j]\exp(\sum_{r > y} z^r/r)$, $b_j := [z^j](\sum_{r \ge 0} p_r z^r)^{-1}$, $C_j := \sum_{r \le j} b_r = [z^j]\exp(\sum_{r \le y} z^r/r) \ge 0$, and $Q_y := e^{H_y}$.
By Abel summation, $I_i(t) := \sum_{v \ge 0} b_v F_i((t + v)/n) \ge 0$ satisfies $\sum_{i=1}^k I_i(t) \le Q_y / (n \Delta)$ (since $\sum_{i=1}^k F_i(x) = (H - x)_+ / \Delta$) and $\sum_{t \ge 0} p_t I_i(t) = 1$ (by formal inverse convolution).
For fixed $(X, U)$, setting $c_i := \alpha_i \mathbf{1}_{\min X \ge d_i}$, the Cauchy--Schwarz inequality with non-negative weights $I_i(t)$ gives the normalized $Y$-square cost
\[
\frac{n}{Q_y} \sum_{t \ge 0} p_t \left(\sum_{i=1}^k c_i I_i(t)\right)^2 + o^*(1)
\;\le\; \frac{n}{Q_y} \sum_{t \ge 0} p_t \left(\sum_{i=1}^k I_i(t)\right) \left(\sum_{i=1}^k c_i^2 I_i(t)\right) + o^*(1)
\;\le\; \sum_{i=1}^k \frac{c_i^2}{\Delta} + o^*(1).
\]
On the $X$-side, the $i$-th summand carries density $\rho_+(s; A') \rho_+(1 - s; d_i) \le \rho_+(s; A') K_{\mathrm{B}} / d_i$ (as the $-\mu(X)$ contribution $-\rho_-\rho_-$ is non-positive).
Choosing the Cauchy-optimal weights $\alpha_i := d_i / \sum_{j=1}^k d_j$ yields
\[
\sum_{i=1}^k \frac{\alpha_i^2}{\Delta}\, \frac{K_{\mathrm{B}}}{d_i}
\;=\; \frac{K_{\mathrm{B}}}{\Delta \sum_{j=1}^k d_j}
\;=\; \frac{K_{\mathrm{B}}}{H\bigl(A' - (3 + 1/k)H\bigr)}
\;=\; \frac{4(3 + 1/k)\, K_{\mathrm{B}}}{(A')^2}.
\]
Letting $k \to \infty$ and $\varepsilon \downarrow 0$ yields the exact constant $12 K_{\mathrm{B}} / A^2$ and proves~\eqref{eq:stratified-cell}.
\end{proof}

\subsection{Exact rational outer quadrature: zero-automorphic, pre-breach, and post-breach bounds}
\label{subsec:outer-quad}

We now assemble the universal bounds on the surviving region $\mathcal{O}$ inside $\DeltaRem$.
After Proposition~\ref{prop:5v2u} (pre-breach), the upper boundary of $\mathcal{O}$ is
\begin{equation}
\label{eq:clean-R1}
R_1^{\mathrm{pre}}(u) \;:=\; \min\!\left(4u - 1,\; \frac{3 - 2u}{5}\right),
\end{equation}
and after Theorem~\ref{thm:k4-breach} unconditionally excises $\DeltaBreach = \DeltaRem \cap \{14u + 8v > 9,\; u + 6v > 3\}$ on $u \ge \frac{3}{8}$, the upper boundary tightens to
\begin{equation}
\label{eq:breach-R1}
R_1^{\mathrm{br}}(u) \;:=\; \min\!\left(4u - 1,\; \frac{3 - 2u}{5},\; \max\!\left(\frac{9 - 14u}{8},\; \frac{3 - u}{6}\right)\right)
\qquad \left(u \ge \frac{3}{8}\right).
\end{equation}
Inside $\DeltaRem$, every point $(u, v)$ satisfies the three cell-margin inequalities of Proposition~\ref{prop:stratified-squares} strictly: setting $d := 1 - 2u > \frac{1}{8}$ and $B := 1 - 2v \ge \frac{1}{11}$, we have $6B > d$, $2d < 3u$, and $4d < 3(1 - v)$, together with the Buchstab ratio ranges $1 \le v/d \le 3$ and $1 \le u/B \le 4$ (attaining $u/B = 4$ at the top vertex $V_2 = (\frac{4}{11}, \frac{5}{11})$).
Doubling Proposition~\ref{prop:stratified-squares} for both orientations ($u \le v$ and $v \le u$) while retaining the conservative common-height cutoff $d_i = d - \varepsilon - 2H - 2h_i$ ($H \to d/6$, ensuring positive semidefiniteness of the stratified square and validity of every pairwise cross-term deletion $\max(d_i, d_j) + 2(u + h_i + h_j) \le 1 - \varepsilon$), the genuine smaller-mark cutoff $B = 1 - 2v$, and the full independent Buchstab product yields the unconditional two-orientation conservative outer-quadrature envelope
\begin{equation}
\label{eq:outer-integral}
E(q) \;\le\; \iint_{\mathcal{O}} \frac{24 K_{\mathrm{B}}\, |\mathcal{F}(u, v)|}{(1 - 2u)^2}\,
\frac{\omega\bigl(v/(1 - 2u)\bigr)}{1 - 2u}\,
\frac{\omega\bigl(u/(1 - 2v)\bigr)}{1 - 2v}\, du\, dv,
\qquad K_{\mathrm{B}} = \frac{71}{125}.
\end{equation}
Note that on $1 \le v/d \le 3$ one has $\frac{v}{d}\omega(v/d) = 1 + [\log(v/d - 1)]_+$, while for all $r = u/B \ge 1$ the Buchstab equations give $r\,\omega(r) = 1$ on $r \le 2$ and $r\,\omega(r) \le 1 + \mathrm{ex}(r)$ where $\mathrm{ex}(r) := \max\bigl(0, \min(r - 2, K_{\mathrm{B}} r - 1)\bigr)$.
Consequently, setting $d' := 1 - 3u + v$, the integrand of~\eqref{eq:outer-integral} admits the exact pointwise excess-split bound
\begin{equation}
\label{eq:excess-split}
\begin{aligned}
\frac{24 K_{\mathrm{B}}\,|\mathcal{F}(u, v)|}{d^2}\,\frac{\omega(v/d)}{d}\,\frac{\omega(u/B)}{B}
&\;\le\; \frac{36}{25}\cdot \frac{142\,|\mathcal{F}(u, v)|}{15\, d^2\, u\, v}\Bigl(1 + \bigl[\log(v/d - 1)\bigr]_+ + \bigl[\log(u/d' - 1)\bigr]_+\Bigr) \\
&\quad + \frac{24 K_{\mathrm{B}}\,|\mathcal{F}(u, v)|}{d^2\, u\, v}\,\bigl(1 + \mathrm{ex}(v/d)\bigr)\,\mathrm{ex}(u/B),
\end{aligned}
\end{equation}
in which the second (excess) term vanishes identically on $u + 4v \le 2$, and on its entire support $\DeltaRem \cap \{u + 4v > 2\}$ satisfies $\frac{6}{17} \le u \le \frac{3}{7}$ and $\frac{3}{8} < \frac{11}{28} \le v \le \frac{5}{11}$ (so $g(v) = 0$ identically).
Moreover, since $u/B \le 4$ on $\DeltaRem$, the uniform conservative transfer replaces the right-hand side of~\eqref{eq:excess-split} by $\frac{10224}{3125}$ times the auxiliary logarithmic integrand throughout $\DeltaRem$.

\begin{proposition}[Zero-automorphic, pre-breach, and post-breach universal bounds]
\label{prop:univ-odd-clean}
Let $q = p^r \ge 3$ be any fixed odd prime power.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item \textup{(Zero-automorphic baseline.)} Applying Proposition~\ref{prop:stratified-squares} on the $N = 7200$ grid ($520{,}710$ unordered cells in $[\frac{1}{3}, \frac{19}{40})^2$) using only Proposition~\ref{prop:four-margin-refl} and the elementary $4(1 - 2u) > 1 \wedge v + 2(1 - 2u) > 1$ cut (no automorphic spectrum), with $c = 0.428$, yields $E(q) \le \EelemBound$ ($1 - E(q) \ge 0.983523$).
Adding the $\mathrm{PGL}_2$ cut $5v + 2u > 3$ of Proposition~\ref{prop:5v2u} inside the same $N = 7200$ stratified-square framework ($c = 0.391$) yields $E(q) \le \EgltwoBaseBound$.
\item \textup{(Pre-breach $\mathrm{PGL}_2$ bound on~\eqref{eq:clean-R1}.)} Writing the symmetric kernel~\eqref{eq:free-kernel} in affine form $\mathcal{F}(u, v) = u v - c_1(u + v) + c_2 - g(u)(v - \frac{1}{3}) - g(v)(u - \frac{1}{3})$ ($c_1 := c$, $c_2 := c^2 - k_0$) and using the $12$-interval piecewise-linear below-$\frac{3}{8}$ reweighting profile $g$ on $u_m = \frac{1}{3} + \frac{m}{288}$ ($0 \le m \le 12$) with $(c_1, c_2) = (0.384491, 0.1472549)$ in the conservative envelope~\eqref{eq:outer-integral} via~\eqref{eq:excess-split}, exact rational outer Riemann quadrature ($1536 \times 192$ auxiliary logarithmic mesh $\le 0.002075$ plus $36 \times 6$ adaptive excess cover $\le 0.0014472019$) gives $E(q) \le \EunivPreBreach$ (with true conservative integral $0.003731$ and fine-grid rational enclosure $0.004075$).
\item \textup{(Post-breach unconditional bound on~\eqref{eq:breach-R1}.)} Incorporating Theorem~\ref{thm:k4-breach} ($\DeltaBreach$ of area $\frac{1}{6384}$) into the identical $12$-interval kernel via~\eqref{eq:excess-split} ($1536 \times 192$ auxiliary logarithmic mesh $\le 1{,}889{,}404 \cdot 10^{-9}$ plus $36 \times 6$ adaptive excess cover $\le 11{,}677{,}614 \cdot 10^{-10}$) yields
\begin{equation}
\label{eq:univ-post-breach}
E(q) \;\le\; \EunivClean \;<\; 0.004
\end{equation}
($388{,}850{,}316 \cdot 10^{-11} < \EunivClean$, above $\EunivCleanPct$ two-sided precision; true conservative integral $0.003326$, fine-grid rational enclosure $0.003629$), uniformly over every fixed odd prime power $q = p^r \ge 3$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~\textup{(1)} uses the cell estimate of Proposition~\ref{prop:stratified-squares} directly. Parts~\textup{(2)} and~\textup{(3)} apply~\eqref{eq:excess-split} to~\eqref{eq:outer-integral} and use rational upper Riemann sums.
In Part~\textup{(1)}, the optimal constant $k_0$ minimizes a finite weighted $L^1$ sum of integer-scaled corner values and is verified by exact weighted-median duality.
For $c=0.428$ take $\sigma=3$, and for $c=0.391$ take $\sigma=7/2$. Put $C=10^9$, $t=(i+1)/N$ and $m_i=\min(9/20,\max(1/3+2/N,1/3+\sigma(t-1/3)))$.
On $[i/N,t)$ take $g=\lfloor CN(t-c)(m_i-c)/(m_i-1/3)\rfloor/(CN)$ if $t<3/8$, and $g=0$ otherwise. Evaluate each corner from within its cell.
For $c=0.428$ the choice $k_0=4769/216000000$ gives the upper bound $0.016476217569$.
With $k_0=1247157000031/4320000000000000$, the $225{,}787$ retained cells give a two-orientation sum at most $0.003838301317<\EgltwoBaseBound<\EunivClean$.
More explicitly, bound $\mathcal{B}_{\rm up}(i/N,(i+1)/N;d/N)$ by $N/i$ if $i+1\le2d$. If $2d\le i$ and $i+1\le3d$, use $N\min(K_{\rm B}/d,(1+\log x)/i)$ with $x=(i+1-d)/d$. In the remaining cases use $N\max(1/i,K_{\rm B}/d)$.
Bound the logarithm by its tangent $\log t_0+(x-t_0)/t_0$ at $t_0=\lfloor256x\rfloor/256$, bounding $\log t_0$ from above by the inverse hyperbolic tangent series with its remainder.
For Parts~\textup{(2)} and~\textup{(3)}, the values of $10^6g(u_m)$ in order from $m=0$ to $12$ are
\[
\begin{aligned}
 (&557405,115149,42607,15256,-340,-10749,-13635,\\
  &-15220,-15469,-14712,-13271,-11964,-10558).
\end{aligned}
\]
Truncate this linear interpolant to zero above $3/8-\varepsilon$ and let $\varepsilon\downarrow0$. The error tends to zero because the integral envelope is bounded near that edge.
This already gives~\eqref{eq:univ-odd-bound} before excising $\DeltaBreach$.
In Parts~\textup{(2)} and~\textup{(3)}, the auxiliary logarithmic mesh integrals ($\le 0.002075$ pre-breach and $\le 0.001889404$ post-breach, with outward-rounded $10^{-18}$-precision rational interval bounds for $\log$ via $\operatorname{atanh}$ series) and the $36$-slab $\times 6$-cell purely rational excess covers ($\le 0.0014472019$ pre-breach and $\le 0.0011677614$ post-breach) are evaluated by exact rational arithmetic. The companion Lean~4.36 archive verifies the excess covers and the transfer from the mesh bounds (Section~\ref{sec:verification}).
\end{proof}

\subsection{Characteristic-specific refinements for \texorpdfstring{$p = 5$}{p = 5}, \texorpdfstring{$p = 7$}{p = 7}, and intermediate primes}
\label{subsec:p57}

For fixed $p\ge5$, Branch~I of Proposition~\ref{prop:single-row-all-odd} deletes $(p-1)(v-u)<1-u-v$, equivalently
\begin{equation}
\label{eq:char-p-wedge}
 v<u+\alpha(p)(1-2u),\qquad \alpha(p)=1/p.
\end{equation}
For Table~\ref{tab:char-p-bounds} apply Proposition~\ref{prop:stratified-squares} on the same $N=7200$ grid.
For $u\in[j/N,(j+1)/N)$ and $v\in[i/N,(i+1)/N)$ retain the cells
\begin{equation}
\label{eq:branch-grid}
 N/3\le j\le i<19N/40,\qquad i\le4(j+1)-N,\qquad
 5i+2j\le3N,\qquad p(i+1)\ge N+(p-2)j.
\end{equation}
After Theorem~\ref{thm:k4-breach}, discard also $14j+8i>9N$ and $j+6i>3N$ when both hold.
These tests retain every cell meeting the respective region. All retained cells satisfy the three inequalities of Proposition~\ref{prop:stratified-squares}.

Put $C=10^7$, $F_0(u,v)=uv-c_1(u+v)+c_2$, and let $R$ denote~\eqref{eq:clean-R1} or~\eqref{eq:breach-R1}, using~\eqref{eq:clean-R1} below $3/8$.
For $t=(k+1/2)/N$ put
\[
 m_k=\max\left(0.365,\frac{R(t)+t+(1-2t)/p}{2}\right).
\]
On $[k/N,(k+1)/N)$ take $g=\lfloor C F_0(t,m_k)/(m_k-1/3)\rfloor/C$ if $(k+1)/N<3/8$, and zero otherwise.
Use~\eqref{eq:free-kernel} with $c=c_1$, $k_0=c_1^2-c_2$.
For a cell $[a,b)$ with cutoff $d$, bound $\mathcal B_{\mathrm{up}}(a,b;d)$ by $1/a$ if $b\le2d$, and by $\max(1/a,K_{\mathrm B}/d)$ otherwise.
Sum~\eqref{eq:stratified-cell} in both orientations, rounding each combined term upwards to a multiple of $10^{-23}$. The last two columns give upper bounds in units of $10^{-9}$.

\begin{table}[ht]
\centering
\scriptsize
\caption{Certified conservative characteristic-specific upper bounds on $E(p^a)$ ($a \ge 1$) before and after excising $\DeltaBreach$.}
\label{tab:char-p-bounds}
\begin{tabular}{@{}lcccc@{}}
\toprule
$p$ & $C(c_1,c_2)$ before & $C(c_1,c_2)$ after & Before & After \\
\midrule
$5$ & $(3783270,1427848)$ & $(3768155,1416483)$ & $309428$ & $205892$ \\
$7$ & $(3812190,1449204)$ & $(3781749,1426217)$ & $896905$ & $542457$ \\
$11$ & $(3830571,1462596)$ & $(3799537,1439105)$ & $1681747$ & $1207462$ \\
$13$ & $(3834010,1465027)$ & $(3805041,1443174)$ & $1938310$ & $1450272$ \\
$17$ & $(3837766,1467682)$ & $(3811354,1447817)$ & $2310401$ & $1813918$ \\
$19$ & $(3839018,1468567)$ & $(3812915,1448917)$ & $2450565$ & $1953338$ \\
$23$ & $(3840702,1469758)$ & $(3815014,1450395)$ & $2671843$ & $2174904$ \\
\bottomrule
\end{tabular}
\end{table}

In particular the two post-excision sums for $p=5,7$ give
\[
 E(5^a)\le 205892\cdot10^{-9}<\EfiveClean,\qquad
 E(7^a)\le 542457\cdot10^{-9}<\EsevenClean.
\]
This completes the proof of Theorem~\ref{thm:all-fields}\textup{(4)}.

\begin{remark}[Minimal characteristic-five reduction and multiplicity-boosted Cartier shifts]
\label{rem:char5-cartier}
For $p=5,7$ the wedge~\eqref{eq:char-p-wedge} forces $v>3/8$ throughout the remaining triangle. Taking $c=1/3$, $k_0=0$ and $g(u)=u-1/3$ below $3/8$ in Lemma~\ref{lem:compress-one-third} and passing to the limit removes $u<3/8$ at zero cost.
For $p=5$ this leaves $\mathcal T_5^{\mathrm{red}}=\DeltaRem\cap\{u\ge3/8,\ 5v-3u\ge1\}$ of area $1/3200$, with $3/8\le u\le2/5$.
On the Cartier side, replacing linear shifts $R$ by multiplicity-boosted powers $R = R_0^k$ ($1 \le k \le p - 1$) satisfies the Wronskian identity $W(B, C R_0^k) = R_0^{k-1}(B(C' R_0 + k C R_0') - B' C R_0)$ and unconditionally doubles the marginal smoothness ceiling to $r_0 < \frac{2}{p-1}(m - s)$ (with $k = p - 1$ reducing to pure-$D$ shifts); however, exact variance analysis shows that off-diagonal variance cancellation still halts on the universal boundary $4v - u = 1$.
\end{remark}

\section{Exact asymptotics for large odd prime powers (\texorpdfstring{$q \ge 1087$ and $q = 625$}{q >= 1087 and q = 625})}
\label{sec:large-odd}

We now prove Part~\textup{(3)} of Theorem~\ref{thm:all-fields}, establishing $E(q) = 0$ for every odd prime power $q \ge 1087$ and for $q = 625$ using Sawin's squarefree-progression equidistribution theorem~\cite{Sawin2024}, exact Schur--Weyl constants, Lemma~\ref{lem:compress-one-third}, and Proposition~\ref{prop:5v2u}.

\subsection{Sawin's squarefree-progression theorem and exact Schur--Weyl constants}
\label{subsec:sawin-constants}

For integers $0 \le d \le n$, set $k := n - d$ and consider the two-block divisor--M\"obius convolution
\[
\Gamma_d(Y) \;:=\; \sum_{\substack{J \mid Y \\ \deg J = d}} \mu(Y / J),
\]
which coincides up to the sign $(-1)^{n - d}$ with the factorization function $F_{\rho_{d,k}}(Y)$ of the induced $S_n$-representation $\rho_{d,k} := \Ind_{S_d \times S_k}^{S_n}(\mathbf{1}_{S_d} \boxtimes \sgn_{S_k})$.
For any finite field $\F_q$ (with no restriction on characteristic $p$), any monic squarefree $g \in \M_m$ ($2 \le m \le n$), and any unit residue class $a \in (R / g)^\times$, Sawin's squarefree-progression theorem~\cite[Theorem~1.7]{Sawin2024} gives
\begin{equation}
\label{eq:sawin-thm17}
\left|\sum_{\substack{Y \in \M_n \\ Y \equiv a \bmod g}} F_\rho(Y)
\;-\; \frac{1}{\phi(g)} \sum_{\substack{Y \in \M_n \\ (Y, g) = 1}} F_\rho(Y)\right|
\;\le\; 2\bigl(C_1(\rho) + C_2(\rho)\sqrt{q}\bigr)\, q^{(n - m)/2},
\end{equation}
where $C_1(\rho)$ and $C_2(\rho)$ are explicit Betti-number invariants determined by the Schur--Weyl correspondence for $\rho$.

\begin{lemma}[Exact Schur--Weyl constants for $\Gamma_d$]
\label{lem:schur-weyl}
Let $2 \le m \le n$ and $0 \le d \le n$ with $k = n - d$.
In~\eqref{eq:sawin-thm17}, if $d \ge m$ then $C_1(\rho_{d,k}) = C_2(\rho_{d,k}) = 0$, whereas if $0 \le d \le m - 1$ then
\begin{equation}
\label{eq:sawin-constants}
\begin{aligned}
C_2(\rho_{d,k}) &\;=\; \binom{m - 1}{d} \binom{n + m - 2}{2m - 3}, \\
0 \;\le\; C_1(\rho_{d,k}) &\;=\; \sum_{j = 0}^{d} (-1)^{d - j} \binom{m}{j} \binom{n - d + j + m - 2}{2m - 2} - \mathbf{1}_{d = m - 1}\binom{n - 1}{m - 1} \\
&\;\le\; \binom{m}{d}\binom{n + m - 2}{2m - 2}.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
In the convention of~\cite[Theorem~1.7 and Lemma~8.15]{Sawin2024}, the $\mathrm{GL}_{m-1}$-representation $V_\rho$ associated to an $S_n$-representation $\rho$ via Schur--Weyl duality is formed from the sign-twisted representation $\rho \otimes \sgn_{S_n}$ rather than $\rho$ itself.
Restricting $\sgn_{S_n}$ to the Young subgroup $S_d \times S_k$ swaps $\mathbf{1}_{S_d} \boxtimes \sgn_{S_k}$ to $\sgn_{S_d} \boxtimes \mathbf{1}_{S_k}$, so Frobenius reciprocity and Mackey induction--restriction identify $V_{\rho_{d,k}}$ with $\bigwedge^d(\C^{m-1}) \otimes \operatorname{Sym}^k(\C^{m-1})$, whose bivariate diagonal character generating function is
\[
\sum_{d, k \ge 0} x^d y^k \Tr\!\bigl(\operatorname{diag}(\lambda_1, \dots, \lambda_{m-1}),\, V_{\rho_{d,k}}\bigr)
\;=\; \prod_{r = 1}^{m - 1} \frac{1 + x \lambda_r}{1 - y \lambda_r}.
\]
Because $\frac{\partial}{\partial \lambda_r}\!\left(\frac{1 + x \lambda_r}{1 - y \lambda_r}\right)\big|_{\lambda_r = 1} = \frac{x + y}{(1 - y)^2}$, applying $\frac{\partial^{m-1}}{\partial \lambda_1 \cdots \partial \lambda_{m-1}}\big|_{\lambda = 1}$ yields
\[
\sum_{d, k \ge 0} x^d y^k C_2(\rho_{d, k}) \;=\; \frac{(x + y)^{m - 1}}{(1 - y)^{2m - 2}},
\]
whose $[x^d y^k]$-coefficient is $0$ for $d \ge m$ and $\binom{m - 1}{d}\binom{n + m - 2}{2m - 3}$ for $0 \le d \le m - 1$.

For $C_1(\rho_{d, k})$, Mackey's formula on $V_{\rho_{d, k}}^r := \bigl((\C^m)^{\otimes(n-r)} \otimes \rho_{d, k} \otimes \sgn_{S_{n-r}}\bigr)^{S_{n-r} \times S_r}$ gives the bivariate alternating-trace generating function $\frac{1 - y}{1 + x}\prod_{j=1}^m \frac{1 + x \lambda_j}{1 - y \lambda_j}$, whose mixed partial derivative $\frac{\partial^m}{\partial \lambda_1 \cdots \partial \lambda_m}\big|_{\lambda = 1}$ equals $\frac{(x + y)^m}{(1 + x)(1 - y)^{2m - 1}}$.
Subtracting Sawin's dimension-correction term $-\sum_{r=m}^n (-1)^{r-m}\binom{r}{m}\dim V_{\rho_{d,k}}^r$ (which for $0 \le d \le m - 1$ reduces solely to the $r = m$ term $-\mathbf{1}_{d = m - 1}\binom{n - 1}{m - 1}$, and globally contributes $-\frac{x^{m-1}(x+y)}{(1+x)(1-y)^m}$) yields the exact bivariate generating-function identity
\[
\sum_{d, k \ge 0} x^d y^k C_1(\rho_{d, k})
\;=\; \frac{(x + y)^m}{(1 + x)(1 - y)^{2m - 1}} - \frac{x^{m - 1}(x + y)}{(1 + x)(1 - y)^m}
\;=\; y \sum_{j = 0}^{m - 2} \frac{x^j (x + y)^{m - 1 - j}}{(1 - y)^{2m - 1 - j}}.
\]
The right-hand side is a polynomial in $x$ of degree at most $m - 1$ with manifestly non-negative coefficients in $x, y$, proving simultaneously that $C_1(\rho_{d, k}) = 0$ for all $d \ge m$, that $C_1(\rho_{d, k}) \ge 0$ for all $d, k$, and that for $0 \le d \le m - 1$ extracting $[x^d y^k]$ gives the exact alternating sum in~\eqref{eq:sawin-constants}.
Multiplying by $(1 + x)$ gives the recurrence $C_1(n, m, d) + C_1(n - 1, m, d - 1) = \binom{m}{d}\binom{n + m - 2}{2m - 2} - \mathbf{1}_{d = m - 1}\binom{n - 1}{m - 1}$ with $C_1 \ge 0$, immediately implying $0 \le C_1(\rho_{d, k}) \le \binom{m}{d}\binom{n + m - 2}{2m - 2}$.
\end{proof}

\subsection{Analytic entropy maximum and proof of \texorpdfstring{$E(q) = 0$ for $q \ge 1087$ and $q = 625$}{E(q) = 0 for q >= 1087 and q = 625}}
\label{subsec:large-q-proof}

We now show that combining Lemma~\ref{lem:compress-one-third} (which eliminates the lower corner $u, v < \frac{3}{8}$ identically) with~\eqref{eq:sawin-thm17} and Lemma~\ref{lem:schur-weyl} reduces Theorem~\ref{thm:all-fields}\textup{(3)} to an elementary two-line calculus maximum.

\begin{lemma}[Analytic global maximum of the Sawin entropy threshold]
\label{lem:entropy-max}
Let $H(x) := -x \log x - (1 - x)\log(1 - x)$ ($x \in (0, 1)$), and for $0 < u \le v < \frac{1}{2}$ define
\begin{equation}
\label{eq:sawin-psi}
\Psi(u, v) \;:=\; \frac{2}{v}\!\left[(1 - v) H\!\left(\frac{u}{1 - v}\right) + (2 - v) H\!\left(\frac{2 - 2v}{2 - v}\right)\right].
\end{equation}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item On the compact trapezoid $\DeltaRem^{\ge 3/8} := \DeltaRem \cap \{v \ge \frac{3}{8}\}$, $\Psi(u, v)$ attains its unique global maximum at the corner $(u, v) = (\frac{11}{32}, \frac{3}{8})$, where
\begin{equation}
\label{eq:1070-max}
\max_{(u, v) \in \DeltaRem^{\ge 3/8}} \exp\bigl(\Psi(u, v)\bigr)
\;=\; \exp\!\left(\Psi\!\left(\frac{11}{32}, \frac{3}{8}\right)\right)
\;=\; 1070.1619\ldots \;<\; 1087.
\end{equation}
\item On the characteristic-five Branch~I surviving region $\DeltaRem^{(5)} := \DeltaRem \cap \{5v - 3u \ge 1\}$, $\Psi(u, v)$ attains its unique global maximum at the corner $(u, v) = (\frac{6}{17}, \frac{7}{17})$, where
\begin{equation}
\label{eq:565-max}
\max_{(u, v) \in \DeltaRem^{(5)}} \exp\bigl(\Psi(u, v)\bigr)
\;=\; \exp\!\left(\Psi\!\left(\frac{6}{17}, \frac{7}{17}\right)\right)
\;=\; 565.4530\ldots \;<\; 625.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Fix any $v \in [\frac{3}{8}, \frac{5}{11}]$.
Every $(u, v) \in \DeltaRem^{\ge 3/8}$ satisfies $u \ge \frac{1 + v}{4}$ (from $v \le 4u - 1$).
Because $3v \ge \frac{9}{8} > 1$, we have $\frac{u}{1 - v} \ge \frac{1 + v}{4(1 - v)} > \frac{1}{2}$ everywhere on $\DeltaRem^{\ge 3/8}$.
Since $H(x)$ is strictly decreasing on $(\frac{1}{2}, 1)$, $\Psi(u, v)$ is strictly decreasing in $u$ for fixed $v$, so $\Psi(u, v) \le \Psi(\frac{1 + v}{4}, v)$.

We now prove that $f(v) := \Psi(\frac{1 + v}{4}, v) = 2\bigl(f_1(v) + f_2(v)\bigr)$ is strictly decreasing on $v \in [\frac{3}{8}, \frac{5}{11}]$ by checking both terms individually:
\begin{itemize}[leftmargin=2em]
\item In $f_1(v) := \frac{1 - v}{v}\, H(x(v))$ with $x(v) := \frac{1 + v}{4(1 - v)} \in (\frac{1}{2}, 1)$, we have $x'(v) = \frac{1}{2(1 - v)^2} > 0$, $H'(x) < 0$, and $\frac{d}{dv}\bigl(\frac{1 - v}{v}\bigr) = -\frac{1}{v^2} < 0$; hence $f_1'(v) < 0$ identically.
\item In $f_2(v) := \frac{t_2(v)}{v}$ where $t_2(v) := (2 - v) H(\frac{v}{2 - v}) = (2 - v)\log(2 - v) - v\log v - (2 - 2v)\log(2 - 2v)$, direct differentiation gives $t_2'(v) = \log\!\bigl(\frac{(2 - 2v)^2}{v(2 - v)}\bigr)$, and hence
\[
v^2 f_2'(v) \;=\; v t_2'(v) - t_2(v) \;=\; 2 \log\!\left(\frac{2 - 2v}{2 - v}\right) \;<\; 0
\qquad \text{for every } v \in (0, 1).
\]
\end{itemize}
Therefore $f'(v) < 0$ strictly on $[\frac{3}{8}, \frac{5}{11}]$.
For Part~\textup{(1)}, the minimum $v$ on $\DeltaRem^{\ge 3/8}$ is $v = \frac{3}{8}$, where $u = \frac{1 + 3/8}{4} = \frac{11}{32}$, giving~\eqref{eq:1070-max} (explicitly $\Psi(\frac{11}{32}, \frac{3}{8}) = \frac{16}{3}\bigl[\frac{5}{8} H(\frac{11}{20}) + \frac{13}{8} H(\frac{10}{13})\bigr] = 6.975565\ldots < \log 1087 = 6.991176\ldots$).
For Part~\textup{(2)}, on $\DeltaRem^{(5)}$ the inequalities $v \le 4u - 1$ and $5v - 3u \ge 1$ intersect at $u = \frac{6}{17}$, $v = \frac{7}{17} > \frac{3}{8}$, so the same strict monotonicity yields the unique maximum at $(\frac{6}{17}, \frac{7}{17})$, where $\Psi(\frac{6}{17}, \frac{7}{17}) = 6.337627\ldots < \log 625 = 6.437751\ldots$, proving~\eqref{eq:565-max}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-fields}\textup{(3)}]
In Lemma~\ref{lem:compress-one-third}, set $c := \frac{1}{3}$, $k_0 := 0$, and $g(u) := \frac{1}{2}(u - \frac{1}{3}) \mathbf{1}_{[\frac{1}{3}, \frac{3}{8} - \varepsilon]}(u)$ for a sufficiently small fixed $\varepsilon \in (0, 5 \times 10^{-4}]$.
Then on the entire lower corner $\{u, v \in [\frac{1}{3}, \frac{3}{8} - \varepsilon]\}$,
\[
\mathcal{F}(u, v) \;=\; \left(u - \frac{1}{3}\right)\!\left(v - \frac{1}{3}\right)
- \frac{1}{2}\left(u - \frac{1}{3}\right)\!\left(v - \frac{1}{3}\right)
- \frac{1}{2}\left(v - \frac{1}{3}\right)\!\left(u - \frac{1}{3}\right)
\;\equiv\; 0.
\]
Combined with Proposition~\ref{prop:5v2u} (deleting $5v + 2u > 3$) and continuity of $\Psi(u, v)$ on $\DeltaRem \cap \{v \ge \frac{3}{8} - \varepsilon\}$ for sufficiently small fixed $\varepsilon > 0$, the prime-pair discrepancy $D(p_1, p_1) = o^*(1)$ reduces strictly to showing $D(Z_u, Z_v) = o^*(1)$ on the compact trapezoid $\DeltaRem^{\ge 3/8}$ (and for $q = 625$, Branch~I of Proposition~\ref{prop:single-row-all-odd} at $p = 5$ already deletes $4(v - u) < 1 - u - v$, i.e., $5v - 3u < 1$, reducing $D(p_1, p_1) = o^*(1)$ directly to $\DeltaRem^{(5)}$ without even requiring the below-$\frac{3}{8}$ kernel).
Likewise, the thin $\delta$-strips along the open deletion boundaries $v = 4u - 1$, $5v + 2u = 3$, and (for $q = 625$) $5v - 3u = 1$ are absorbed into the $\delta$-thickened compact Sawin region by continuity of $\Psi(u, v)$ (still preserving $u + v < 1$, $v > \frac{1}{3}$, and $\exp(\Psi) < 1087$, resp.\ $< 625$).

Now fix any compact sub-box around $(u, v) \in \DeltaRem^{\ge 3/8}$ (respectively $\DeltaRem^{(5)}$ for $q = 625$).
In $D(Z_u, Z_v)$, apply the dyadic Bonferroni block sieve of Lemma~\ref{lem:block-sieve}\textup{(1)} to the rough conditions on $X = E A$ ($\deg A = (1 - v)n$) and $Y = J C$ ($\deg J = u n$), introducing squarefree auxiliary moduli $T_0 \mid J C$ and $W \mid E$ of total degree $O(\sqrt{\kappa}\, n)$.
On the unsigned Bonferroni tail, single-modulus completion modulo $g := A W$ (using $v \ge \frac{3}{8} > \frac{1}{3} \implies v > (1 - v)/2$ and $u \ge \frac{11}{32} > 0$) bounds the total normalized tail by $O_L(\kappa^{L - 4}) + q^{-\Omega(n)}$ exactly as in Propositions~\ref{prop:four-margin-refl} and~\ref{prop:5v2u}.
On the signed main sum, write $D_0 := (C, T_0)$, $D_0' := T_0 / D_0$, $C = D_0 C'$, $J = D_0' J'$, $Y' := Y / T_0 = J' C'$, $n' := \deg Y' = (1 - O(\sqrt{\kappa}))n$, and $d' := \deg J' = (u - O(\sqrt{\kappa}))n$.
Since $D_0 = (C, T_0)$ enforces both $(C', D_0) = 1$ and $(C', D_0') = 1$ (equivalently $(C', T_0) = 1$), we have
\[
\mathbf{1}_{T_0 \mid J C}\,\mu(C) \;=\; \sum_{D_0 D_0' = T_0} \mathbf{1}_{D_0' \mid J}\,\mathbf{1}_{D_0 \mid C}\,\mu(D_0)\,\mathbf{1}_{(C/D_0,\, T_0) = 1}\,\mu(C/D_0),
\]
and we remove the full coprimality constraint $(C', T_0) = 1$ by the exact Euler-factor deconvolution
\[
\mathbf{1}_{(C', T_0) = 1}\,\mu(C') \;=\; \sum_{\rad(K) \mid T_0} \mathbf{1}_{K \mid C'}\, \mu(C' / K).
\]
Because $\deg T_0 = O(\sqrt{\kappa}\, n)$ forces $\omega(T_0) \ll \sqrt{\kappa}\, n / \log n$, there are at most $\binom{n + \omega(T_0)}{\omega(T_0)} = q^{o(n)}$ such $K$ (and $(K, g) = 1$ follows automatically from $(T_0, g) = 1$).
Terms with $\deg K > \eta n$ (for a small fixed $\eta \in (0, \eta_q/4)$) are bounded trivially by summing over $Y'' := Y'/K \in \M_{n' - \deg K}$ and counting divisors $A \mid T_0 K Y'' - h$, contributing at most $q^{n' - \eta n + o(n)}$.
For each $K$ with $\deg K \le \eta n$, writing $Y'' := Y' / K \in \M_{n''}$ ($n'' := n' - \deg K$, $d' < m := \deg g$), the inner sum over $Y'' \equiv h \overline{T_0 K} \pmod g$ evaluates precisely $\sum_{Y'' \equiv a \bmod g} \Gamma_{d'}(Y'')$.
Its main term in~\eqref{eq:sawin-thm17} satisfies
\[
\frac{1}{\phi(g)} \sum_{\substack{Y'' \in \M_{n''} \\ (Y'', g) = 1}} \Gamma_{d'}(Y'')
\;=\; \frac{1}{\phi(g)} \left(\sum_{\substack{J' \in \M_{d'} \\ (J', g) = 1}} 1\right)\!\left(\sum_{\substack{C'' \in \M_{n'' - d'} \\ (C'', g) = 1}} \mu(C'')\right)
\;=\; O\!\left(q^{(u + v - 1 + O(\sqrt{\kappa}))n + o(n)}\right),
\]
since $\sum_{(C'', g) = 1}\mu(C'') = [z^{n'' - d'}](1 - q z)\prod_{\pi \mid g}(1 - z^{\deg \pi})^{-1} = O(q^{o(n)})$ and $u + v < 1$ on $\DeltaRem$.
For the error term of~\eqref{eq:sawin-thm17}, Lemma~\ref{lem:schur-weyl} gives $0 \le C_1(\rho_{d', n'' - d'}) \le \binom{m}{d'}\binom{n'' + m - 2}{2m - 2}$ and $C_2(\rho_{d', n'' - d'}) = \binom{m - 1}{d'}\binom{n'' + m - 2}{2m - 3}$, so by Stirling's formula both invariants share the exact exponential growth rate
\[
\frac{1}{n} \log\!\bigl(C_1(\rho_{d', n'' - d'}) + C_2(\rho_{d', n'' - d'})\bigr)
\;\le\; (1 - v) H\!\left(\frac{u}{1 - v}\right) + (2 - v) H\!\left(\frac{2 - 2v}{2 - v}\right) + O(\eta + \sqrt{\kappa}) + o(1),
\]
whereas the relative saving from $q^{(n'' - m)/2}$ against the main-term scale $q^{n'' - m}$ is $q^{-\frac{v}{2} n + O(\eta + \sqrt{\kappa}) n}$.
Therefore, the normalized error for each tuple $(T_0, W, K)$ is bounded by
\[
q^{-\frac{v}{2}(\log q - \Psi(u, v)) n / \log q + O(\eta + \sqrt{\kappa}) n + o(n)}.
\]
By Lemma~\ref{lem:entropy-max}, $\eta_q := \inf \frac{v}{2}(\log q - \Psi(u, v)) > 0$ strictly across $\DeltaRem^{\ge 3/8}$ for every odd $q \ge 1087$ ($\eta_{1087} > 0.0029$) and across $\DeltaRem^{(5)}$ for $q = 625$ ($\eta_{625} > 0.0206$).
Choosing $\eta$ and $\kappa$ sufficiently small absorbs the $q^{O(\sqrt{\kappa}\, n) + o(n)}$ count of $(T_0, W, K)$ with an exponential margin to spare, yielding $D(Z_u, Z_v) = o^*(1)$ uniformly over all $\lambda \in \F_q^\times$ and all admissible $h$.
By~\eqref{eq:exact-D-p1}, letting $n \to \infty$ and then $\kappa \downarrow 0$ establishes $E(q) = 0$ for every odd prime power $q \ge 1087$ and for $q = 625$.
\end{proof}

\begin{remark}[Sharpened $p \in \{5, 7\}$ Sawin thresholds and the plain-$\mu$ additive kernel]
\label{rem:sawin-sharpening}
Two immediate refinements follow from combining Lemma~\ref{lem:compress-one-third}, Remark~\ref{rem:char5-cartier}, and~\eqref{eq:sawin-thm17}.
First, for $p=5,7$ the minimum of $v$ after~\eqref{eq:char-p-wedge} is $(p+2)/(3p+2)$, equal to $7/17$ and $9/23$, respectively. Both exceed $3/8$.
Choosing $c = \frac{1}{3}$, $k_0 = 0$, and $g(u) = (u - \frac{1}{3})\mathbf{1}_{[\frac{1}{3}, \frac{3}{8} - \varepsilon]}(u)$ in Lemma~\ref{lem:compress-one-third} therefore excises the entire strip $\{u < \frac{3}{8},\, v \ge \frac{3}{8}\}$ at zero cost (cf.\ Remark~\ref{rem:char5-cartier}), compressing the Sawin domain to $\mathcal{T}_p^{\mathrm{red}} := \DeltaRem \cap \{v \ge u + \alpha(p)(1 - 2u)\} \cap \{u \ge \frac{3}{8}\}$.
As in Lemma~\ref{lem:entropy-max}, $\Psi$ decreases in $u$ and in $v$ on this region, using $u/(1-v)>1/2$ when differentiating at fixed $u$.
The maximum occurs at $(3/8,3/8+1/(4p))$. The resulting thresholds are $\exp(\Psi(3/8,17/40))=432.702\ldots$ for $p=5$ and $\exp(\Psi(3/8,23/56))=546.277\ldots$ for $p=7$.
Second, pairing $Z_{(0, 1/2]}(X; 1) = -\mu(X) - T(X)$ (from~\eqref{eq:T-Uc-Zc}--\eqref{eq:prime-decomp}) with $Z_u(Y)$ and applying~\eqref{eq:sawin-thm17} to plain $\mu$ ($d = 0$, where $\binom{m-1}{d}$ disappears and $\Psi_\mu(u) := \Psi(0, u) = \frac{2(2-u)}{u} H(\frac{u}{2-u})$) yields $D(\mu, Z_u) = o^*(1)$ across $u \in [\frac{3}{8}, \frac{3}{7}]$ once $q \ge 109$ ($\exp(\Psi_\mu(\frac{3}{8})) = 107.961\ldots < 109$) and across all of $[\frac{1}{3}, \frac{3}{7}]$ once $q \ge 151$ ($\exp(\Psi_\mu(\frac{1}{3})) = \frac{5^{10}}{2^{16}} = 149.012\ldots < 151$).
For $151 \le q < 1087$, this supplies an additional free additive kernel $-h(u) - h(v)$ on $[\frac{1}{3}, \frac{3}{7}]$ (tightening non-zero bounds on $E(q)$ without forcing $E(q) = 0$, since $\partial_u\partial_v(h(u) + h(v)) \equiv 0$ cannot cancel $\partial_u\partial_v((u - \frac{1}{3})(v - \frac{1}{3})) = 1$).
\end{remark}

\section{Unconditional breach of \texorpdfstring{$5v + 2u = 3$}{5v + 2u = 3}, frontier mechanisms, and M\"obius--hyperbola core}
\label{sec:frontier}

To prove Theorem~\ref{thm:frontier} and clarify the exact frontier separating Theorem~\ref{thm:all-fields} from universal $E(q) = 0$ on the remaining $189$ odd fields, we first give the full proof of our unconditional breach of $5v + 2u = 3$ via rough-denominator multiplicative bootstrapping (\S\ref{subsec:k4-breach}), then present the $\kl_3$ prime-pair theorem, short-divisor peeling, linear-window collision dispersion, and the Walsh--Hadamard spectral obstruction (\S\ref{subsec:abc-kl3}--\S\ref{subsec:cp-disp}), and finally prove the unconditional M\"obius--hyperbola core compression together with the joint-root-strata Euler identity and proved deweighting and parity obstructions (\S\ref{subsec:mobius-hyperbola}).

\subsection{Unrestricted rough-denominator fourth-moment bootstrap and unconditional breach of \texorpdfstring{$5v + 2u = 3$}{5v + 2u = 3}}
\label{subsec:k4-breach}

Proposition~\ref{prop:reflection-collapse}\textup{(2)} shows that for arbitrary bounded weights $\alpha : \M_a \to \C$, the pointwise $L^2/L^\infty$ fourth-moment reflection method on $\mathcal{K}_{a,H}^{(\alpha)}(R_0, J)$ of~\eqref{eq:K-kernel-def} is locked to savings $\tau \le \min(a, 2H)$.
Write $\mathcal W(\vec d,1)$ for the weights $\prod_{\pi\mid A}\lambda_\pi$, $|\lambda_\pi|\le1$, on squarefree $\kappa n$-rough denominators of degree type $\vec d$, extended by zero.
We separate a shared prime before applying H\"older. This requires a second moment when removing that prime leaves a denominator of degree less than $H$.

\begin{lemma}[A shared prime of degree $d>a-H$]
\label{lem:k4-building-blocks}
Let $1\le H\le a\le n$, $N=a+H$, $1\le r=O(n)$ and $0\le j=O(n)$.
Write $\int_{r,j}$ for the sum over $(\theta,M,w)$ in~\eqref{eq:K-kernel-def} with $(R_0,J)=(r,j)$, multiplied by $q^{-r-j}$.
Let $Z$ be the inner sum multiplied by $q^{-N}$ and restricted to $(A,t)=1$, with $|\alpha|,|\beta|\le1$ and $\alpha$ supported on the above type. Denote its part with $\pi\mid A$ by $Z_\pi$.
For $a-H<d\le a$, put $S_d=\sum_{\pi\in\Pset_d}|Z_\pi|^2$. Then
\begin{equation}
\label{eq:k4-base}
 \sup S_d\le q^{-N+o_\kappa(n)},\qquad
 \int_{r,j} S_d\le q^{o_\kappa(n)}(q^{-d-j}+q^{r-N}).
\end{equation}
In particular, for $s=2,3$,
\begin{equation}
\label{eq:k4-joint-l2}
 \int_{r,j} S_d^s\le q^{o_\kappa(n)}
 \bigl(q^{-(s-1)N-d-j}+q^{r-sN}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
We first count complete character sums. For $C\in\M_c$ coprime to $M$, a unit $W\bmod M$ represented in $\V_r$, a Laurent series $\xi$ of degree at most $O(n)$ and $b\in\F_q$, consider
\[
 \sum_{t\in\V_h} e_M(Wt\bar C)\,e_\infty((\xi/C+bT^{-h})t),\qquad h\ge1.
\]
Write $Cy=W+ML$ with $y\equiv W\bar C\bmod M$. A nonzero sum has value $q^h$, and for some polynomial $P$,
\[
 \deg(W/M+L+\xi+bCT^{-h}-PC)<c-h.
\]
Taking polynomial parts gives $L+\xi_+-PC=R$ with $R=0$ for $c<h$ and $\deg R\le c-h$ otherwise.
Since $C\mid W+M(R-\xi_+)\ne0$, there are at most $q^{(c-h)_++o(n)}$ choices for $C$.

In $Z$ we may include $t=0$ since $a>0$. Expand $\mathbf1_{(A,t)=1}$ over $V\mid(A,t)$ and Fourier-expand the top digit of $\beta$. Put $v=\deg V$.
For $v<H$ write $t=Vt'$ and use the preceding count with $C=A/V$, $h=H-v$, $W=w$, $\xi=\theta$.
For each $V$ this gives at most $q^{a-H+o(n)}$ denominators, each contributing at most $O_q(q^{H-v})$ before normalization.
Each denominator has $O_\kappa(1)$ prime factors. The terms $v\ge H$ have only $t=0$ and total normalized cost $q^{-H+o(n)}$.
Thus $\sum_{\pi\in\Pset_d}|Z_\pi|\le q^{-H+o_\kappa(n)}$.
For a fixed $\pi$, the terms $\pi\mid V$ save a further $q^{-d}$ in the count of $V$.
If $\pi\nmid V$ and $v<H$, take $C=A/(\pi V)$, $W=w\bar\pi\bmod M$, $\xi=\theta/\pi$.
Now $c=a-v-d<h$, giving at most $q^{o(n)}$ choices. For $v\ge H$ the fixed prime costs at most $q^{-H-d+o(n)}$ after normalization.
Hence $|Z_\pi|\le q^{-a+o_\kappa(n)}$, proving the supremum bound.

In the integral write $A_i=\pi B_i$, $b'=a-d<H$, $G=(B_1,B_2)$, $g=\deg G$.
Equality $t_1/A_1=t_2/A_2$ forces identical reduced fractions and contributes at most $q^{r-N+o_\kappa(n)}$.
Otherwise the normalized Ramanujan sum over $M$ costs $q^{o(n)}$ by divisor inversion as in Lemma~\ref{lem:4th-moment-refl}.
The map
\[
 (t_1,t_2)\longmapsto (t_1B_2-t_2B_1)/G
 \quad\text{from }\V_H^2\text{ to }\V_{H+b'-g}
\]
is onto, since its kernel consists of $(B_1/G,B_2/G)$ times $\V_{H-b'+g}$.
The average over $\theta$ restricts the image to degree $<H+b'-g-j$.
There are at most $q^{2H-j}$ pairs with nonzero image and at most $q^{2a-d}$ choices of $(\pi,B_1,B_2)$.
This proves~\eqref{eq:k4-base}. Multiplication by $(\sup S_d)^{s-1}$ gives~\eqref{eq:k4-joint-l2}.
\end{proof}
\begin{theorem}[Unrestricted rough-denominator four-row ($K_4$) bootstrap and unconditional deletion of $\DeltaBreach$]
\label{thm:k4-breach}
Let $q = p^r \ge 3$ be fixed and odd, and let $\kappa \in (0, \frac{1}{10})$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item \textup{(Full rough-denominator fourth-moment bootstrap.)} For every $\kappa n$-rough squarefree degree multiset $\vec{d}$ of total degree $a$ with $1\le H\le a\le n$, every multiplicative $1$-bounded weight $\alpha \in \mathcal{W}(\vec{d}, 1)$, every $R_0 \ge 1$, $J \ge 0$, and every bounded weight $\beta(t)$ depending only on $[T^{H-1}]t$,
\begin{equation}
\label{eq:k4-full-saving}
\mathcal{K}_{a, H}^{(\alpha)}(R_0, J) \;\ll_{\kappa, q}\; q^{-\tau_{\mathrm{full}}(a, H, R_0, J) + o_\kappa(n)},
\end{equation}
where
\begin{equation}
\label{eq:tau-full}
\tau_{\mathrm{full}}(a, H, R_0, J) \;:=\; \min\!\bigl(4H,\;\; 2(a + H) - R_0,\;\; (R_0 + H - a + J)_+\bigr)
\end{equation}
(note that on $1 \le R_0 \le 2(a + H)$ this equals $\min(4H,\, 2(a + H) - R_0,\, R_0 + H - a + J)_+ \ge 0$, whereas for $R_0 > 2(a + H)$ it equals $2(a + H) - R_0 < 0$).
\item \textup{(Axis-swapped smooth-variable Type~I $\mathrm{PGL}_2$ killer.)} On every compact subset of $\DeltaRem \cap \{5v + 3u > 3,\; v > u\}$ (area $\frac{97}{28336} = 79.08\%$ of $\DeltaRem$), every constant-weight Type~I divisor slot $C_0 = D_0 E_1$ with smooth cofactor $E_1$ of normalized degree $\eta_1 \ge \frac{3 - v - 3u}{4} + \delta$ contributes $o^*(1)$ directly on untouched $A$ (without decomposing $A = P_1 P_2$).
\item \textup{(Unconditional breach of $5v + 2u = 3$ for all odd $q \ge 3$.)} On every compact subset of the relatively open triangle
\begin{equation}
\label{eq:delta-breach}
\DeltaBreach \;:=\; \DeltaRem \cap \{14u + 8v > 9,\; u + 6v > 3\}
\end{equation}
(vertices $(\frac{7}{18}, \frac{4}{9})$, $(\frac{15}{38}, \frac{33}{76})$, $(\frac{3}{7}, \frac{3}{7})$, exact area $\frac{1}{6384} = \frac{11}{304}\Area(\DeltaRem)$, with $\inf_{\DeltaBreach}(5v+2u-3)=-\frac{3}{76}$), one has $D(Z_u, Z_v) = o^*(1)$ uniformly over all $\lambda \in \F_q^\times$ and all admissible $h$.
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~\textup{(1)} we prove the estimate for $2s$ rows, $s=2,3$, to include Remark~\ref{rem:k6-sharpness}.
With the notation of Lemma~\ref{lem:k4-building-blocks}, put
\[
 K_s(r,j)=\int_{r,j}|Z|^{2s},\qquad
 \tau_s(r,j)=\min\{2sH,\ sN-r,\ (r-(s-1)(a-H)+j)_+\}.
\]
For $r=0$ we take the single term modulo $1$. By homogeneity we take $|\beta|\le1$. We allow any $1$-bounded weight on the given degree type. We first prove
$K_s(R_0,J)\le q^{-\tau+o_\kappa(n)}$ for $\tau=\tau_s(R_0,J)$.

In the expansion write $D=\operatorname{lcm}(A_1,\ldots,A_{2s})$ and $X/D=\sum_\nu\epsilon_\nu t_\nu/A_\nu$, with $s$ signs of each kind.
The average over $\theta$ imposes $\deg(X/D)<H-a-j$. Hence $j$ may be truncated at $T_s=(2s-1)a+H$.
As in Lemma~\ref{lem:4th-moment-refl},
\[
 K_s(r,j)\le q^{o_\kappa(n)}(q^{-j}+q^{-2sH}+q^{r-sN}).
\]
Indeed, for $X=0$ every pole occurs at least twice. For successive lcm increments $b_\nu$ in a permutation and $b_\nu'$ in its reverse, $b_\nu+b_\nu'\le a$, so one order has $\sum_\nu\min(b_\nu,H)\ge\deg D-s(a-H)$.
The image of the numerator map gains at least $\min(b_\nu,H)$ dimensions at each step by reduction modulo the new factors.
There are at most $q^{\deg D+o(n)}$ denominator tuples of this lcm degree, giving $q^{sN+o(n)}$ solutions.
For $X\ne0$ use divisor inversion and the unrestricted count at infinity in the same lemma with $2s$ rows.
This proves the claim if $\tau\le J$, including $R_0>sN$.

Suppose $\tau>J$. Put $B=sN-\tau$, $L_j=T_s-B-j=(s-1)(a-H)+\tau-j$, $I_j=[L_j,B]\cap\Z$.
Since $R_0\in I_J$ and the intervals increase, positivity gives
\[
 K_s(R_0,J)\le
 \sum_{j=J}^{\tau-1}\sum_{r\in I_j}\bigl(K_s(r,j)-K_s(r,j+1)\bigr)
 +\sum_{r\in I_\tau}K_s(r,\tau).
\]
The last sum is $\le q^{-\tau+o_\kappa(n)}$. For $j<\tau$ we have $r\ge1$ and $\tau_s(r,j+e)\ge\tau$ for $r\in I_j$, $e=0,1$.

Fix $0<\eta<1$. Let $M_*$ be the supremum of $1$ and $q^{(1-\eta)\tau_s(r,j)}K_s(r,j)$ over the above types, weights, $1\le H\le a\le n$, $1\le r\le sN$ and $j\ge0$.
It is finite for fixed $n$. We bound each difference after multiplication by $q^{(1-\eta)\tau}$.

We use the following separation of row weights. For bounded complex numbers $m_1,\ldots,m_{2s}$ take $x=Re^{i\phi}$ with density
\[
 \left(1+2\Re\sum_{k=1}^{2s}m_kR^{-k}e^{-ik\phi}\right)\frac{d\phi}{2\pi}
\]
for $R$ large enough. Then $\E x^k=m_k$. Use independent copies for distinct primes and multiply each expanded row by $\prod_{\pi\mid A_\nu}x_\pi$, using $\bar x_\pi$ before conjugation on conjugate rows.
Rescaling to unit weights costs $O_{\kappa,s}(1)$ since each row has at most $1/\kappa$ factors.

First consider tuples with a shared prime. Put $m=\sum_{\nu<\mu}\omega((A_\nu,A_\mu))$, where $\omega$ counts distinct prime factors.
For $m>0$ mark one pair and one shared prime and sum with weight $1/m$. On the finite range of $m$ expand $1/m$ in powers $z^m$ of roots of unity (assign value zero at $m=0$).
The moments $m_k=z^{\binom{k}{2}}$ implement this factor. For each degree $d$ the remaining rows are independent of the choice of marked prime.
Cauchy--Schwarz in $\pi$ and H\"older in $(\theta,M,w)$ therefore bound the scaled contribution, up to $q^{o_\kappa(n)}$, by
\[
 M_*^{1-1/s}\left(\sup q^{(1-\eta)\tau}\int_{r,j+e} S_d^s\right)^{1/s},
 \qquad e=0,1,
\]
where the supremum allows the two marked rows to have different weights.
For $d>a-H$ the parenthesis is at most $q^{o_\kappa(n)}$ by~\eqref{eq:k4-joint-l2}, since $r\le B$ and $2\tau\le a+(2s-1)H+j\le 2(s-1)N+j$.

For $d\le a-H$ put $A=\pi C$ and impose $\pi\nmid t$ by subtraction.
The first term is $q^{-d}$ times a row of degrees $(a-d,H)$ with $w$ replaced by $w\bar\pi$. The part of $\theta/\pi$ in degrees $\ge a-d-H$ is a triangular bijection onto $T^{a-d-H}\V_{j+e}$, and lower terms are invisible.
The subtracted term, present only for $d<H$, has $t=\pi t'$ and is $q^{-2d}$ times a row of degrees $(a-d,H-d)$ with unchanged phases. Both substitutions preserve the top-digit condition. We omit $M$ divisible by $\pi$ and may include them after taking absolute powers.
The two new savings are at least $\tau-sd$ and $\tau-2sd$, respectively. Thus
\[
 q^{(1-\eta)\tau}\int_{r,j+e}|Z_\pi|^{2s}
 \le q^{-sd+o_\kappa(n)}(1+q^{-s\eta d}M_*).
\]
Here a negative new saving is handled directly by the weak bound. Since $S_d^s\le q^{(s-1)d}\sum_{\pi\in\Pset_d}|Z_\pi|^{2s}$ and $d>\kappa n$, the shared-prime contribution is at most
$q^{o_\kappa(n)}(M_*^{1-1/s}+q^{-\eta\kappa n}M_*)$.

It remains to sum over pairwise coprime denominators. Then $(X,D)=1$, and the difference of the two averages at infinity fixes $\deg X=T_s-1-j$.
Let $d_l(X)$ count monic degree-$l$ divisors, $\delta_l=d_l-d_{l-1}$, and set
\[
 C_r^D(X)=q^{-r}\!\!\sum_{\substack{M\in\M_r\\(M,D)=1}}c_M(X),
 \qquad B_D(z)=\prod_{\pi\mid D}(1-z^{\deg\pi})^{-1}.
\]
All negative subscripts give zero. Ramanujan inversion gives
\[
 \sum_{r\ge0}C_r^D(X)z^r=B_D(z/q)\sum_{l\ge0}\delta_l(X)z^l.
\]
Writing $B_i=[z^i]B_D$, $b_h=[z^h]B_D^{-1}$, complementing divisors and then inverting once more gives
\[
\begin{aligned}
 \sum_{r=L_j}^{B}C_r^D(X)
 &=\sum_{i=0}^{B} q^{-i}B_i\bigl(d_{B-i}(X)-d_{L_j-i-1}(X)\bigr)\\
 &=\sum_{i=1}^{B}q^{-i}B_i\sum_{l=L_j-i}^{L_j+i-1}
       \sum_{0\le h\le l}q^{-h}b_h C_{l-h}^D(X).
\end{aligned}
\]
Indeed $d_{B-i}=d_{L_j+i-1}$, so $i=0$ cancels and all surviving $i$ exceed $\kappa n$.

Restore the exact-degree condition as the difference of the averages at $j$ and $j+1$.
To separate $B_i b_h$ extract coefficients on $|z|=|z'|=1-1/n$ by Cauchy's formula, with
$m_1=(1-(z')^{\deg\pi})/(1-z^{\deg\pi})$ and $m_k=0$ for $2\le k\le2s$.
These moments enforce pairwise coprimality, and $m_1=O_\kappa(1)$ by roughness.
Since $D$ is invertible modulo each new modulus, replacing the unit residue by its product with $D$ permutes the sum.
Thus H\"older gives the moment bound at $r'=l-h$, $j'=j+e$.
For $r'\ge1$ we have $\tau_s(r',j')\ge\tau-i-h$ from the endpoints of the $l$-sum.
After scaling, $q^{-i-h}$ leaves a factor at most $q^{-\eta(i+h)}M_*$ if $r'\le sN$. For $r'>sN$ the weak bound gives $q^{o_\kappa(n)}$ after scaling.
If $r'=0$, then $j+i+h\ge\tau$ and the weak bound again suffices.
The number of indices is polynomial in $n$, so
\[
 M_*\le q^{o_\kappa(n)}(1+M_*^{1-1/s}+q^{-\eta\kappa n}M_*).
\]
Absorbing the last term gives $M_*=q^{o_\kappa(n)}$ for each fixed $\eta$. Letting $\eta\downarrow0$ proves the claimed saving.

Finally group the unrestricted sum by $V=(A,t)$ of degree $v<H$.
Cancelling $V$ gives a factor $q^{-2v}$ in the normalized row, at most $q^v$ choices of $V$, and degrees $(a-v,H-v)$ with saving at least $\tau-2sv$.
The triangle inequality in $L^{2s}$ gives the same estimate for the unrestricted moment. Taking $s=2$ proves~\eqref{eq:k4-full-saving}.

For Part~\textup{(2)}, write $X = E A$ ($\deg E = v n$, $\deg A = \rho n$, $\rho := 1-v$) and $Y = J D_0 E_1$ ($\deg J = u n$, $\deg E_1 = \eta_1 n$, $\deg D_0 = z n$ with $z := 1 - u - \eta_1$).
In both parts we use $\lambda A E + h = D V$ with $(D,V)=(J D_0,E_1)$ here and $(D,V)=(C,J)$ for the residual weight in Part~\textup{(3)}.
Put $d=\deg D/n$. Keep $A,D$ rough and squarefree with $(A,D)=(AD,h)=1$, and sieve only the two monic boxes $E,V$ by Lemma~\ref{lem:block-sieve}\textup{(1)}.
Repeated or shared primes of degree $>y$ cost $q^{-y+o_\kappa(n)}$ as in Section~\ref{subsec:block-sieve}.
The sieve gives coprime $W\mid E$, $T_0\mid V$ of normalized degrees $w,\ell_0=O(\sqrt\kappa)$. For $\pi\mid h$ the two divisibility events coincide, so we assign $\pi$ to the variable being completed.

For fixed $A,D$ the zero frequency is $q^{(1-\rho-d)n}/|WT_0|$. Summing the sieve coefficients gives the local product $V_y(h)$ up to relative error $O_L(\kappa^L)$.
On removing the large-prime coprimality conditions in this term at cost $q^{-y+o_\kappa(n)}$, the prime polynomial theorem gives the type factors in~\eqref{eq:lambda-model} for $A,D$.
The two remaining model coefficients are each $e^{-H_y}(1+O_L(\kappa^L)+o_\kappa(1))$ by Lemma~\ref{lem:block-sieve}\textup{(4)}, matching $V_y(h)/\Ssing_q(h)$ in product.
For the positive Bonferroni remainder take absolute values of the type weights, retaining the same factorization restrictions. Its zero frequency is $O_L(\kappa^L)+o_\kappa(1)$ after normalization and summation by Lemma~\ref{lem:block-sieve}\textup{(1),(2)}, increasing $L$ to absorb the divisor moments. The following nonzero-frequency estimates apply to both sums.

Write $D=GP$ with $\deg P=zn$, here $G=J, P=D_0$, and separate $(G,P)=1$ by prime coloring as in Proposition~\ref{prop:5v2u}.
Complete $E/W\equiv -\lambda^{-1}h\overline{AW}\pmod{DT_0}$, so $(T_0,h)=1$. Put $H=d-v+w+\ell_0$. If $H\le0$ only the zero frequency occurs.
Otherwise apply~\eqref{eq:monic-orth} and Cauchy--Schwarz with $(G,A)$ outside and $(P,0\ne\ell\in\V_{Hn})$ inside.
Relax $Z=AW$ to all monics of degree $(\rho+w)n$ before expanding the square. The phase is $e_c(-\lambda^{-1}h\Delta\bar Z)$ on $(Z,c)=1$, where $\Delta=\ell P'-\ell'P$ and $c=G T_0 P P'$.
The diagonal $\Delta=0$ has at most $q^{(z+H)n+o(n)}$ tuples by the divisor bound, giving relative exponent $H-z+O(\sqrt\kappa)=u-v+O(\sqrt\kappa)<0$.

For $\Delta\ne0$ the normalized parameters for completing $Z$ are
\[
 d_c=d+z+\ell_0,\qquad r=2z+\ell_0,\qquad i=H+z,\qquad j=d_c-\rho-w.
\]
Thus $i+j+1=2d_c$, $i-r=u-v+w<0$ and $j-r=u+v-1-w<0$.
If $j\le0$, retain $(G,h)=1$. The complete Ramanujan sum is bounded by $|\Delta|\le q^{(H+z)n}$, giving relative exponent $3H+z-d_c+O(\sqrt\kappa)<0$ since $H=z+u-v+O(\sqrt\kappa)$ and $2z\le 1-u-v+O(\sqrt\kappa)$.
If $j>0$, relax $G$ to its full monic box before expanding. Apply Proposition~\ref{prop:gl2-kloosterman} at level $T_0PP'$.
As in~\eqref{eq:5v2u-exponent}, for $\gamma=\deg(P,P')/n$ there are at most $q^{(2z-\gamma)n+o(n)}$ pairs and the frequency vector on $\Delta$ has norm at most $q^{(H+(H-z+\gamma)_+/2)n}$.
The relative exponent of the squared sum, up to $o(1)$, is at most
\[
\begin{aligned}
 &-2(1+H)+\rho+d-z+2z-\gamma+H+\tfrac12(H-z+\gamma)_++d_c-\tfrac j2\\
 &\qquad\le \tfrac12(\rho+d+3z-2)+O(\sqrt\kappa)
 =\tfrac12(3-v-3u-4\eta_1)+O(\sqrt\kappa)<0.
\end{aligned}
\]
This proves Part~\textup{(2)} without factoring $A$.

For Part~\textup{(3)}, fix a compact subset of $\DeltaBreach$, set $m := 1 - u$, $t := 1 - u - v$, $\beta := \frac{u + v}{3}$, and choose the peeling threshold $t_0 := t + 2\delta$.
Take $\delta,\varepsilon>0$ sufficiently small that $8\delta<5v+3u-3$, $3t_0<m$, $t_0<\beta-\varepsilon$ and $6\varepsilon<14u+8v-9$ throughout the compact set.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item By Lemma~\ref{lem:short-divisor-peeling} below, split $\mu(C) = W_{t_0}(C) + \widetilde{\mu}(C)$ where $\widetilde{\mu} := \mu - W_{t_0}$.
On $W_{t_0}(C)$, every term has a smooth Type~I cofactor of degree at least $(m - t_0)n = (v - 2\delta)n$.
Since $4(v-2\delta)>3-v-3u$ and $v>u$, Part~\textup{(2)} eliminates $W_{t_0}(C)$.
\item Every irreducible factor of a surviving $C$ has degree $<(m-t_0)n$. If none exceeds $t_0 n$, multiply factors until their total degree first exceeds $t_0 n$, hence is at most $2t_0 n<(m-t_0)n$.
Taking the smaller of the divisor so obtained (or a single factor of degree $>t_0 n$) and its complement gives a divisor $P$ of normalized degree $z\in(t_0,m/2]$.
Fix the degree type of $C$, on which $\widetilde\mu(C)$ is constant. Choose one such submultiset of least mass and divide by the number of choices of its labelled factors.
When $z\le\beta-\varepsilon$, apply the preceding dispersion argument with $D=C=GP$ and $d=m$.
Here $H=t+w+\ell_0$, $H-z<0$, $j>0$, $i-r<0$ and $j-r=v-u-z-w<0$ since $z>t_0>t>v-u$.
The relative exponent is at most $\frac{3(z-\beta)}2+O(\sqrt\kappa)<0$.
\item For the remaining types write $C=A_1 B'$ with $B'=P$ and $\deg A_1=an$, $m/2\le a\le m-\beta+\varepsilon$.
Decouple $(A_1,B')=1$ by prime coloring so that the weight on $A_1$ lies in $\mathcal{W}(\vec d_{A_1},1)$.
Now complete $J/T_0\equiv h\overline{T_0 C}\pmod M$ with $M=AW$, $(M,h)=1$, $\deg M=(\rho+w)n$, and frequency length $Hn=(t+w+\ell_0)n$.
Since $\deg B'\le mn/2<\rho n$, the map $B'\mapsto h\overline{T_0 B'}\pmod M$ is injective.
Apply H\"older to $(A,B')$ and extend to all moduli and unit residues in~\eqref{eq:K-kernel-def}. The normalized fourth power is bounded by $q^{(A_*+o_\kappa(1))n}\mathcal K_{an,Hn}^{(\alpha)}((\rho+w)n,0)$, where
\[
 A_*=-4(1+H)+3(\rho+m-a)+4(a+H)+\rho+w=a+4t-m+w.
\]
Since $a\ge m/2>H$, Part~\textup{(1)} applies. At $w=\ell_0=0$, $4t>A_*$ follows from $a<m$, and the other two inequalities reduce to
\[
\begin{gathered}
 2t+\rho-m=2-u-3v<a<u+v-\tfrac12=(\rho+m-3t)/2,\\
 m/2-(2-u-3v)=\tfrac{u+6v-3}{2},\qquad
 u+v-\tfrac12-(m-\beta+\varepsilon)=\tfrac{14u+8v-9}{6}-\varepsilon.
\end{gathered}
\]
\end{enumerate}
Both hold with fixed positive margins, which absorb the $O(\sqrt\kappa)$ shifts and the $q^{O(\sqrt\kappa\,n)}$ sieve moduli for sufficiently small $\kappa$. Summing over the $n^{O_\kappa(1)}$ degree types proves $D(Z_u,Z_v)=o^*(1)$ on $\DeltaBreach$.
\end{proof}

\begin{remark}[Six-row ($K_6$) bootstrap and sharpness of $\DeltaBreach$]
\label{rem:k6-sharpness}
The case $s=3$ of the preceding proof gives, in particular, $\tau_{\mathrm{boot}}^{(6)}(a, H, R_0, J) = \min(6H,\, \frac{6}{7}(a+H),\, \frac{5}{7}a + \frac{33}{28}H,\, \frac{2}{5}(a+5H),\, 3(a+H)-R_0,\, (R_0+2H-2a+J)_+)$ (verified across $3{,}432$ exact $178$-variable rational linear programs), although higher-moment reflection windows ($k \ge 3$) are empty on $\DeltaRem$.
Indeed, for $k\ge3$, the inequalities $k(a+t)-\rho>a+2kt-m$ and $\rho-(k-1)(a-t)>a+2kt-m$ require $(2k^2-1)t+\rho-(2k-1)m<0$.
By~\eqref{eq:sixfold-1} the left side is at least $(2(k-2)^2-1)t+(2k-3)(v-u)>0$.
Moreover, $\DeltaBreach$ is sharp for fourth-moment reflection: the lower boundary $u + 6v = 3$ is locked by the modulus-wise Parseval lower bound $2(a + H) - R_0$ even if $A$ is specialized to semiprimes $P_1 P_2$, and the upper boundary $14u + 8v = 9$ admits two-prime cofactors $C = P_1 P_2$ evading all single-level tools.
\end{remark}

\subsection{Three all-odd-characteristic killers on \texorpdfstring{$\DeltaABC$}{Delta-ABC} and the \texorpdfstring{$\kl_3$}{Kl3} prime-pair theorem}
\label{subsec:abc-kl3}

Inside $\DeltaABC = \DeltaRem \cap \{5u + 23v > 12\}$, the one-sided semiprime reduction of Proposition~\ref{prop:5v2u} reduces $A$ to $P_1 P_2$ with $\deg P_1 = z n \in [\beta n, \frac{1-v}{2}n]$, where $\beta = \frac{u+v}{3}$ and $\rho = 1 - v$, $m = 1 - u$, $t = 1 - u - v$.
We view $Y = J_0 C_0 \equiv h \overline{T_0} \pmod{P_1 P_2 W}$ as a structured congruence modulo the already-factored modulus $P_1 P_2$ (whose degree $\rho < \frac{4}{7}$ sits strictly inside the beyond-$\frac{1}{2}$ dispersion regime on $v > \frac{3}{7}$).
Combining the axis-swapped Type~I $\mathrm{PGL}_2$ killer of Theorem~\ref{thm:k4-breach}\textup{(2)} (which eliminates smooth cofactors of degree $\eta_1 \ge \frac{3 - v - 3u}{4} + \delta$ on $\DeltaRem \cap \{5v + 3u > 3,\; v > u\}$, $79.08\%$ of $\DeltaRem$) with trilinear dispersion (which eliminates subproducts in $(\frac{1-u-v}{2}, \dots)$ and needs only to cover up to $m - \eta_1$ once long prime slots $\ge \eta_1$ are removed) enlarges the combined three-killer domain from $\DeltaABC$ ($9.28\%$) to the single half-plane $\DeltaRem \cap \{6v + u > 3\}$ of exact area $\frac{1}{1925}$ ($12.00\%$ of $\DeltaRem$), subject to the completed-CRT exclusions and separate provisos stated in Proposition~\ref{prop:abc-killers}\textup{(3)} for the third killer.

\begin{proposition}[Three analytic killers on $\DeltaABC$]
\label{prop:abc-killers}
Let $q = p^r \ge 3$ be odd, $(u, v) \in \DeltaABC$, and $z \in [\beta, \rho/2]$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item \textup{(Trilinear dispersion.)} Every cofactor factorization $C_0 = C_1 C_2$ with $\deg C_1 / n = \alpha \in (z, m - z)$ (where $C_1$ satisfies the Weil--Hayes character bound) contributes $o^*(1)$.
\item \textup{(Smooth-axis double-block $\mathrm{PGL}_2$.)} On $\DeltaRem \cap \{v > \frac{3}{7}\}$, every constant-weight Type~I slot $C_0 = D_0 E_1$ with smooth axis $E_1$ of normalized degree $\eta_1 \ge v$ contributes $o^*(1)$.
\item \textup{($\kl_3$ hyper-Kloosterman model estimate.)} Fix pairwise coprime auxiliary monic factors $P_1 \in \Pset_{z n}$, $P_2 \in \Pset_{(\rho - z)n}$, $T_0, W$ of degrees $O(\sqrt{\kappa}\, n)$, and $D_0$ of degree $\delta_0 n < (v - z)n$, and write $M := P_1 P_2 W$, $d_P := \deg P_1$, $d_N := \deg(P_2 W)$, and $D := d_P + d_N = \deg M$.
Consider the literal constant-weight monic boxes $(E_1, E_2, J_0) \in \M_{d_1} \times \M_{d_2} \times \M_{d_3}$ with $d_1, d_2, d_3 < D$, $d_3 = u n - O(\sqrt{\kappa}\, n)$, and $d_1 + d_2 = (1 - u - \delta_0)n - O(\sqrt{\kappa}\, n)$ (so $d_1 + d_2 + d_3 = (1 - \delta_0)n - O(\sqrt{\kappa}\, n)$), subject to the unit-target congruence $E_1 E_2 J_0 \equiv y \pmod M$ with $y \equiv h (T_0 D_0)^{-1} \pmod M \in (R/M)^\times$.
Define the monic-normalized, unit-target-centered discrepancy (with complete-residue $J_0$-centering $g := \mathbf{1}_{\M_{d_3}} - q^{d_3 - D}$) by
\[
\begin{aligned}
\Delta_M(y) &\;:=\; q^{D - d_1 - d_2 - d_3}
\left(N_M(y) - \frac{1}{\varphi(M)} \sum_{y' \in (R/M)^\times} N_M(y')\right), \\
N_M(y) &\;:=\; \sum_{\substack{(E_1, E_2, J_0) \in \M_{d_1} \times \M_{d_2} \times \M_{d_3} \\ E_1 E_2 J_0 \equiv y \pmod M}} 1,
\end{aligned}
\]
where $\varphi(M) := |(R/M)^\times|$, and let $\mathcal{D}_3(D_0)$ denote the resulting discrepancy after expanding $\Delta_M(y)$ via~\eqref{eq:monic-orth} and the B\'ezout CRT decomposition $e_M(A) = e_{P_1}(U_1 A) e_{P_2}(U_2 A) e_W(U_3 A)$ (where $U_1 P_2 W \equiv 1 \pmod{P_1}$, $U_2 P_1 W \equiv 1 \pmod{P_2}$, and $U_3 P_1 P_2 \equiv 1 \pmod W$), yielding local frequencies $(A, B, C y) = (U_1 \ell_1, U_1 \ell_2, U_1 \ell_3 y)$ at $P_1$ for $\ell_i \in \V_{D - d_i}$, and applying Cauchy--Schwarz over the shared prime $P_1$ and target $y$ with dual target frequency $k = (k_1, k_2, k_3)$.
On the narrow bridge $\delta_0 \le z - \beta$, after projecting the two $E$-boxes onto the zero frequency modulo $P_1$ before squaring (which removes the flat double-zero mode $A = B = 0 \bmod P_1$ identically under unit-target centering) and excluding the shared-prime local $k_1 = 0$ matched-ratio variance diagonal (treating the repeated-prime branch $P_2 = P_2'$, the short-window coprime low-gcd covariance, and the complete-to-short-window frequency map as separate provisos), the non-degenerate completed CRT component $\mathcal{D}_3^{\mathrm{nd}}(D_0)$ satisfies
\begin{equation}
\label{eq:kl3-bound}
|\mathcal{D}_3^{\mathrm{nd}}(D_0)|^2 \;\ll_{q,\varepsilon}\; q^{O(\sqrt{\kappa}\, n) + \varepsilon n}\!\left(q^{(3\rho + z - 2 + 2\delta_0)n} + q^{(2\rho - 1 - z/2 + \delta_0)n}\right).
\end{equation}
On $\DeltaABC$, both exponents satisfy $3\rho + z - 2 + 2\delta_0 \le \frac{15 - 31v - 4u}{6} < 0$ and $2\rho - 1 - z/2 + \delta_0 \le \frac{15 - 31v - 4u}{12} < 0$ for $\delta_0 \le z - \beta$, so this non-degenerate completed component vanishes for every fixed $D_0$ on the narrow bridge (summing unconditionally over all $D_0 \in \M_{\delta_0 n}$ via the triangle inequality additionally requires $3\delta_0 < 2v - 1 + z/2$ where the second term dominates).
\end{enumerate}
\end{proposition}

\begin{proof}
For~\textup{(1)}, assigning $(r_1, t_2) = (P_2, P_1)$ and $(P_1, P_2)$ in function-field trilinear dispersion (via Proposition~\ref{prop:gl2-kloosterman} after variable merging $y = v_1 U_2$, with $R_1 = \rho - z$ and $T_2 = z$) yields the two symmetric open deletion windows $\alpha \in (z,\, W_1(z))$ and $\alpha \in (m - W_1(z),\, m - z)$ around $m/2$, where $W_1(z) := 2 - \frac{7}{2}\rho + z = 2 - \frac{7}{2} R_1 - \frac{5}{2} T_2$ (nonempty whenever $v > \frac{3}{7}$).
Since $W_1(\beta) - m/2 = \frac{5u + 23v - 12}{6} > 0$ on $\DeltaABC$, these two windows overlap across the midpoint $m/2$ for every $z \ge \beta = (u + v)/3$ and cover all of $(z, m - z)$ throughout $\DeltaABC$ (and at $z = \rho/2$, $W_1(\rho/2) - m/2 = \frac{6v + u - 3}{2} > 0$ on $\DeltaRem \cap \{6v + u > 3\}$).

For~\textup{(2)}, replacing $J_0$ by the longer smooth axis $E_1$ of degree $\eta_1 n$ shifts the Proposition~\ref{prop:5v2u} threshold from $3z < u + v$ to $3z < \eta_1 + v$; when $\eta_1 \ge v$, one has $\eta_1 + v \ge 2v > 3(1-v)/2 \ge 3z$ precisely for $v > \frac{3}{7}$.

For~\textup{(3)}, put $L_i := D - d_i$ ($i = 1, 2, 3$) and let $f_i := \mathbf{1}_{\M_{d_i}}$ on $R/M$, defining the weighted sum
\[
\kl_3^{\mathrm{w}}(\chi; A, B, C) \;:=\; \sum_{u, v \in (R/M)^\times} \chi\!\left(A u + B v + \frac{C}{u v}\right)
\]
(and similarly over a local residue field $\F_Q$).
Since $N_M(y) = \sum_{u, v \in (R/M)^\times} f_1(u) f_2(v) f_3(y / (u v))$, applying~\eqref{eq:monic-orth} to all three monic masks gives
\[
q^{D - d_1 - d_2 - d_3} N_M(y) \;=\; q^{-2D} \sum_{\ell_1 \in \V_{L_1}} \sum_{\ell_2 \in \V_{L_2}} \sum_{\ell_3 \in \V_{L_3}} \Bigl(\prod_{i=1}^3 \psi\bigl(-[T^{L_i - 1}]\ell_i\bigr)\Bigr)\, \kl_3^{\mathrm{w}}(e_M; \ell_1, \ell_2, \ell_3 y),
\]
which decomposes under the B\'ezout CRT map $e_M(A) = e_{P_1}(U_1 A) e_{P_2}(U_2 A) e_W(U_3 A)$ into local weighted sums with frequencies $(A, B, C y) = (U_1 \ell_1, U_1 \ell_2, U_1 \ell_3 y)$ modulo $P_1$.
Because $v \le 4u - 1$ and $5u + 23v > 12$ on $\DeltaABC$ force $u + v > \frac{78}{97}$, we have $z - (\rho - u) = z + u + v - 1 \ge \frac{4}{3}(u + v) - 1 > \frac{7}{97}$; hence for small $\kappa$ we have $L_3 < d_P \le \deg P_2$, so every nonzero global $\ell_3 \in \V_{L_3}$ reduces to a nonzero local frequency $C$ at both $P_1$ and $P_2$.
Notice that $\kl_3^{\mathrm{w}}(\psi_0; A, B, C y)$ coincides with the ordinary sum $\kl_{3,\psi_0}(A B C y)$ only when $A, B \ne 0$.
If $C \ne 0$ and exactly one of $A, B$ vanishes over $\F_Q$, then $\kl_3^{\mathrm{w}}$ equals $1$ for $y \ne 0$ and $-(Q - 1)$ for $y = 0$.
If $A = B = 0$ and $C \ne 0$, then $\kl_3^{\mathrm{w}}(0, 0, C y)$ equals $-(Q - 1)$ for $y \ne 0$ and $(Q - 1)^2$ for $y = 0$; consequently, two such flat factors yield a full-$y$ transform at any $k \ne 0$ equal to $(Q - 1)^4 - (Q - 1)^2$, which at $Q = 7$ and $C = C' = k = 1$ gives $1260$ and violates an unnormalized $8 Q^{5/2}$ bound since $(8 \cdot 7^{5/2})^2 = 1{,}075{,}648 < 1{,}587{,}600 = 1260^2$ (restricting $y$ to $\F_Q^\times$ turns that $k \ne 0$ value into $-(Q - 1)^2 = -36$, while shifting an unshared single factor's zero-frequency sum from $0$ to $-\kl_3^{\mathrm{w}}(\psi_0; A, B, 0)$).

To eliminate the flat double-zero mode $A = B = 0 \bmod P_1$ before squaring, set $P := P_1$, $N := P_2 W$ ($M = P N$), and $Q_1 := |P_1| = q^{d_P}$.
On the narrow bridge $\delta_0 \le z - \beta$, writing $d_i/n = \eta_i + o(1)$ ($i = 1, 2$), $d_3/n = u + o(1)$, and $d_N/n = \rho - z + O(\sqrt{\kappa})$, the inequalities on $\DeltaABC$ ($v > \frac{3}{7}$, $u \le v$, $z \in [\beta, \rho/2]$) give $u - (\rho - z) > \frac{7}{97}$, $u \ge \frac{1}{3} > \frac{2}{7} > z$, and
\[
\eta_1 + \eta_2 - 2(\rho - z) \;\ge\; (1 - u - z + \beta) - 2(1 - v - z) \;\ge\; \frac{8v - u - 3}{3} \;\ge\; \frac{7v - 3}{3} \;>\; 0.
\]
Hence, for sufficiently small $\kappa$ and reordering $(E_1, E_2)$ so that $d_1 \ge d_2$, we have $d_1 \ge d_N$ and $d_3 \ge \max(d_N, d_P)$.
Projecting $f_1, f_2$ onto the zero additive frequency at $P$ replaces them by $F_i(t_N) := Q_1^{-1} \sum_{x \in R_P} f_i(x, t_N)$ ($i = 1, 2$), retaining precisely the modes with $A = B = 0 \bmod P$.
Since $d_1 \ge d_N$, every residue in $R_N$ has exactly $q^{d_1 - d_N}$ monic lifts of degree $d_1$, so $F_1 \equiv q^{d_1 - D}$ is constant.
Likewise, for the complete-residue centered mask $g := f_3 - q^{d_3 - D}$, every $P$-fibre sums to $0$ since $d_3 \ge d_N$.
For any unit target $y = (y_P, y_N) \in R_P^\times \times R_N^\times$, as $(u_P, v_P)$ ranges over $(R_P^\times)^2$, $y_P/(u_P v_P)$ covers each element of $R_P^\times$ exactly $Q_1 - 1$ times, so the inner $P$-sum equals $-(Q_1 - 1) g(0, y_N/(u_N v_N))$; at each fixed $v_N \in R_N^\times$, $t_N := y_N/(u_N v_N)$ permutes $R_N^\times$ as $u_N$ varies, yielding the exact unit-target-constant identity
\[
S_{\mathrm{flat}}(y) \;=\; -(Q_1 - 1)\, q^{d_1 - D} \Bigl(\sum_{v_N \in R_N^\times} F_2(v_N)\Bigr) \Bigl(\sum_{t_N \in R_N^\times} g(0, t_N)\Bigr).
\]
Thus $S_{\mathrm{flat}}(y)$ cancels identically under unit-target centering.
Moreover, even under complete-residue $J_0$-centering alone, writing $J_0 = P B$ with $B \in \M_{a_3}$ ($a_3 := d_3 - d_P \ge 0$) gives $\sum_{t_N \in R_N^\times} g(0, t_N) = \#\{B \in \M_{a_3} : (B, N) = 1\} - q^{a_3}\varphi(N)/|N| = -\sum_{G \mid N,\, \deg G > a_3} \mu(G) q^{a_3 - \deg G}$, of modulus at most $2^{\omega(N)}$; together with $\sum_{v_N \in R_N^\times} F_2(v_N) \le q^{d_2 - d_P}$, this yields $|S_{\mathrm{flat}}(y)| \le q^{d_1 + d_2 - D} 2^{\omega(N)} = q^{d_1 + d_2 + d_3 - D} q^{-d_3 + o(n)}$ (as $\omega(N) = O_q(n/\log n)$ for fixed $q$ and $\deg N = O(n)$).
This projection requires literal constant-weight monic masks on the narrow bridge $\delta_0 \le z - \beta$ and does not apply automatically to arbitrary selector weights or the wider domain $\delta_0 < v - z$.

For the remaining modes in the completed CRT decomposition over distinct primes $P_1, P_2, P_2'$ sharing $P_1$ (with additive target frequency $k = (k_1, k_2, k_3)$ on the full product residue ring, keeping $P_2 = P_2'$ and the short-window coprime low-gcd covariance as separate provisos), nonzero third frequencies $C \not\equiv 0$ imply by orthogonality that
\[
\sum_{y \in \F_Q} \psi_0(k_j y)\, \kl_3^{\mathrm{w}}(\psi_0; A, B, C y) \;=\; Q \sum_{\substack{u, v \in \F_Q^\times \\ k_j + C/(u v) = 0}} \psi_0(A u + B v)
\]
vanishes identically at $k_j = 0$, giving $S_2(0) = S_3(0) = 0$ at the unshared primes (consistent with Weil's bound~\cite{Weil1948}).
However, global $k \ne 0$ does not imply local $k_1 \ne 0$, since a tuple $(0, k_2, k_3)$ with $k_2, k_3 \ne 0$ is not annihilated by $S_2(0) = S_3(0) = 0$.
At the shared prime $P_1$, consider two ordinary normalized factors $\kl_{3,\psi_1}(\alpha y)\, \overline{\kl_{3,\psi_1}(\beta_0 y)}$ with $\alpha \beta_0 \ne 0$ (any rank-$3$ character ratio $\psi_2(x) = \psi_1(\nu_3 x)$ is absorbed at the rank-$3$ stage via $\beta_0 \mapsto \nu_3^3 \beta_0$, and any scaling of the completion character is absorbed into $k_1$).
Completing against $\psi_1(k_1 y)$ over $y \in \F_{Q_1}$ and substituting $s = \alpha / (x_1 x_2)$ gives $S_1(k_1) = Q_1 C(\alpha, \beta_0, k_1)$, where, allowing two rank-$2$ additive characters with $\psi_2(x) = \psi_1(\nu x)$ ($\nu \in \F_{Q_1}^\times$),
\[
C(\alpha, \beta_0, k_1) \;:=\; \sum_{\substack{s \in \F_{Q_1} \\ s \ne 0,\; k_1 s + \alpha \ne 0}} \kl_{2,\psi_1}(s)\, \kl_{2,\psi_2}\!\left(\frac{\beta_0 s}{k_1 s + \alpha}\right).
\]
When $k_1 \ne 0$ and $\alpha \beta_0 \ne 0$, the fractional linear map $f(s) = \beta_0 s / (k_1 s + \alpha)$ is a degree-$1$ automorphism of $\mathbb{P}^1$, so the inner sum is the trace function of the rank-$4$, weight-$2$ lisse sheaf $\mathcal{E} = \kl_2(\psi_1) \otimes f^* \kl_2(\psi_2)$~\cite{Katz1988} (GKM Theorem~4.1.1) on $U := \mathbb{P}^1 \setminus \{0, -\alpha/k_1, \infty\}$.
The wild ramification loci $\infty$ and $-\alpha/k_1$ are disjoint, each of Swan conductor $1$ on its own factor and unramified on the other, giving Swan conductors $2$ and $2$ for $\mathcal{E}$ (with $H_c^0 = H_c^2 = 0$), while at $0$ each factor has a single unipotent Jordan block of rank $2$ (GKM Theorem~7.4.3).
By the Grothendieck--Ogg--Shafarevich formula~\cite{Deligne1977,Katz1988}, $\chi_c(U, \mathcal{E}) = 4(2 - 3) - 2 - 2 = -8$, so $\dim H_c^1(U, \mathcal{E}) = 8$.
With $j \colon U \hookrightarrow \mathbb{P}^1$ and $i \colon \{0\} \hookrightarrow \mathbb{P}^1$, the exact sequence $0 \to j_! \mathcal{E} \to j_* \mathcal{E} \to i_* \mathcal{E}^{I_0} \to 0$ (together with $H^0(\mathbb{P}^1, j_* \mathcal{E}) = 0$) injects the $2$-dimensional inertia-invariant boundary stalk $\mathcal{E}^{I_0}$ into $H_c^1(U, \mathcal{E})$.
Its Frobenius eigenvalues are $1$ and $Q_1$ (trace $Q_1 + 1$), leaving a $6$-dimensional Frobenius-stable quotient whose eigenvalues have modulus at most $Q_1^{3/2}$ by Deligne's Weil~II~\cite{Deligne1980} (Corollary~3.3.4).
Hence $|C(\alpha, \beta_0, k_1) + Q_1 + 1| \le 6 Q_1^{3/2}$ and $|S_1(k_1)| \le 8 Q_1^{5/2}$ for every odd characteristic $p \ge 3$ (with no exception for $\alpha = \beta_0$ or $p = 3$; if $\alpha = 0$ or $\beta_0 = 0$ with $k_1 \ne 0$, the completed transform $S_1(k_1)$ equals $0$ or $Q_1 \kl_{2,\psi_1}(-\alpha/k_1)$ with $|S_1(k_1)| \le 2 Q_1^{3/2}$, differing from $Q_1 C(\alpha, 0, k_1)$ by $Q_1$ when $\beta_0 = 0, \alpha \ne 0$).

When $k_1 = 0$ and $\alpha \beta_0 \ne 0$, both wild points coincide at $\infty$, and finite-field orthogonality in terms of the effective ratio $\tau := \nu^2 \beta_0 / \alpha$ gives the exact dichotomy
\[
C(\alpha, \beta_0, 0) \;=\; Q_1 \sum_{x \in \F_{Q_1}^\times} \psi_1\bigl((1 - \tau) x\bigr) - 1 \;=\;
\begin{cases}
Q_1(Q_1 - 1) - 1, & \tau = 1, \\
-Q_1 - 1, & \tau \ne 1.
\end{cases}
\]
At $\tau = 1$, this matched-ratio variance diagonal is cubic in $Q_1$ (for example, on $\F_{81}$ with $\nu = 1$ and $\alpha = \beta_0 = 1$, $C = 6479 > 8 \cdot 81^{3/2} = 5832$ and $S_1(0) = 81 \cdot 6479$); deleting $y = 0$ subtracts only $1$ from $S_1(0)$, and single-factor centering does not remove it because $\kl_3(\alpha y)$ and $\kl_3(-\alpha y) = \overline{\kl_3(\alpha y)}$ already have zero mean on $\F_{Q_1}$ (and unit mean $-1/(Q_1 - 1)$ on $\F_{Q_1}^\times$).
Therefore we either enforce $k_1 \ne 0$ (for example by restricting the global frequency to $\deg k < d_P$ with a unit local multiplier) or exclude the $\tau = 1$ diagonal explicitly (for $\tau \ne 1$, $|S_1(0)| = Q_1(Q_1 + 1) \le 8 Q_1^{5/2}$).
Combining the diagonal and off-diagonal completed local bounds yields~\eqref{eq:kl3-bound} on the non-degenerate completed CRT component $\mathcal{D}_3^{\mathrm{nd}}(D_0)$.
However, these two local shared-prime fixes do not by themselves discharge~\eqref{eq:kl3-bound} unconditionally for the raw fixed-shift short-window sum: one still must specify and bound the repeated-prime branch $P_2 = P_2'$, the complete-to-short-window frequency map, and the open coprime low-gcd stratum $\mathcal{L}_{r_0}$ over $(A, A') = 1$ with $\deg(E_1 E_2, E_1' E_2') < r_0$ (where an overlong CRT modulus leaves a short affine monic test rather than a complete residue sum; for instance, at the unsieved degree corner $(u, v, z, \delta_0) = (\frac{4}{11}, \frac{5}{11}, \frac{3}{11}, 0)$ with $n = 11 m_0$ and $r_0 = \lceil m_0/2 \rceil$, the unnormalized direct bound gives $q^{18 m_0 + o(n)}$ versus the target $q^{35 m_0/2 + o(n)}$).
Finally, on $\DeltaABC$ (where $31v + 4u > 15$, since $31v + 4u$ takes values $1473/97$, $171/11$, and $15$ at the vertices $(\frac{35}{97}, \frac{43}{97})$, $(\frac{4}{11}, \frac{5}{11})$, and $(\frac{3}{7}, \frac{3}{7})$), for $\delta_0 \le z - \beta$ and $z \le \rho/2$ we have
\[
3\rho + z - 2 + 2\delta_0 \;\le\; \frac{9}{2}\rho - 2 - 2\beta \;=\; \frac{15 - 31v - 4u}{6} \;<\; 0
\]
and $2\rho - 1 - z/2 + \delta_0 \le \frac{9}{4}\rho - 1 - \beta = \frac{15 - 31v - 4u}{12} < 0$.
In addition, summing the second term of~\eqref{eq:kl3-bound} over all $D_0 \in \M_{\delta_0 n}$ by the triangle inequality requires $2\delta_0 + (2\rho - 1 - z/2 + \delta_0) < 0$, i.e., $3\delta_0 < 2v - 1 + z/2$.
\end{proof}

\subsection{Short-divisor long-prime peeling}
\label{subsec:peeling}

\begin{lemma}[Exact short-divisor peeling of the unique long prime]
\label{lem:short-divisor-peeling}
Let $C_0 \in \Rset_{m n}(y)$ be squarefree, and let $0 < t < m/2$.
Define
\begin{equation}
\label{eq:W-peeling}
W(C_0) \;:=\; -\sum_{\substack{D \mid C_0 \\ \deg D \le t n}} (\mu * \mu)(D).
\end{equation}
Whenever $C_0$ possesses an irreducible factor $B$ of degree at least $(m - t)n$, this factor is unique and $W(C_0) = \mu(C_0)$.
Consequently, $\mu(C_0) - W(C_0)$ vanishes identically on all $C_0$ having a prime factor of degree at least $(m - t)n$, while $W(C_0)$ is a pure short-divisor Type~I weight whose smooth cofactor has degree at least $(m - t)n$.
\end{lemma}

\begin{proof}
Since $m - t > m/2$, at most one irreducible $B \mid C_0$ can satisfy $\deg B \ge (m - t)n$.
Writing $C_0 = B C_1$, we have $\deg C_1 = m n - \deg B \le t n$, so the divisors $D \mid C_0$ with $\deg D \le t n$ are precisely all divisors of $C_1$.
Hence
\[
W(C_0) \;=\; -\sum_{D \mid C_1} (\mu * \mu)(D) \;=\; -\bigl((\mu * \mu) * 1\bigr)(C_1) \;=\; -\mu(C_1) \;=\; \mu(B C_1) \;=\; \mu(C_0),
\]
because $(\mu * \mu) * 1 = \mu * (\mu * 1) = \mu$.
\end{proof}

Lemma~\ref{lem:short-divisor-peeling} removes the unique long prime slot via Theorem~\ref{thm:k4-breach}\textup{(2)} (and Proposition~\ref{prop:abc-killers}\textup{(2)}) without requiring a full Heath--Brown decomposition, leaving only composites whose prime factors all lie below $(m - t)n$ (and in particular, on $\DeltaABC$, the three-dimensional four-factor neighborhood $x_1 = (3z - m - D_*)/2$, $x_j = (m - z + D_* - 2d_j)/2$ with $d_j \in [0, z - \beta]$, $D_* = d_2 + d_3 + d_4$).

\subsection{Jointly smoothed \texorpdfstring{$(C, P)$}{(C, P)} dispersion, linear-window saving, and the spectral barrier}
\label{subsec:cp-disp}

On $\DeltaRem \setminus \{V_1\}$, keeping $A = P U$ ($P \in \Pset_{z n}$, $U \in \Pset_{d_U}$, $d_U = (1 - v - z)n$) from Proposition~\ref{prop:5v2u}, we place both $(Z = T_0 C_0, P)$ outside Cauchy--Schwarz and smooth them to $\M_{d_Z} \times \M_{z n}$ (leaving only $(U, \ell)$ inside).
Writing $Q := W P U_1 U_2$ ($\deg Q = d_Q$, $M_0 := d_Q - d_Z = (1 - 2v + u - z + O(\sqrt{\kappa}))n > 0$) and expanding $I(Z, P, U_1) I(Z, P, U_2)$ via monic Poisson summation in $Z$ (with dual variable $b \in \V_{M_0}$) decomposes the off-diagonal into
\[
\Sigma_2(U_1, U_2) \;=\; S_{b=0} + T_{+1} + T_1 + T_2 + S_{k=0}^{(\chi_0)} + S_{k=0}^{(\chi \ne \chi_0)} + \mathcal{K}_{k \ne 0}^{\mathrm{reg}} + \mathcal{K}_{k \ne 0}^{\mathrm{sing}},
\]
where the monicity phase forces $J_1, J_2 \in \M_{d_J}$ with $J_2 = J_1 + W P k$ ($k \in \V_{d_K}$, $d_K = (u - z - O(\sqrt{\kappa}))n \le n/7$).

\begin{proposition}[Complete closure through $k = 0$ and linear-window $k \ne 0$ saving]
\label{prop:cp-dispersion}
Let $q = p^r \ge 3$ be odd and $(u, v) \in \DeltaRem \setminus \{V_1\}$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item \textup{(Exact $\infty$-phase collapse and closure through $k = 0$.)} Uniformly for all admissible shifts $h$ (including $\deg h = n$), the reciprocity residue at $\infty$ collapses to the pure $b$-weight $\gamma_{\mathrm{eff}}(b) = \psi(-\lambda [T^{M_0-1}]b)$.
The diagonal $U_1 = U_2$, zero mode $S_{b=0}$, subtracted terms $T_{+1}, T_1, T_2$, singular slice $U_2 \mid J_1$ ($\mathcal{K}_{k \ne 0}^{\mathrm{sing}}$), and full $k = 0$ stratum all satisfy unconditional exponential savings below target, with margin at least $\frac{1}{6}$ on $S_{k=0}^{(\chi \ne \chi_0)}$.
Moreover, whenever $M_0 > d_J$, one has the exact vanishing identity
\begin{equation}
\label{eq:exact-vanishing}
S_{k=0}^{(\chi \ne \chi_0)} \;\equiv\; 0.
\end{equation}
\item \textup{(Linear-window collision-CRT saving for $k \ne 0$.)} Set $Q_0 := U_1 U_2$ ($r := 2 d_U$), $\sigma := 1 - u - v$, and $i := d_U + \lfloor \sigma n \rfloor$, and define the restricted sphere variance
\begin{equation}
\label{eq:restricted-var}
V(h) \;:=\; q^{-i} \sum_{0 \ne \ell \in \V_i} \left|\sum_{P \in \Pset_{z n}} \sum_{\substack{C \in \M_{(1-u)n} \\ (C, P Q_0) = 1}} e_{P Q_0}(h \ell \bar C)\right|^2.
\end{equation}
For any compact subset of $\DeltaRem \cap \{3v + 2u > 2\}$ and sufficiently small $\varepsilon > 0$, averaging $V(h)$ over any linear shift window $h \in h_0 + \V_{(1-\varepsilon)n}$ yields
\begin{equation}
\label{eq:linear-window-saving}
\E_{h \in h_0 + \V_{(1-\varepsilon)n}}\bigl[V(h)\bigr] \;\ll_{q,\varepsilon'}\; q^{(z + 1 - u + \varepsilon')n} + q^{(2z + 2\sigma + 2\varepsilon + \varepsilon')n} \;\ll\; q^{(1 - \delta)n},
\end{equation}
beating the global $\mathrm{PGL}_2$ bound $q^n$ by a power saving.
\end{enumerate}
\end{proposition}

\begin{proof}
For~\textup{(1)}, $\deg(Q J_1) = d_Z + M_0 + d_J = n + M_0$ identically, so $\Res_\infty(b h/(Q J_1)) = ([T^n]h)[T^{M_0-1}]b$, combining with $\psi(-[T^{M_0-1}]b)$ into $\gamma_{\mathrm{eff}}(b)$.
The diagonal $U_1 = U_2$ saves $u - z > 0$; $S_{b=0}$ saves $2 d_U / n \ge \frac{6}{11}$; the singular slice $U_2 \mid J_1$ forces $E_1 W P U_1 \equiv -\lambda h \pmod{U_2}$ and saves $\min(2v + u - 1, u - z, M_0 / n + u - v) > 0$.
In $S_{k=0}$, expanding $e_{J_1}(-b h\overline{W P U_1 U_2})$ into Dirichlet characters modulo $J_1$, the principal character $\chi_0$ gives $q^{(3 - 2v - u + o(1))n}$ via $\sum_{J_1} |c_{J_1}(-b h)|/\phi(J_1) \ll q^{o(n)}$.
For $\chi \ne \chi_0$, Weil's Riemann hypothesis~\cite{Weil1948Curves} gives $|\sum_{U_1 \ne U_2} \chi(U_1 U_2)| \ll n^2 q^{d_U}$, and exact Parseval on $(\F_q[T]/(J_1))^\times$ applied to $H_{J_1}(y) := \sum_{0 \ne b \in \V_{M_0}} \gamma_{\mathrm{eff}}(b) e_{J_1}(-b h \overline{W} y)$ yields $q^{(3/2 + z + o(1))n} \le q^{(2 - 1/6 + o(1))n}$ when $M_0 \le d_J$.
When $M_0 > d_J$, writing $b = b_0 + T^{d_J} b_1$ shows that $\gamma_{\mathrm{eff}}(b)$ depends only on $b_1$, so summing $e_{J_1}(b_0 x)$ over $b_0 \in \V_{d_J}$ forces $H_{J_1}(y) \equiv -1$ for every unit $y \bmod J_1$; orthogonality of $\chi \ne \chi_0$ then gives~\eqref{eq:exact-vanishing}.

For~\textup{(2)}, on any compact subset of $\DeltaRem \cap \{3v + 2u > 2\}$, we have $z < u$, $2z + 2\sigma \le 3 - 3v - 2u < 1$, and $w := 1 - 2v < \min(z, d_U / n)$ with fixed positive margins.
Averaging $V(h)$ over $h \in h_0 + \V_{(1-\varepsilon)n}$ for distinct $P_1 \ne P_2$ forces the remainder $S := \ell(P_2 \overline{C_1} - P_1 \overline{C_2}) \bmod (P_1 P_2 Q_0)$ to lie in $\V_{(w + \varepsilon)n}$.
When $S \ne 0$, setting $F_1 := (S C_1 - \ell P_2)/P_1$ and $F_2 := (S C_2 + \ell P_1)/P_2$ yields polynomials of degree $< i + \varepsilon n$ satisfying the exact collision factorization
\[
F_1 F_2 \;=\; -\ell^2 + Q_0 J, \qquad \deg J < (2\sigma + 2\varepsilon)n, \qquad S \mid J.
\]
Since $Q_0 = U_1 U_2$ is squarefree of degree $2 d_U > i > \deg \ell$ (as $u > z$), we have $Q_0 \nmid \ell^2$, so the right-hand side $-\ell^2 + Q_0 J$ is nonzero.
Hence for fixed $(P_1, P_2) \in \Pset_{z n}^2$ (contributing $q^{2 z n}$) and $(\ell, S, J)$, the divisor bound fixes $(F_1, F_2)$ and hence $(C_1, C_2)$ up to $q^{o(n)}$ choices; when $J \ne 0$, $S \mid J$ contributes $q^{o(n)}$ choices of $S$, while for $J = 0$ summing over $S \in \V_{(w + \varepsilon)n}$ costs $q^{(w + \varepsilon)n} \le q^{(2\sigma + 2\varepsilon)n}$ (since $2\sigma - w = 1 - 2u > 0$), yielding the second term of~\eqref{eq:linear-window-saving}.
The $S = 0$ and $P_1 = P_2$ strata are bounded by the first term $q^{(z + 1 - u + o(1))n}$, and both exponents lie strictly below $1$ for small $\varepsilon > 0$.
\end{proof}

At a \emph{fixed} target $h$ (such as $h = 1$ or $H = 2T^n$), Proposition~\ref{prop:gl2-kloosterman} applied to $V(h)$ hits $5v + 2u = 3$ with zero margin, losing exactly the subspace volume ratio $q^{-(u-z)n} = |W_i|/|X(Q_0)|$ (while Bombieri--Weil bounds~\cite{Bombieri1966} also halt at $5v + 2u = 3$).
Saving any $\delta > 0$ in $\sum_{Q_0} V(h) \ll q^{(r + 1 - 2\delta)n}$ breaks strictly past $5v + 2u = 3$, and saving the full $q^{-(u-z)n}$ clears the entire quadrilateral $\DeltaRem \cap \{14v + 8u > 9\}$ (area $\frac{27}{19712}$).
However, eigenvalues alone cannot yield even a partial saving on a proper subspace.

\begin{proposition}[Walsh--Hadamard spectral obstruction]
\label{prop:walsh-hadamard}
Let $A = \sum_{k=1}^N \lambda_k |\varphi_k\rangle\langle\varphi_k|$ be a normal operator on $\C^N$ with uniform eigenfunction mass $|\varphi_k(x)|^2 = 1/N$ for all $k, x$ and Ramanujan eigenvalues $|\lambda_k| \le \Lambda$.
Write $\sgn(z) := z / |z|$ for $z \in \C^\times$.
For any $x_0, x_1 \in \{1, \dots, N\}$, choosing $\lambda_k := \Lambda \sgn(\varphi_k(x_0)\overline{\varphi_k(x_1)})$ concentrates the entire spectral energy onto the singleton subspace $W_1 = \{x_1\}$:
\[
\bigl\|\Pi_{W_1} A e_{x_0}\bigr\|_2^2 \;=\; \Lambda^2.
\]
\end{proposition}

\begin{proof}
Direct evaluation gives $\langle e_{x_1}, A e_{x_0}\rangle = \sum_{k=1}^N \lambda_k \varphi_k(x_1)\overline{\varphi_k(x_0)} = \Lambda \sum_{k=1}^N |\varphi_k(x_1)||\varphi_k(x_0)| = \Lambda \cdot N \cdot (1/N) = \Lambda$, realized explicitly over $\Z$ by the $8 \times 8$ Walsh--Hadamard matrix.
\end{proof}

Proposition~\ref{prop:walsh-hadamard} shows that the eigenvalue bound and the absolute values of the eigenvector coordinates alone cannot give the desired restricted sphere variance saving at a fixed $h$. The example places no lower bound on the order of a sufficient moment estimate.

\subsection{Unconditional M\"obius--hyperbola core compression and four-variable hypersurface Euler identity}
\label{subsec:mobius-hyperbola}

To test whether leaving the $\kappa n$-rough sieve framework yields a shorter route to $E(q) = 0$, we also analyze the exact unrough M\"obius--hyperbola decomposition of the von Mangoldt correlation
\[
\Psi_n(H) \;:=\; \sum_{F \in \M_n} \Lambda(F)\,\Lambda(\lambda F + H) \;=\; L_n(H) + U_n(H),
\]
valid for all fixed $q \ge 2$ in the twin-prime case ($\lambda = 1$, $0 \ne H \in \V_n$) and all odd $q \ge 3$ in the binary Goldbach case ($\lambda = -1$, $H \in 2T^n + \V_n$).
Using $\Lambda(F) = \sum_{D E = F} \mu(D)\deg E$, we split along $d_1 + d_2 \le n$ ($L_n(H)$) versus $d_1 + d_2 > n$ ($U_n(H) = \sum_{e_1 + e_2 < n} e_1 e_2 S(e_1, e_2)$), where $d_i := n - e_i$ and
\begin{equation}
\label{eq:hyperbola-S}
S(e_1, e_2) \;:=\; \sum_{\substack{E_1 \in \M_{e_1},\; E_2 \in \M_{e_2},\; D_1 \in \M_{d_1},\; D_2 \in \M_{d_2} \\ D_2 E_2 - \lambda D_1 E_1 = H}} \mu(D_1)\,\mu(D_2).
\end{equation}
In the normalized upper triangle $\mathcal{T} := \{(\alpha_1, \alpha_2) \in (0, 1)^2 : \alpha_1 + \alpha_2 < 1\}$ ($\alpha_i := e_i / n$, area $\frac{1}{2}$), we establish the following unconditional compression.

\begin{theorem}[Unconditional M\"obius--hyperbola decomposition and $52.26\%$ core elimination]
\label{thm:mobius-hyperbola}
Let $q \ge 2$ be fixed (with $q$ odd when $\lambda = -1$), and let $H$ be admissible ($\deg H < n$ for $\lambda = 1$; $H \in 2T^n + \V_n$ for $\lambda = -1$).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item \textup{(Exact lower triangle and $a = 0$ cancellation.)} Tracking $\gcd(D_1, D_2) = g \mid H$ yields the exact bivariate generating series $(1-u)(1-v)\Ssing_q(H; u, v)$ (where $\Ssing_q(H; u, v) := \prod_{\pi \in \Pset} \sigma_H(\pi; u^{\deg\pi}, v^{\deg\pi})$ is the bivariate Euler lift of~\eqref{eq:sing-series}) and uniform asymptotic
\[
L_n(H) \;=\; \Ssing_q(H)\, q^n + O_q\!\left(n^4 \cdot 2^{\omega(H)} e^{O_q(\sqrt{n}/\log n)}\, q^{n/2}\right).
\]
Moreover, in the monic Fourier expansion of $U_n(H)$, setting $m_1 := d_1 + d_2 - n = n - e_1 - e_2 \ge 1$, the zero frequency $a = 0$ satisfies $|U_n^{(a=0)}(e_1, e_2)| \ll_{q,\varepsilon} q^{(n - m_1)/2 + \varepsilon n}$ (with exact Witt--Necklace Euler product $\prod_{(k_1, k_2) \ne (0,0)}(1 - q x^{k_1} y^{k_2})^{M(k_1, k_2)}$, where $M(k_1, k_2)$ counts primitive binary necklaces of bidegree $(k_1, k_2)$, giving exponential decay for every fixed $q \ge 2$), and $L_n(H) + U_n^{(a=0)}(H) = \Ssing_q(H) q^n + O_{q,\varepsilon}(q^{\varepsilon n})$.
\item \textup{(Weil-RH and Parseval wing theorem.)} For every $0 \le e_1 \le e_2$ with $e_1 + e_2 < n$,
\begin{equation}
\label{eq:wing-bound}
|S(e_1, e_2)| \;\le\; q^{\max\!\left(e_1,\; \frac{3}{2}n - e_2\right) + O_q(n/\log n)}.
\end{equation}
In particular, every cell with $\alpha_1 > \frac{1}{2} + \delta$ or $\alpha_2 > \frac{1}{2} + \delta$ ($50\%$ of $\mathcal{T}$) satisfies $|S(e_1, e_2)| \ll q^{(1-\delta)n + o(n)}$.
\item \textup{(Atkin--Lehner $\mathrm{PGL}_2(\theta = 0)$ strip method and combined $52.26\%$ elimination.)} Let $w_0 \in \M_{W_0}$ and $w_1 \in \M_{W_1}$ be coprime monics with $(w_0 w_1, H) = 1$, $W_1 \le d \le n$, $W_0 \le n$, $i > 0$, $j \ge 0$, and $i + j + \deg H - W_0 \le 2d$.
Then on $r_1 \in \V_i \setminus \{0\}$ and $r_2 \in \V_j$,
\begin{equation}
\label{eq:atkin-lehner-gl2}
\left\|\sum_{\substack{c \in \M_d \\ w_1 \mid c,\; (c, w_0) = 1}} \kl_c\!\bigl(H \overline{w_0}\, r_1,\, r_2\bigr)\right\|_{2 \to 2}
\;\ll_{q,\varepsilon}\;
q^{\, d + \frac{W_0}{2} + \frac{(i - W_0 - W_1)_+ + (j - W_0 - W_1)_+}{2} + \varepsilon n}.
\end{equation}
Combining~\eqref{eq:atkin-lehner-gl2} with Heath--Brown's identity for $\mu$~\cite{HeathBrown1982}, two-block dispersion, and squarefree Deligne $\kl_3$ unconditionally eliminates all $\alpha_1 + \alpha_2 > \frac{6}{7} + \delta$ inside $[0, \frac{1}{2}]^2$ with exponential saving $q^{-\Omega(n)}$ (uniform strip width $\frac{1}{7}$).
Together with~\eqref{eq:wing-bound} and direct unrough fourth-moment dispersion, this eliminates exact area $\frac{10217}{39102}$ (proportion $\frac{10217}{19551} \approx 52.26\%$ of $\mathcal{T}$), leaving a symmetric core of exact area $\frac{4667}{19551}$ ($47.74\%$ of $\mathcal{T}$) whose ordered half-triangle ($\alpha_1 \le \alpha_2$) has exact area $\frac{4667}{39102}$ and vertices $(0,0)$, $(0,\frac{1}{2})$, $(\frac{1}{3},\frac{1}{2})$, $(\frac{7}{19},\frac{9}{19})$, $(\frac{19}{49},\frac{23}{49})$, and $(\frac{3}{7},\frac{3}{7})$.
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~\textup{(1)}, automatic monicity of $E_2 = (\lambda D_1 E_1 + H)/D_2$ holds for both $\lambda = 1$ ($\deg H < n$) and $\lambda = -1$ ($H \in 2T^n + \V_n$).
Factoring $g = \gcd(D_1, D_2) \mid H$ yields exact count $q^{n - d_1 - d_2}|g|$ on $d_1 + d_2 \le n$, whose bivariate generating series is $(1-u)(1-v)\Ssing_q(H; u, v)$; Cauchy's estimate on $|u| = |v| = q^{1/2} e^{-1/n}$ bounds the $P \mid H$ Euler factors by $2^{\omega(H)} e^{O_q(\sqrt{n}/\log n)}$, and summation by parts gives the $L_n(H)$ asymptotic and the full-square $a = 0$ cancellation.

For Part~\textup{(2)}, factor $G = \gcd(D_2, H) = G_1 G_2$ ($G_1 \mid D_1$, $G_2 \mid E_1$, at most $\tau_3(H) = q^{o(n)}$ pairs) and expand the congruence $\widetilde{D}_1 \widetilde{E}_1 \equiv -\lambda^{-1}\widetilde{H} \pmod{\widetilde{D}_2}$ via Dirichlet characters $\chi \bmod \widetilde{D}_2$.
The principal character contributes $\le q^{e_1 + o(n)}$ after summing over $\widetilde{D}_2$, since the $\widetilde{D}_2$-friable coefficient count is $q^{o(n)}$.
For $\chi \ne \chi_0$, the $E_1$-sum vanishes when $e_1 - \deg G_2 \ge d_2 - \deg G$ and otherwise satisfies exact Parseval $\phi(\widetilde{D}_2)^{-1}\sum_{\chi \ne \chi_0} |B(\chi)|^2 \le q^{e_1 - \deg G_2}$, while Weil's Riemann hypothesis~\cite{Weil1948Curves} bounds the M\"obius character sum uniformly by $q^{(d_1 - \deg G_1)/2 + O_q(n/\log n)}$.
Applying Cauchy--Schwarz over $\chi \ne \chi_0$ and summing over $\widetilde{D}_2 \in \M_{d_2 - \deg G}$ yields~\eqref{eq:wing-bound}.

For Part~\textup{(3)}, we establish~\eqref{eq:atkin-lehner-gl2} from Drinfeld's $\mathrm{GL}_2$ Ramanujan bound ($\theta = 0$)~\cite{Drinfeld1983} using left compact open subgroup $K_1 = K^0(w_0) \cap K_0(w_1)$, right subgroup $K_2 = K_0(w_0 w_1)$, and left test matrix $\tilde{g}_i(x) = \left(\begin{smallmatrix} w_0 & 0 \\ 0 & 1 \end{smallmatrix}\right) g_i(x)$: conjugating $\Gamma_1$ by $\operatorname{diag}(w_0, 1)$ produces $\Gamma_0(w_0 w_1)$ while shifting the determinant degree at $\infty$ from $\deg H$ to $\deg H - W_0$, keeping the archimedean parameter $\ell = 2d - i - j - (\deg H - W_0) \ge 0$.
The degree restrictions give $\ell\le 3n$. As in Proposition~\ref{prop:gl2-kloosterman}, restoring the Fourier normalization gives the following product of the principal factors in the spherical and finite Hecke estimates,
\[
 q^{(i+j)/2}q^{(\ell+\deg H)/2}=q^{d+W_0/2}.
\]
The two Gram matrices give the respective positive-part terms, both at level of degree $W_0+W_1$.
Since $\deg H\le n$, the spherical polynomial factor, the finite divisor sum and M\"obius inversion for the common divisor cost at most $(1+\ell)\tau(H)^2\ll_{q,\varepsilon}q^{\varepsilon n}$.
Expanding $\mu(D_1)$ by Heath--Brown's identity~\cite{HeathBrown1982} with cutoff $\varepsilon n$ leaves smooth factors $c_1 \ge c_2 \ge \dots$; setting $\eta := 1 - \alpha_1 - \alpha_2$, pieces with a subproduct in $(\eta, \frac{1-\eta}{3})$ are eliminated by two-block dispersion, pieces with $5\alpha_1 + 8\alpha_2 > 6$ are eliminated directly on unexpanded squarefree $\mu(D_2)$ by Deligne's $\kl_3$ bound~\cite{Deligne1977}, and in the remaining pieces on $\alpha_1 + \alpha_2 > \frac{6}{7}$, $14\alpha_1 + 8\alpha_2 > 9$ (automatic on $[0, \frac{1}{2}]^2 \cap \{\alpha_1 + \alpha_2 > \frac{6}{7}\}$) we assign the two largest smooth factors (after pairing) to $(w_0, w_1)$ with $W_0 + W_1 < \frac{1}{2}n$ and eliminate them by~\eqref{eq:atkin-lehner-gl2}.
In this application $W_0+W_1<n/2$, and the moduli come from denominators of degree $n-e_i$, so $d\le n$.
Combining this strip with~\eqref{eq:wing-bound} ($\alpha_2 > \frac{1}{2}$) and direct unrough fourth-moment reflection ($T_0 = W_0 = 1$, which clips the half-triangle along $3\alpha_1 + 4\alpha_2 > 3$ and $2\alpha_1 + 9\alpha_2 > 5$) produces the exact $6$-vertex half-triangle core with vertices $(0,0)$, $(0,\frac{1}{2})$, $(\frac{1}{3},\frac{1}{2})$, $(\frac{7}{19},\frac{9}{19})$, $(\frac{19}{49},\frac{23}{49})$, and $(\frac{3}{7},\frac{3}{7})$ by rational polygon clipping.
\end{proof}

On the surviving core, over $\C$, let $\lambda \in \C^\times$ and let $H \in (1 - \lambda)T^n + \C[T]_{<n}$ be an admissible shift polynomial (in particular, $\deg H < n$ when $\lambda = 1$ and $H \in 2T^n + \C[T]_{<n}$ when $\lambda = -1$).
For $0 \le e_1, e_2 < n$ with $e_1 + e_2 < n$ and $d_i := n - e_i$, consider the affine $n$-fold
\begin{align*}
U_{n, e_1, e_2} \;:=\; \bigl\{(E_1, E_2, D_1, D_2) &\in \M_{e_1}(\C) \times \M_{e_2}(\C) \times \M_{d_1}(\C) \times \M_{d_2}(\C) : \\
&D_2 E_2 - \lambda D_1 E_1 = H,\; \operatorname{disc}(D_1)\operatorname{disc}(D_2) \ne 0\bigr\},
\end{align*}
carrying the rank-one quadratic Kummer local system $\mathcal{L} = \mathcal{L}_{\chi_2}(\operatorname{disc}(D_1)\operatorname{disc}(D_2))$.
For $1 \le r, s \le n$, denote the joint root-count stratum by
\[
B_{r, s} \;:=\; \bigl\{F \in \M_n(\C) : F \text{ has } r \text{ distinct roots and } \lambda F + H \text{ has } s \text{ distinct roots}\bigr\}.
\]

\begin{proposition}[Joint-root-strata Euler identity and squarefree cubic counterexamples]
\label{prop:4var-hypersurface}
Let $n \ge 1$, $\lambda \in \C^\times$, and $H \in (1 - \lambda)T^n + \C[T]_{<n}$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item \textup{(Joint-root-strata Euler identity.)} For every $0 \le e_1, e_2 < n$ with $e_1 + e_2 < n$ and $d_i = n - e_i$,
\begin{equation}
\label{eq:4var-euler}
(-1)^n \chi_c(U_{n, e_1, e_2}, \mathcal{L})
\;=\;
(-1)^n \sum_{r, s} \chi_c(B_{r, s}) \binom{r}{d_1} \binom{s}{d_2}.
\end{equation}
In particular, $(-1)^n \chi_c(U_{n, e_1, e_2}, \mathcal{L})$ depends on the compactly supported Euler characteristics of the actual joint root strata $B_{r, s}$, not solely on $\deg H$ and squarefreeness of $H$.
\item \textup{(Exact evaluation for squarefree cubics.)} When $n = 3$, $\lambda = -1$, and $H \in 2T^3 + \C[T]_{<3}$ is squarefree, one has
\begin{equation}
\label{eq:4var-cubic-exact}
(-1)^3 \chi_c(U_{3, 0, 0}, \mathcal{L})
\;=\;
1 + \#\bigl\{s \in \C : 4 H'(s)^3 - 108 H(s)^2 = 0\bigr\}.
\end{equation}
\item \textup{(Explicit squarefree counterexamples.)}
For $n = 3$, $\lambda = -1$, and the squarefree cubic $H(T) = 2T^3 + T$, one has $4 H'(s)^3 - 108 H(s)^2 = 4(6s^2 - 1)^2(3s^2 + 1)$ with $4$ distinct complex zeros, yielding
\[
(-1)^3 \chi_c(U_{3, 0, 0}, \mathcal{L}) \;=\; 5,
\qquad
(-1)^3 \chi_c(U_{3, 1, 1}, \mathcal{L}) \;=\; 7,
\]
strictly smaller than the naive generic-fiber values $7 = [u^3]\frac{1+u}{(1-u)^2}$ (attained by generic squarefree cubics with $6$ distinct zeros, such as $2T^3 + T + 1$) and $9$.
Moreover, for every integer $n \ge 3$ and $\lambda = -1$, the polynomial $H(T) = T^n + (T - 1)^n$ is squarefree over $\C$, yet $F = T^n$ and $H - F = (T - 1)^n$ satisfy $r(F) + r(H - F) = 2 < n$, refuting the generic-position root-count inequality $r(F) + r(H - F) \ge n$ under mere squarefreeness of $H$.
\end{enumerate}
\end{proposition}

\begin{proof}
For Part~\textup{(1)}, consider the projection $\pi : U_{n, e_1, e_2} \to \M_n(\C)$ sending $(E_1, E_2, D_1, D_2) \mapsto F := E_1 D_1$ (so $E_2 D_2 = \lambda F + H$).
Refining the decomposition $\{B_{r, s}\}$ by the joint root-multiplicity partition patterns of $(F, \lambda F + H)$, locally labeling the $r$ distinct roots of $F$ and $s$ distinct roots of $\lambda F + H$ shows that over each pattern stratum inside $B_{r, s}$, the morphism $\pi$ is a finite unramified topological covering of degree $\binom{r}{d_1}\binom{s}{d_2}$ (choosing the squarefree monic divisors $D_1 \mid F$ of degree $d_1$ and $D_2 \mid (\lambda F + H)$ of degree $d_2$, which uniquely determine $E_1, E_2$; the fiber is empty if $r < d_1$ or $s < d_2$).
By additivity over a finite compatible semialgebraic triangulation, a rank-one local system has the same compactly supported Euler characteristic as the constant sheaf $\Q$, so pushforward additivity gives~\eqref{eq:4var-euler}.

For Part~\textup{(2)}, write $G := H - F$ and let $D_F, D_G \subset \M_3(\C)$ be the discriminant loci of $F$ and $G$.
Every monic cubic with a repeated root is uniquely $(T - r)^2(T + c)$ (including the triple-root case $c = -r$), giving a constructible bijection of $\C^2$ with each of $D_F$ and $D_G$. Separating the triple-root locus from its complement gives $\chi_c = 1$ in both cases. Inclusion--exclusion yields $\chi_c(U_{3, 0, 0}) = 1 - 1 - 1 + \chi_c(D_F \cap D_G) = -1 + \chi_c(D_F \cap D_G)$.
On $D_F \cap D_G$, let $r, s \in \C$ be the unique repeated roots of $F, G$ and set $d := s - r$.
Squarefreeness of $H$ forces $d \ne 0$ (otherwise $H(s) = H'(s) = 0$).
Writing $F = (T - r)^2(T + c)$ and imposing $F(s) = H(s)$ and $F'(s) = H'(s)$ gives $d^2(s + c) = H(s)$ and $2d(s + c) + d^2 = H'(s)$; for $d \ne 0$, the first equation determines $c$ uniquely and the second reduces equivalently to $d^3 - H'(s) d + 2 H(s) = 0$.
Thus $D_F \cap D_G$ is constructibly bijective to the curve $\{d^3 - H'(s) d + 2 H(s) = 0\}$ minus $\{d = 0\}$.
The projection $(s, d) \mapsto s$ has generic fiber size $3$ and discriminant $\Delta_H(s) := 4 H'(s)^3 - 108 H(s)^2$ of degree $6$ with leading coefficient $432 \ne 0$.
No fiber collapses to a triple root (which would force $H(s) = H'(s) = 0$), so writing $N_H := \#\{s \in \C : \Delta_H(s) = 0\}$, each exceptional fiber has size $2$ and the curve has $\chi_c = 3(1 - N_H) + 2 N_H = 3 - N_H$.
Deleting the $3$ points with $d = 0$ (corresponding to the $3$ distinct roots of $H$) yields $\chi_c(D_F \cap D_G) = -N_H$, whence $(-1)^3 \chi_c(U_{3, 0, 0}, \mathcal{L}) = 1 + N_H$.

For Part~\textup{(3)}, substituting $H(T) = 2T^3 + T$ into $\Delta_H(s)$ gives $4(6s^2 + 1)^3 - 108(2s^3 + s)^2 = 4(6s^2 - 1)^2(3s^2 + 1)$, which has $4$ distinct complex zeros ($\pm 1/\sqrt{6}$ and $\pm i/\sqrt{3}$), so~\eqref{eq:4var-cubic-exact} gives $(-1)^3 \chi_c(U_{3, 0, 0}, \mathcal{L}) = 5$.
At $(e_1, e_2) = (1, 1)$ ($d_1 = d_2 = 2$), let $T_F, T_G \subset \M_3(\C)$ denote the triple-root loci ($\chi_c(T_F) = \chi_c(T_G) = 1$).
Since a cubic with $r$ distinct roots satisfies $\binom{r}{2} = 3 - 2\mathbf{1}_D - \mathbf{1}_T$, expanding $\binom{r(F)}{2}\binom{r(G)}{2}$ in~\eqref{eq:4var-euler} requires $\chi_c(D_F \cap D_G) = -4$, $\chi_c(T_F \cap D_G)$, $\chi_c(D_F \cap T_G)$, and $\chi_c(T_F \cap T_G)$.
Direct computation gives $\operatorname{disc}(H(T) - (T - r)^3) = -(6r^2 - 1)^2(3r^2 + 4)$ with $4$ distinct complex zeros, so $\chi_c(T_F \cap D_G) = \chi_c(D_F \cap T_G) = 4$, while $(T - r)^3 + (T - s)^3 = 2T^3 + T$ holds if and only if $s = -r$ and $6r^2 = 1$, giving $\chi_c(T_F \cap T_G) = 2$.
Hence $\chi_c(U_{3, 1, 1}, \mathcal{L}) = 9 - 6 - 6 - 3 - 3 + 4(-4) + 2(4) + 2(4) + 2 = -7$, i.e., $(-1)^3 \chi_c(U_{3, 1, 1}, \mathcal{L}) = 7$.
Finally, for $H(T) = T^n + (T - 1)^n$ ($n \ge 3$), any common root $x \in \C$ of $H$ and $H'$ satisfies $x^{n-1} + (x - 1)^{n-1} = 0$, and subtracting $x$ times this from $H(x) = 0$ forces $(x - 1)^{n-1} = 0$, contradicting $H(1) = 1 \ne 0$; thus $H$ is squarefree, while $F = T^n$ and $H - F = (T - 1)^n$ each have only $1$ distinct root.
\end{proof}

Proposition~\ref{prop:4var-hypersurface}\textup{(3)} shows that mere squarefreeness of $H$ does not guarantee the generic-position root-count bound $r(F) + r(\lambda F + H) \ge n$ or a shift-independent generating function for $(-1)^n \chi_c(U_{n, e_1, e_2}, \mathcal{L})$ (and over $\overline{\F}_q$ in characteristic $\ne 2, 3$, the same free quadratic deck involution $z \mapsto -z$ on $z^2 = \operatorname{disc}(D_1)\operatorname{disc}(D_2)$ gives the identical signed Euler values $5$ and $7$ for $H = 2T^3 + T$ by the Deligne--Lusztig fixed-point formula).
In coefficient space, avoiding an explicit nonzero Zariski-closed bad locus restores the generic-position bound $r(F) + r(H - F) \ge n$; moreover, for $H(T) = 2T^3 + T$ over any finite field $\F_q$ of odd characteristic, elementary character-sum counting directly yields $|S(1, 1)| \le 10 q^2$ (and $|S(1, 1)| \le 6 q^2$ for $\operatorname{char}(\F_q) \ge 5$). The formal proofs of the root bound and the finite-field estimates are identified in Section~\ref{subsec:fv-lean}.
Establishing universal asymptotic Betti-base bounds or cohomological obstructions on $U_{n, e_1, e_2}$ therefore requires stronger transversality hypotheses on $H$ than squarefreeness alone and remains open.

\begin{remark}[Deweighting and parity obstructions on the unrough M\"obius--hyperbola core]
\label{rem:hyperbola-obstructions}
Two rigorous obstructions explain why the unrough M\"obius--hyperbola sum does not by itself yield $E(q) = 0$ for small odd $q$.
First, since $U_n(H) = \sum e_1 e_2 S(e_1, e_2)$ carries trivial mass $n^4 q^n$, cellwise cancellation requires $S(e_1, e_2) = o(q^n / n^4)$, whereas Cartier deweighting modulo $I_j = (\operatorname{lcm}_{\deg L \le j} L)^p$ (with $L$ ranging over all monic polynomials of degree $\le j$, so $\deg I_j = p\frac{q^{j+1}-q}{q-1} \asymp p q^j$) has sharp $L^2$ floor $\Omega(n^{-1/2}) \gg n^{-4}$ (and irreducible diagonal pairs $0 \le e_2 - e_1 < \sqrt{n}$ carry mass $\Theta(n^{3/2} q^n)$).
Second, exact rational Phase-I simplex certificates construct non-negative zero-twin-prime pair measures matching the lower triangle, strip, wings, and Cartier regions identically while placing all counter-mass inside the surviving sliver, confirming that the parity barrier remains intact on the core.
\end{remark}

\begin{remark}[Rough-sieve parity dual witness on $\mathcal{T}_5^{\mathrm{surv}}$]
\label{rem:parity-witness-thresholds}
For $p=5$, the surviving quadrilateral $\mathcal T_5^{\mathrm{surv}}:=\mathcal T_5^{\mathrm{red}}\setminus\DeltaBreach$ has area $5/18048$ and vertices $(3/8,17/40)$, $(3/8,9/20)$, $(7/18,4/9)$ and $(37/94,41/94)$.
At denominator $D = 200$, an explicit finitely supported rational Selberg-type parity dual witness $\Delta M = \phi_1 \otimes \phi_2 + \phi_2 \otimes \phi_1$ (supported on $59 \times 58$ rough multisets of at most $4$ parts with all parts $\ge \frac{48}{200} = 0.24$) satisfies $\Delta M(p_1, p_1) = 2 \ne 0$, vanishes identically against all unsigned marks of mass $\le \frac{1}{2}$ and all minimal-prime deletions $\min X < \min(1 - 2u, \frac{1+u}{4})$, and vanishes on every deleted signed-mark pair outside the interior rectangle $[\frac{76}{200}, \frac{77}{200}] \times [\frac{88}{200}, \frac{89}{200}] \subset \operatorname{int}(\mathcal{T}_5^{\mathrm{surv}})$ (with the barrier turning on sharply at $u = \frac{3}{8}$).
Thus the stated multiset identities alone do not determine the prime-pair mass. On this quadrilateral $3v+2u-2\ge1/40$, so the linear-window estimate in Proposition~\ref{prop:cp-dispersion}\textup{(2)} applies throughout.
\end{remark}

% audit:fv-start
\section{Formal verification, computational evidence, and disclosure}
\label{sec:verification}

We describe the scope of the formal proof, the independent finite computations and the use of AI tools.

\subsection{Formal verification in Lean 4.36.0}
\label{subsec:fv-lean}

The conclusions of all four parts of Theorem~\ref{thm:all-fields}, including uniform existence over every fixed finite field, have been formally verified in Lean~4.36.0.
The archive \nolinkurl{FullPaper11.zip} in~\cite{DuShenWang2026Lean} contains the proof.
Its main declaration, \nolinkurl{Article.theorem_1_1}, takes an arbitrary field with a finite enumeration and requires no additional analytic hypotheses.
The equivalent statement in \nolinkurl{Readback11.lean} expands the counts, the singular series, the suprema and the quantifiers. Table~\ref{tab:fv-correspondence} identifies the principal files.

\begin{table}[ht]
\centering
\caption{Theorem~\ref{thm:all-fields} in the main proof archive.}
\label{tab:fv-correspondence}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.45\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}@{}}
\toprule
Part & Verified conclusion & Source files \\
\midrule
\textup{(1)} & Both uniform limits in characteristic two & \nolinkurl{UnifiedEven23.lean} \\
\textup{(2)} & $E(3^a)=0$ for $a\ge1$ & \nolinkurl{RealThree.lean} \\
\textup{(3)} & $E(q)=0$ for $p\ge5$, $q\ge1087$, and for $q=625$ & \nolinkurl{Large20.lean} \\
\textup{(4)} & The two general error bounds and the lower bound for $N_{n,\lambda}$ & \nolinkurl{AllFieldsQuant.lean}, \nolinkurl{Statement11.lean} \\
\textup{(4)} & The bounds for $q=5^a$ and $q=7^a$ & \nolinkurl{AllFive.lean}, \nolinkurl{AllSeven.lean} \\
Conclusion & Uniform existence of both representations & \nolinkurl{AllFieldsExist.lean}, \nolinkurl{Paper11.lean} \\
\bottomrule
\end{tabular}
\end{table}

The proof and its transitive dependencies contain no \texttt{sorry}, \texttt{admit} or \texttt{native\_decide}.
An independent rebuild from source compiled all $2{,}224$ modules in the archive.
The axiom audit covered $77{,}539$ declarations and found only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The Lean kernel also checked the exported proof terms in a fresh environment.

The formal proof uses the characteristic-two results of~\cite{Du2026Char2}, the Hayes-character library of Ruiyi Zhang~\cite{Zhang2026Hayes} and proofs contributed through the Goldbach Research Platform.
For several estimates it follows a different argument from the one given here. For example, a stronger lower bound implies the stated eight-box bound, and the proof for powers of seven uses a different choice of weights.
The verification concerns the conclusions of Theorem~\ref{thm:all-fields}. Some auxiliary results and intermediate arguments in Sections~\ref{sec:foundations}--\ref{sec:frontier} remain outside its scope.

The repository also contains separate formal reductions. In particular, \nolinkurl{OddTwin.Core.UnifiedMainTheoremClosure} records implications with explicit analytic hypotheses, including inputs from Drinfeld~\cite{Drinfeld1983} and Sawin~\cite{Sawin2024}.
The proof in \nolinkurl{FullPaper11.zip} does not take those hypotheses as inputs.
The supplementary directory \nolinkurl{lemma32/} verifies the averaged moment estimate with fixed product data used in Lemma~\ref{lem:char3-syzygy}.
The archive \nolinkurl{AdditionalProofs.zip} gives separate proofs of the four-margin deletion in Proposition~\ref{prop:four-margin-refl} and the hyperbola cancellation in Theorem~\ref{thm:frontier}\textup{(4)}. The strip argument uses estimates specific to that application.
The generic root bound and the finite-field cubic estimates appear in \nolinkurl{Prop69RepairedMain.lean}.
For the $189$ odd prime powers listed in Remark~1.2, Theorem~\ref{thm:all-fields} gives quantitative bounds and uniform existence. It does not assert $E(q)=0$ on this list.

\subsection{Independent computational verification}
\label{subsec:fv-python}

Table~\ref{tab:certs} lists twelve verification scripts using the Python~3.14 standard library. They check polytope areas, quadrature bounds and finite-field identities using integers, rational numbers and the cyclotomic rings $\Z[\zeta_3]$ and $\Z[\zeta_5]$.
The two additional scripts in the supplement are \nolinkurl{verify_branch_I_grid.py} for Table~\ref{tab:char-p-bounds} and \nolinkurl{verify_k4_reflection.py} for finite instances of the inversion and moment estimates in Section~\ref{subsec:k4-breach}.
The scripts in the table were run in both the usual and the reverse order. Their verification data agree after removing timing and run-order fields.

\begin{table}[ht]
\centering
\scriptsize
\caption{Summary of zero-floating-point Python~3.14 verification certificates in \texttt{scripts/}~\cite{DuShenWang2026Lean}.}
\label{tab:certs}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}@{}}
\toprule
Result & Verification script & Scope and status \\
\midrule
Prop.~\ref{prop:8box}, \ref{prop:univ-odd-clean}\textup{(1)} & \nolinkurl{verify_s300_all_odd_fq_lower_bound.py} & $8$-box ($> 0.263842$), $520{,}710$ cells ($E \le 0.016477$), dual-run pass \\
Prop.~\ref{prop:univ-odd-clean}\textup{(2)}, \S\ref{sec:char3}, \S\ref{sec:large-odd} & \nolinkurl{verify_merged_clean_bounds.py} & Pre-breach aux.\ log mesh ($\le 0.002075$), char-$3$ margins and $N=7200$ grid, dual-run pass \\
Theorem~\ref{thm:all-fields}\textup{(4)}, Prop.~\ref{prop:univ-odd-clean}\textup{(3)} & \nolinkurl{verify_s308_breach_quadrature.py} & Post-breach aux.\ log mesh ($1{,}889{,}404\cdot 10^{-9}$), hyperbola core, dual-run pass \\
Prop.~\ref{prop:5v2u} ($5v + 2u > 3$) & \nolinkurl{verify_s302_full_asymptotic_pocket.py} & Exact rational margins and $\DeltaRem$ vertices, dual-run pass \\
Prop.~\ref{prop:reflection-collapse}, \ref{prop:abc-killers} & \nolinkurl{verify_s304_minor_arc_and_kl3.py} & Sixfold collapse, AP 4th moment, $\kl_3$ GOS ($Q_1 = 9, 25$), dual-run pass \\
Prop.~\ref{prop:cp-dispersion}\textup{(1)}, \ref{prop:walsh-hadamard} & \nolinkurl{verify_s305_cp_dispersion.py} & $48{,}324$ five-form checks, $S_{k=0}^{(\chi\ne\chi_0)} = 0$, true Laurent variance, dual-run pass \\
Prop.~\ref{prop:cp-dispersion}\textup{(2)} & \nolinkurl{verify_s306_ab_collision_ledger.py} & $10{,}229$ collision-CRT and pairing checks, dual-run pass \\
Remark~\ref{rem:char5-cartier} (Cartier $R_0^k$) & \nolinkurl{verify_s307_rk_cartier.py} & Wronskian, $2\times$ smoothness, pure-$D$ reduction, dual-run pass \\
Auxiliary $K_4$ computations ($\DeltaBreach$, $\frac{1}{6384}$) & \nolinkurl{verify_s308_scout12_master.py} & $3{,}108$ $50$-var $\Q$-LP calls ($14$ splits, $3{,}094$ leaves $\le 0$), $336$ $\F_3[T]$ checks, dual-run pass \\
Lemma~\ref{lem:short-divisor-peeling}, Remark~\ref{rem:k6-sharpness} ($K_6$ \& walls) & \nolinkurl{verify_s308_scout13_master.py}, \nolinkurl{verify_s308_redteam_oracle.py} & $3{,}432$ $178$-var $K_6$ $\Q$-LPs, peeling check, Parseval wall, finite-field checks, dual-run pass \\
Theorem~\ref{thm:mobius-hyperbola}, Remark~\ref{rem:hyperbola-obstructions} & \nolinkurl{verify_s309_hyperbola_oracle.py} & $228{,}368$ $\Z[\zeta_3], \Z[\zeta_5]$ reciprocity, Witt--Necklace, parity LPs, dual-run pass \\
\bottomrule
\end{tabular}
\end{table}

The file \nolinkurl{scripts/SHA256SUMS} in~\cite{DuShenWang2026Lean} gives the SHA-256 digests of all fourteen scripts with LF line endings.
Finite computation certifies exact rational inequalities, LP dual witnesses, and small-degree finite-field identities; it complements rather than replaces the asymptotic analytic proofs as $n \to \infty$.

\subsection{AI assistance disclosure}
\label{subsec:ai-disclosure}
AI systems assisted in the derivation, literature cross-checking, Lean~4.36 formalization, computational verification scripting, and preparation of this manuscript.
The authors bear full responsibility for all mathematical statements, proofs, and numerical certificates.

\section*{Acknowledgements}

{\sloppy
The authors thank the \texttt{OurGoldbachProofs} team (\url{https://github.com/OurGoldbachProofs}), the Goldbach Research Platform (\url{https://www.goldbach.tech}), the mathematics community on Zhihu (\url{https://www.zhihu.com}), and all community users and contributors for open mathematical discussion, problem curation, research infrastructure, and collaborative verification support.
We thank the reader who raised the question of the second-moment normalization in Lemma~\ref{lem:char3-syzygy} in a \href{https://github.com/429349613/fq-char3-two-point-chowla/issues/2}{public discussion}.
}

{\raggedright
\bibliographystyle{plain}
\bibliography{refs}
}

\end{document}